\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm,top=25mm,bottom=25mm,headheight=14pt,headsep=13pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,amsthm,microtype}
\usepackage{booktabs,tikz,caption,fancyhdr,fancyvrb}
\definecolor{ink}{HTML}{152E46}
\definecolor{sea}{HTML}{006961}
\definecolor{gold}{HTML}{AF571C}
\definecolor{rust}{HTML}{AC431F}
\usepackage[hyperfootnotes=false,colorlinks=true,urlcolor=sea,linkcolor=ink,citecolor=sea,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Mixed area and linked rectangles in the three-dimensional Blaschke--Lebesgue problem},
  pdfauthor={Beniamin Bogosel},
  pdfkeywords={constant width, mixed area, diameter graphs, Meissner tetrahedra, Hausdorff stability}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\newcommand{\sph}{\mathbb S^2}
\newcommand{\ds}{\dd\sigma}
\newcommand{\MM}{\mathcal M}
\newcommand{\SSS}{\mathcal S}
\newcommand{\PP}{\mathcal P}
\newcommand{\Ga}{\Gamma}
\newcommand{\TM}{T_{\rm M}}
\newcommand{\Dtot}{\Delta_0}
\newcommand{\sav}{\mathcal S}
\newcommand{\du}{\,d\sigma}
\newcommand{\R}{\mathbb R}
\newcommand{\Sph}{\mathbb S^2}
\newcommand{\dd}{\,d}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\calA}{\mathcal A}
\newcommand{\calB}{\mathcal B}
\newcommand{\calE}{\mathcal E}

\title{Mixed area and linked rectangles in the\\
three-dimensional Blaschke--Lebesgue problem}
\author{Beniamin Bogosel\\[3pt]
  \small Aurel Vlaicu University of Arad}
\date{4 January 2027}

\begin{document}
\maketitle
\begingroup
\renewcommand{\thefootnote}{}
\footnotetext{\emph{Acknowledgement.} Developed with the help of GPT 6.3 Astra.}
\endgroup

\begin{abstract}
We give an alternative proof of the three-dimensional
Blaschke--Lebesgue theorem. Among bodies of constant width one,
only the two Meissner tetrahedra minimize volume, up to congruence.
We derive a measure on diameters from the first variation of mixed
area. A vector moment determined by four contacts then allows us to
prove that every minimizer contains a regular tetrahedron of edge one.
For a prescribed tetrahedron we reduce the completion problem to
three pairs of spherical squares. On each square we approximate the
support function by fillings built from finite families of linked
rectangles, keeping all four contacts fixed. A comparison of plane
sections yields a stability estimate uniform in the size of the family.
If $d$ is the Hausdorff distance to the nearest Meissner completion of
the prescribed tetrahedron, the surface area deficit is at least
$3\cdot10^{-5}d^{3/2}$.
\end{abstract}


{{\bf Disclaimer.} A first proof of the Blaschke Lebesgue theorem was announced by Liu in \cite{liu}. The results of this note propose different points of view for some parts of the proof (which is inspired by, but not dependent of Liu's proof): notably using mixed area for re-interpreting the pressure argument and linked rectangles for handling bodies already containing a regular tetrahedron of diameters. 

The author deeply believes that we still have things to learn concerning this problem. The plethora of 2D proofs for the Blaschke-Lebesgue problem suggests that geometric and elegant proofs for this result could be found in the future. 

GPT 6.3 Astra was used in searching for new ideas and alternative explanations. It was also used to review the contents of the paper. The author cannot yet take full responsibility for contents of the paper.}

\section{Introduction}\label{sec:intro}

The Blaschke--Lebesgue problem asks which convex bodies of prescribed
constant width have least volume. A body has constant width one if its
two supporting planes perpendicular to any given direction are one unit
apart. In the plane the unique minimizer up to
congruence is the Reuleaux triangle \cite{blaschke,lebesgue}. Its most
direct spatial analogue illustrates a difficulty with the problem in
dimension three. Take the intersection of the four unit balls centered at
the vertices of a regular tetrahedron of edge one. The resulting Reuleaux
tetrahedron has opposite circular edges whose midpoints are more than one
unit apart. Its diameter therefore exceeds one.

Meissner and Schilling \cite{meissner} obtained bodies of constant width
one by rounding one edge in each of the three opposite pairs. The chords of the three
retained edges either meet at a vertex or bound a triangular face (Figure~\ref{fig:types}). These choices give two
noncongruent bodies of equal volume. For their history see
\cite{kawohl}, and for the construction on more general ball polyhedra
see \cite{montejano}.

\subsection{Main results}

Write $A(K)$ and $V(K)$ for surface area and volume. The following theorem was proved by
Liu~\cite[Theorem~1.1]{liu}. We give a different proof and quantify
the equality statement when the four tetrahedral vertices are fixed.

\begin{theorem}[Three-dimensional Blaschke--Lebesgue theorem]\label{thm:minimum}
Every convex body $K\subset\R^3$ of constant width one satisfies
\begin{align*}
 A(K)&\ge A_{\rm M}:=2\pi-\frac{\pi\sqrt3}{2}\arccos(1/3),\\
 V(K)&\ge V_{\rm M}:=\frac{2\pi}3-\frac{\pi\sqrt3}{4}\arccos(1/3).
\end{align*}
Equality in either inequality holds if and only if $K$ is congruent to
one of the two Meissner tetrahedra.
\end{theorem}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=3.3cm,y=3.3cm,line cap=round,line join=round]
\begin{scope}[xshift=-3.4cm]
\draw[ink!34,line width=.55pt,dashed] (0.00000,0.20004)--(0.17095,0.53465);
\draw[ink!34,line width=.55pt,dashed] (0.00000,0.20004)--(-0.56306,-0.12379);
\draw[ink!34,line width=.55pt,dashed] (0.00000,0.20004)--(0.39210,-0.41086);
\draw[ink!34,line width=.55pt,dashed] (0.17095,0.53465)--(-0.56306,-0.12379);
\draw[ink!34,line width=.55pt,dashed] (0.17095,0.53465)--(0.39210,-0.41086);
\draw[ink!34,line width=.55pt,dashed] (-0.56306,-0.12379)--(0.39210,-0.41086);
\draw[sea,line width=1.6pt] plot[smooth] coordinates {(0.00000,0.20004) (0.01632,0.24578) (0.03217,0.28913) (0.04746,0.32987) (0.06213,0.36782) (0.07612,0.40280) (0.08935,0.43465) (0.10176,0.46322) (0.11329,0.48837) (0.12390,0.50999) (0.13352,0.52797) (0.14213,0.54224) (0.14967,0.55272) (0.15611,0.55937) (0.16142,0.56215) (0.16557,0.56106) (0.16856,0.55609) (0.17035,0.54728) (0.17095,0.53465)};
\draw[sea,line width=1.6pt] plot[smooth] coordinates {(-0.00000,0.20004) (-0.05375,0.18292) (-0.10594,0.16524) (-0.15632,0.14707) (-0.20465,0.12851) (-0.25070,0.10963) (-0.29427,0.09053) (-0.33515,0.07129) (-0.37314,0.05202) (-0.40807,0.03278) (-0.43978,0.01369) (-0.46812,-0.00518) (-0.49295,-0.02374) (-0.51416,-0.04190) (-0.53165,-0.05957) (-0.54534,-0.07667) (-0.55517,-0.09313) (-0.56108,-0.10886) (-0.56306,-0.12379)};
\draw[sea,line width=1.6pt] plot[smooth] coordinates {(-0.00000,0.20004) (0.03743,0.15552) (0.07378,0.11122) (0.10886,0.06737) (0.14251,0.02417) (0.17458,-0.01819) (0.20492,-0.05951) (0.23339,-0.09958) (0.25985,-0.13823) (0.28417,-0.17527) (0.30626,-0.21053) (0.32599,-0.24385) (0.34328,-0.27507) (0.35805,-0.30404) (0.37023,-0.33063) (0.37977,-0.35471) (0.38661,-0.37618) (0.39073,-0.39492) (0.39210,-0.41086)};
\fill[ink] (0.00000,0.20004) circle(1.7pt);
\fill[ink] (0.17095,0.53465) circle(1.7pt);
\fill[ink] (-0.56306,-0.12379) circle(1.7pt);
\fill[ink] (0.39210,-0.41086) circle(1.7pt);
\node[font=\sffamily\small\bfseries,ink] at (0,-.57){Three edges at one vertex};
\end{scope}
\begin{scope}[xshift=3.4cm]
\draw[ink!34,line width=.55pt,dashed] (0.00000,0.20004)--(0.17095,0.53465);
\draw[ink!34,line width=.55pt,dashed] (0.00000,0.20004)--(-0.56306,-0.12379);
\draw[ink!34,line width=.55pt,dashed] (0.00000,0.20004)--(0.39210,-0.41086);
\draw[ink!34,line width=.55pt,dashed] (0.17095,0.53465)--(-0.56306,-0.12379);
\draw[ink!34,line width=.55pt,dashed] (0.17095,0.53465)--(0.39210,-0.41086);
\draw[ink!34,line width=.55pt,dashed] (-0.56306,-0.12379)--(0.39210,-0.41086);
\draw[sea,line width=1.6pt] plot[smooth] coordinates {(0.17095,0.53465) (0.11660,0.51636) (0.06262,0.49516) (0.00926,0.47116) (-0.04323,0.44446) (-0.09459,0.41518) (-0.14460,0.38348) (-0.19302,0.34949) (-0.23961,0.31337) (-0.28417,0.27529) (-0.32649,0.23544) (-0.36636,0.19399) (-0.40360,0.15114) (-0.43804,0.10709) (-0.46952,0.06205) (-0.49788,0.01623) (-0.52300,-0.03017) (-0.54476,-0.07691) (-0.56306,-0.12379)};
\draw[sea,line width=1.6pt] plot[smooth] coordinates {(0.17095,0.53465) (0.20779,0.48895) (0.24233,0.44115) (0.27443,0.39146) (0.30393,0.34012) (0.33069,0.28736) (0.35459,0.23344) (0.37552,0.17861) (0.39337,0.12312) (0.40807,0.06724) (0.41955,0.01121) (0.42774,-0.04468) (0.43263,-0.10019) (0.43417,-0.15505) (0.43237,-0.20901) (0.42723,-0.26182) (0.41878,-0.31322) (0.40705,-0.36298) (0.39210,-0.41086)};
\draw[sea,line width=1.6pt] plot[smooth] coordinates {(-0.56306,-0.12379) (-0.52365,-0.16718) (-0.48139,-0.20807) (-0.43649,-0.24627) (-0.38914,-0.28160) (-0.33958,-0.31390) (-0.28802,-0.34302) (-0.23473,-0.36881) (-0.17993,-0.39116) (-0.12390,-0.40997) (-0.06688,-0.42514) (-0.00916,-0.43661) (0.04901,-0.44431) (0.10735,-0.44823) (0.16559,-0.44833) (0.22345,-0.44462) (0.28067,-0.43711) (0.33697,-0.42584) (0.39210,-0.41086)};
\fill[ink] (0.00000,0.20004) circle(1.7pt);
\fill[ink] (0.17095,0.53465) circle(1.7pt);
\fill[ink] (-0.56306,-0.12379) circle(1.7pt);
\fill[ink] (0.39210,-0.41086) circle(1.7pt);
\node[font=\sffamily\small\bfseries,ink] at (0,-.57){Three edges of one face};
\end{scope}
\end{tikzpicture}
\caption{The two types of Meissner tetrahedra. Dashed segments are
the six chords of the regular tetrahedron. The solid curves are the
three circular edges retained in each construction.}
\label{fig:types}
\end{figure}

For a compact set of diameter one, a \emph{completion} is a convex body
of constant width one containing that set. Let $V$ be the vertex set of a
regular tetrahedron of edge one. Write $\MM(V)$ for the eight Meissner
completions obtained by making the three choices above with $V$ fixed,
and $d_H$ for Hausdorff distance.

\begin{theorem}[Stability with prescribed vertices]\label{thm:stability}
If $K$ is a completion of $V$, then
\begin{equation}\label{eq:stability}
 A(K)-A_{\rm M}\ge 3\cdot10^{-5}
 \min_{M\in\MM(V)} d_H(K,M)^{3/2}.
\end{equation}
\end{theorem}

The volume deficit is half the area deficit by \eqref{eq:area}.
In Theorem~\ref{thm:stability} the minimum is over eight fixed bodies.
In Theorem~\ref{thm:minimum} the position of the tetrahedron is initially
unknown. We need to find its vertices only for a minimizing body.

\subsection{The two steps of the proof}

\paragraph{Finding the four vertices.}
Let $S(C,D)$ denote the polarization of surface area and put
$T(K)=S(K,-K)$. For bodies of width one, $A(K)+T(K)=2\pi$.
Hence a volume minimizer maximizes $T$. Comparing its value with the
Meissner value and differentiating along Minkowski segments give two
inequalities. Theorem~\ref{thm:containment} shows that these two
inequalities alone force $K$ to contain a regular tetrahedron of edge one.

We follow the pressure method of~\cite[Sections~3--10]{liu} and
rederive the local estimates needed here. The mixed-area inequality
gives a symmetric measure on ordered pairs
of points at distance one. Comparing its first marginal with surface
area on the opposite side singles out three or four vertices.
Counting contacts among these vertices and their common neighbors
forces a unit triangle, possibly with a vertex outside the selected set.
The difficult remaining configuration consists of two unit triangles
with a common edge. The four contacts across the two opposite chords
bound a spherical quadrilateral. Lemma~\ref{lem:moment} determines a
vector integral over it from the chords alone. This identity allows us
to prove containment without first solving an optimization problem on
the quadrilateral.

\paragraph{Optimizing the completion.}
Once the vertices are fixed, their twelve directed differences partition
the sphere of normals into eight triangles and six squares. On the
triangles the support points are prescribed by constant width.
The squares form three antipodal pairs, each admitting exactly two
optimal choices. To see why the choices persist under limits, we use
the diameter geometry of \cite{kmp}, approximation by Meissner
polyhedra \cite{hynd}, and the area and section formulas
of \cite{bog,strong}. We keep the four corner contacts of each square
fixed throughout the approximation (Proposition~\ref{prop:fixed-density}).

The finite problem concerns families of spherical rectangles whose corners
satisfy an incidence rule. The number of rectangles can tend to infinity,
so classifying the finite equality cases alone would leave open the
possibility of further minimizers in the limit. We compare sections in
two perpendicular directions and obtain an estimate uniform in the number
of rectangles. Near a maximum of height $H$, a section has excess of
order $H$ over an angular interval of length of order $\sqrt H$.
Concavity in the transverse variable then gives the power $3/2$ in
\eqref{eq:stability}.

\paragraph{Dependencies of the proof.}
Part~\ref{part:contain} derives the local pressure estimates from
the first variation and the geometry of diameters. Appendix~\ref{app:marks}
supplies the estimate for two marked directions. In particular,
Theorem~\ref{thm:containment} uses no comparison of competing fillings.
Conversely, the proof of Theorem~\ref{thm:stability} in
Part~\ref{part:complete} uses only the width identities, regularity
and completion results of Section~\ref{sec:mixed} from the first part.
The two arguments meet in Section~\ref{sec:tetra}. The polynomial
estimates of Section~\ref{sec:fixed} cover the tetrahedral squares.
Only the extension to general rectangles in Theorem~\ref{main}
requires the interval calculation in Appendix~\ref{sec:check}.

\subsection*{Guide to the notation}
The two parts use different coordinates. The following notation
recurs across several sections within each part.

\begin{center}
\small
\begin{tabular}{@{}lp{.72\linewidth}@{}}
\toprule
\multicolumn{2}{@{}l}{\emph{Mixed area and diameters}}\\[2pt]
$X(n),\,Q(n)$ & Support point with outer normal $n$ and its tangential derivative.\\
$S_K,\,\mathcal S(C,D)$ & Surface area measure and mixed area measure.\\
$S(C,D),\,T$ & Total mass of $\mathcal S(C,D)$ and its value at $(K,-K)$.\\
$\omega,\,m$ & Reflected area measure $S_{-K}$ and $2\mathcal S(K,-K)$.\\
$\Lambda,\,\eta,\,\nu$ & Pressure on ordered diameters, its first marginal and $X_\#\omega$.\\
$D_i,\,\Omega_i,\,m_i$ & Inward normal region at $i$, its spherical area and $\eta(\{i\})$.\\
$S_i,\,H$ & Surplus $m_i-B\Omega_i$ and the set of vertices with positive surplus.\\
\midrule
\multicolumn{2}{@{}l}{\emph{Rectangles and plane sections}}\\[2pt]
$D(P,Q)$ & Spherical rectangle determined by chords of lengths $2P$ and $2Q$.\\
$X,\,Y$ & Endpoint fields with $X+Y=u$ at normal $u$. The endpoints are $X$ and $-Y$.\\
$F,\,G$ & Support functions in central coordinates, with $F+G=g$.\\
$\sav(F),\,W(P,Q)$ & Area saved by a filling and by the first ordinary filling.\\
$J,\,d_\square$ & Area deficit on a square and distance to its nearer ordinary filling.\\
$p,\,T,\,h$ & Section coordinate, slope $p/\sqrt{1-p^2}$ and support excess.\\
\bottomrule
\end{tabular}
\end{center}

\clearpage
\tableofcontents
\clearpage
\part{Tetrahedral containment}\label{part:contain}

\section{Mixed area, pressure and the moment of four contacts}\label{sec:mixed}

\subsection{Support maps, area and volume}
We first translate the volume problem into a maximization problem for
a quadratic functional. The normalization of mixed volumes follows
\cite[Chapter~5]{schneider}. We give the identities needed here, including
the regularity argument that permits their use on nonsmooth bodies.

Write $B^3$ for the closed unit ball centered at zero and $\sph$ for its
boundary. For a finite measure $\alpha$ we denote its image under a map $f$
by $f_\#\alpha$. Write $r_+=\max(r,0)$ and $[r]_+=r_+$. We use
standard results of real analysis, including differentiability of Lipschitz maps,
the area and coarea formulas, and integration by parts. The support function
$h_K(v)=\max_{x\in K}x\cdot v$ is positively homogeneous of degree one. For a body of width one,
$h_K(n)+h_K(-n)=1$ on $\sph$, or equivalently $K+(-K)=B^3$. Its diameter
is one. Opposite support points differ by $n$ since their projection on $n$
already differs by one. This proves their uniqueness and strict convexity.
Write $X(n)=\nabla h_K(n)$ for the support point at $n$.

For $z=X(n)-X(v)$ one has $|z+v|,|n-z|\le1$. Addition after squaring gives
$|z|^2\le z\cdot(n-v)$, so $X$ is $1$-Lipschitz. Its almost everywhere
differential $Q$ is the tangential restriction of the homogeneous Hessian.
It is symmetric, positive semidefinite and $Q(-n)=I-Q(n)$, after identifying
the tangent planes. In particular $0\le Q\le I$. Since almost every boundary
point has a unique normal, the area formula gives
\[
 dS_K=\det Q\dd\sigma,\qquad
 A(K)=\int_{\sph}\det Q\dd\sigma,\qquad
 3V(K)=\int_{\sph}h_K\det Q\dd\sigma .
\]
Here $S_K$ denotes surface area measure, $\sigma$ spherical area and $V(K)$
ordinary volume. The last identity follows by the divergence theorem.
The same formulas apply to pieces with boundary of area zero. In particular a
finite union of spherical arcs has area-null image under $X$.

For Minkowski sums of bodies with Lipschitz support maps, $V(K)=\tfrac13\int h_K\det
Q\,d\sigma$ is a homogeneous cubic. Write its symmetric polarization as $V(C,D,E)$.
Differentiating $V(C+tD)$ at zero yields $\int h_D\dd S_C$. Indeed the vector
area expression in local coordinates is
$\tfrac13\int X\cdot(X_1\times X_2)$, where subscripts denote derivatives.
Differentiation and integration by parts give three identical contributions,
with the boundary terms cancelling. One may smooth the maps in charts by a
partition of unity and pass in $W^{1,2}$ and uniformly. Thus
\[
 3V(L,C,D)=\int h_L\dd\mathcal S(C,D),\quad
 \mathcal S(C,D)=\tfrac12(S_{C+D}-S_C-S_D),\quad
 S(C,D)=3V(B^3,C,D).
\]
In particular $S(C,C)=A(C)$ and the total mass of $\mathcal S(C,D)$ is $S(C,D)$.
For $C=K,D=-K$, the mixed density is
$\tfrac12[1-\det Q-\det(I-Q)]$, nonnegative by the eigenvalue bounds.
Expansion of $S(B^3,B^3)$ and $V(B^3)$ using $B^3=K+(-K)$ yields
\begin{equation}\label{eq:area}
 A(K)+S(K,-K)=2\pi,\qquad 2V(K)=A(K)-2\pi/3.
\end{equation}
Indeed $V(K,K,-K)=A(K)/3-V(K)$ and its reflection has the same value.

\subsection{Completion of a prescribed set}
\begin{lemma}[Completion]\label{lem:completion}
Every compact set of diameter one admits a width-one completion.
\end{lemma}
\begin{proof}
Among compact sets of diameter one containing the given set, each
chain has an upper bound, the closure of its union. By Zorn's lemma
there is a maximal such set $M$. A point at distance at most one from
all of $M$ can be adjoined, so $M=\bigcap_{x\in M}\overline B(x,1)$.
In particular $M$ is convex.
The midpoint of a diametral pair has distance at most $\sqrt3/2$ from every site, giving an
interior point. At $p\in\partial M$ the normal cone is generated by the active vectors $p-x$,
$|p-x|=1$. Indeed the cone is closed by compactness and the strict interior test. A separating
vector for a normal outside it could be perturbed slightly toward an interior point to point
strictly inside every active ball while still increasing the supporting functional. Compactness
then permits a small common step, a contradiction. Write any unit normal as $u=\sum a_j(p-x_j)$
with $a_j\ge0$. Since $\sum a_j\ge1$, the ball inequalities give $2u\cdot(p-z)\ge |p-z|^2$ for
every $z\in M$. Thus $p-u\in M$, proving width one.
\end{proof}

\subsection{The containment criterion}
Write $T=S(K,-K)$ and $A=A(K)$. The following is the main result of
Part~\ref{part:contain}.

\begin{theorem}[Tetrahedral containment]\label{thm:containment}
Let $K$ be a convex body of width one in $\R^3$. Suppose that
\begin{equation*}\label{eq:hypothesis}\tag{H}
 T\ge T_{\rm M}:=\frac{\pi\sqrt3}{2}\arccos(1/3),
 \qquad S(L,-K)\le T\quad\text{for every width-one }L.
\end{equation*}
Then $K$ contains the vertices of a regular tetrahedron of edge one.
\end{theorem}

The value $T_{\rm M}$ is computed directly in Section~\ref{sec:tetra}.
The second condition in \eqref{eq:hypothesis} is necessary at a maximizer of $T$, since
the derivative towards $L$ through Minkowski combinations is
$2(S(L,-K)-T)$ by polarization and reflection. In proving containment
we assume just \eqref{eq:hypothesis}.

The proof first finds a unit triangle by controlling gaps in the common
contacts of two sites. We then compare the vertical pressure at its three
corners. In the last case a fourth site meets two corners. The mixed moment
of the resulting patch of normals supplies the final strict inequality.

\subsection{One pressure measure for all tests}
Let $X(n)$ be the unique support point of $K$ with normal $n$, so $X(n)-X(-n)=n$.
Put $\omega=S_{-K}=\SSS(-K,-K)$ and $\MM=\SSS(K,-K)$.
By reflection and symmetry $\MM$ is even with mass $T$. Throughout
Part~\ref{part:contain} we use the measure
\[
 m=2\MM=\sigma-S_K-S_{-K}\quad\text{on }\sph,\qquad m(\sph)=2T.
\]
Since $\SSS(B^3,-K)=\omega+\MM$, for width-one $L$ we have
\[
 S(L,-K)=\int h_L\dd(\omega+\MM)=\int h_L\dd\omega+T/2.
\]
We claim that for every nonempty compact convex set $D$,
\[
  2\int h_D\dd\omega\le T\max_{\sph}w_D,\qquad
  w_D(u)=h_D(u)+h_D(-u).
\]
Indeed, if $d=\max w_D=\operatorname{diam}D>0$, complete $d^{-1}D$ to
a width-one body $L$ by Lemma~\ref{lem:completion}. Then
$h_D\le d h_L$ and $\int h_L\dd\omega\le T/2$ by \eqref{eq:hypothesis}.
For a singleton use $\int n\dd\omega(n)=0$, by the divergence theorem.

\begin{lemma}[Equilibrium on diameters]\label{lem:pressure}
Under \eqref{eq:hypothesis} there is a positive measure $\gamma$ on $\mathbb S^2\times\mathbb S^2$ of mass $T$
with even second marginal $\lambda$ such that
\begin{equation}\label{eq:kernel}
 \int v(n)\cdot u\,d\gamma(n,u)=\int v(n)\cdot n\,d\omega(n),
 \qquad X(n)=X(u)\quad\gamma\text{-a.e.}
\end{equation}
The identity holds for all bounded Borel vector fields $v$.
\end{lemma}
\begin{proof}
On the weak-* compact convex set of positive measures of mass $T$ with even
second marginal, the maximum of the left side for continuous $v$ is
$\tfrac T2\max_{n,n'} |v(n)-v(n')|$.
Indeed, put half the mass at each of $(n,u),(n',-u)$ for a maximizing pair and its difference
direction (any direction in case of zero difference). The upper bound follows by integrating the
support function of $D=\operatorname{conv}v(\mathbb S^2)$ against the even marginal. The right
side of \eqref{eq:kernel} is at most $\int h_D\,d\omega$, hence at most this maximum. Separation of vector
measures gives one $\gamma$ for all continuous $v$. More explicitly,
the map $\gamma\mapsto[E\mapsto\int_{E\times\sph}u\,d\gamma(n,u)]$
is weak-* continuous. Its compact convex image contains $n\,d\omega(n)$,
since a separating continuous field would contradict the preceding
bound. Equality of these vector measures gives the identity for all
bounded Borel fields.

Take $v=X$. Then
\[
 \int (h_K(u)-X(n)\cdot u)\,d\gamma=T/2-\int h_K\,d\omega=0.
\]
The integrand is nonnegative, so uniqueness of the support point gives the second assertion.
\end{proof}

\paragraph{Localization.} In a common normal cone $n\cdot u\ge1/2$ because the
two opposite points are at distance at most one. Testing \eqref{eq:kernel} with
$v(n)=\mathbf1_E(n)n$ gives $\omega\le\gamma_1\le2\omega$ for the first marginal.
Disintegrate $d\gamma(n,u)=d\kappa_n(u)\,d\omega(n)$, absorbing the density
in the kernel. For $\omega$-almost every $n$ we have $\int u\,d\kappa_n=n$
and $X(u)=X(n)$ on the support of $\kappa_n$. Hence for any Borel field
of support functions $g_p$, uniformly bounded on the sphere and indexed by
sites $p\in\partial K$,
\[
 g_{X(n)}(n)\le\int g_{X(n)}(u)\,d\kappa_n(u),\qquad
 \int g_{X(n)}(n)\,d\omega(n)\le\int g_{X(u)}(u)\,d\lambda(u).
\]
The first inequality uses sublinearity and needs no normalization of
$\kappa_n$. The second uses the common site. Thus the same measure works
after restricting to any Borel set of sites and for every later choice of
height or marked directions. Conversely, taking $g_p=h_L$ recovers the
second part of \eqref{eq:hypothesis}.

Two sites at distance one are \emph{mates}. Push $\lambda$ forward by
$u\mapsto(X(u),X(-u))$ to get symmetric pressure $\Lambda$ on ordered
diameters. Write $\eta=X_\#\lambda$ and $\nu=X_\#\omega$, of masses $T$ and
$A$ respectively. For every bounded Borel field $a$ on sites,
\begin{equation}\label{eq:equilibrium}
 \int a(p)\cdot(p-y)\,d\Lambda(p,y)=\int a(X(n))\cdot n\,d\omega(n).
\end{equation}
Write $D_i$ for the inward spherical normal cone of $i$, comprising the
directions to its mates. A vertex has $\Omega_i=\sigma(D_i)>0$ for spherical
area $\sigma$. A crease has a nontrivial interval of directions and a smooth
site a single one. On $-D_i$ the map $X$ is constant, so $\omega=\sigma$
there by the determinant formula above. Reflecting the localized test gives, for the pressure
$\mu_i$ sent by a vertex in inward directions,
\begin{equation}\label{eq:vertex}
 \int g\,d\mu_i\ge\int_{D_i}g\,d\sigma
 \quad\text{for every support function }g,\quad\text{with equality for linear }g.
\end{equation}

\subsection{The mixed moment of four contacts}
\begin{lemma}[Four-contact moment]\label{lem:moment}
Let $K$ have width one and take $p_\pm,y_\pm\in K$ with $p_+\ne p_-$,
$y_+\ne y_-$ and $|p_i-y_j|=1$ for $i,j\in\{+,-\}$.
Write $\mathcal P$ for the spherical convex hull of the four differences
$p_i-y_j$ and $w$ for the midpoint of the $p$-chord minus the midpoint
of the $y$-chord. Then
\begin{equation}\label{eq:moment}
 \boxed{\displaystyle\int_{\mathcal P} n\,dm(n)=
 \pm(p_+-p_-)\times(y_+-y_-).}
\end{equation}
The sign is chosen so that the right side has positive scalar product
with $w$. In particular the moment is independent of the interior filling.
\end{lemma}
\begin{proof}
Put $r=(p_+-p_-)/2$ and $s=(y_+-y_-)/2$. The four equations
$|w\pm r\pm s|^2=1$ imply that $w,r,s$ are pairwise orthogonal and
$|w|^2=1-|r|^2-|s|^2\ge1/2$. Thus the four normals lie in the open
hemisphere centered at $w/|w|$. In central projection onto the plane
$w\cdot x=|w|^2$ they are the vertices of a Euclidean rectangle.
In particular adjacent corners share exactly one support site.

As proved above, $X$ is Lipschitz, $Q=dX$ on tangent planes satisfies
$0\le Q\le I$ almost everywhere, and $Q(-n)=I-Q(n)$. Thus
$d m=(1-\det Q-\det(I-Q))d\sigma$.
Use $p=X(n), y=X(-n)$ on the patch. Their tangent derivatives are $Q,-(I-Q)$, respectively.
Vector area and Stokes' formula for Lipschitz maps give
\[
 \int_{\mathcal P}n\,dm
 =\tfrac12\oint_{\partial\mathcal P}(n\times dn-p\times dp-y\times dy)
 =-\oint_{\partial\mathcal P}p\times dy .
\]
In the last equality use $n=p-y$ and $\oint d(y\times p)=0$.
Positive combinations of adjacent corner normals keep their common
support site fixed. Thus $y$ is fixed on two opposite sides, and on the
other two $p=p_\pm$ while $y$ traverses opposite displacements.
This gives the nonzero cross product in \eqref{eq:moment} up to sign.
Since $n\cdot w>0$ throughout $\mathcal P$ and $m\ge0$, the moment
has positive scalar product with $w$.
\end{proof}

\section{Local pressure estimates and separation of the high vertices}\label{sec:high}
We follow the crease, vertex and separation arguments of
\cite[Lemma~3.2, Section~4 and Lemmas~5.4--5.5]{liu}, deriving
the bounds from Lemma~\ref{lem:pressure}. The total pressure is $T$ and the total opposite area is $A$. We compare
them locally. A baseline $B$ will be large enough to bound all smooth
and crease contributions, while $T-BA$ is still positive. The sites
where pressure exceeds $B$ times area must then be vertices. We first
bound their individual excess and then use the distances between them.

The local argument uses only the contact geometry and the pressure
constructed above. We work on the space $\Ga=\partial K$ of sites.
There are at most countably many vertices since their normal regions
have disjoint interiors. For the other sites spherical convexity leaves
only a point or a great-circle interval.

\paragraph{Interior directions.} If $u,v\in D_i$ are distinct, write an interior
point of their shorter arc as $n=\alpha u+\beta v$ with $\alpha,\beta>0$.
Then $\alpha+\beta>1$. For any $i+w\in K$, the balls about $i+u,i+v$ give
$u\cdot w,v\cdot w\ge |w|^2/2$. Thus $|n-w|<1$ unless $w=0$.
The mate $i+n$ is smooth and has only $i$ as mate. In particular a crease
has at most two nonsmooth mates.

\paragraph{Creases.} The bounds on $\gamma_1$ and the common site imply
$\nu\le\eta\le2\nu$. Nonvertices carry no atoms. At smooth sites both
measures agree since the kernel is supported on one normal. Smooth sites
with a nonsmooth mate have zero $\nu$-mass, since $\nu=X(-\cdot)_\# S_K$
and nonsmooth sites have zero surface area. Symmetry excludes pressure
between smooth and nonsmooth sites.

For the following estimates set
\[
 B_1=\tfrac12+\tfrac{\pi}{3\sqrt3},\quad B_e=1.123517,\quad
 C_1=1-\tfrac{\pi}{3\sqrt3}<.39541,\qquad
 \kappa=\tfrac23-\tfrac{\sqrt3}{\pi}.
\]

\subsection{Pressure along creases}
The following decomposition separates pressure due to motion along
a crease from the remainder. We compute both terms using a transverse
unit vector.
For a crease $p$, its outward normals fill a great-circle interval of length
$0<\theta(p)\le\pi/3$. Put
\[
 \psi(\theta)=\frac{\theta-\sin\theta}{2(1+\cos\theta)} .
\]
\begin{lemma}[Pressure on creases]\label{lem:creases}
On the nonvertices there are decompositions $\nu=\nu^s+\nu^r$ and $\eta=\eta^s+\eta^r$
into nonnegative measures. The superscript $s$ denotes the contribution
from motion of the site along the crease and $r$ the remainder. The former
is supported on creases, with densities
\begin{equation}\label{eq:crease-speed}
 d\nu^s=(2\tan(\theta/2)-\theta)\,d\mathcal H^1,\qquad
 d\eta^s=2\psi(\theta)\,d\mathcal H^1 .
\end{equation}
Moreover, $\eta^s\le B_e\nu^s$ and $\eta^r\le B_1\nu^r$.
\end{lemma}

\begin{proof}
On smooth sites assign both equal measures to the remainder. Extend all
four components by zero on the vertices.

\par\emph{Resolving the endpoint loads.}
Label the endpoints $n_0,n_1$ measurably. Indeed the graph of the normal
cones on the sphere is compact, and the maximum chord length of a fiber
is upper semicontinuous. Excluding the countably many vertices, positive
length characterizes creases. The lexicographically ordered maximizing pair
then has a Borel graph and is unique, hence is Borel by the Borel injection
theorem. By the interior direction argument and symmetry, only
$p-n_0,p-n_1$ can receive pressure from $p$. For angular distance $t$ from $n_0$,
write
\[
 n=U_0n_0+U_1n_1,\qquad
 U_0=\frac{\sin(\theta-t)}{\sin\theta},\qquad
 U_1=\frac{\sin t}{\sin\theta},\qquad H=U_0+U_1 .
\]
Here $H$ is used only in this calculation.
Over any Borel family $\mathcal U$ of creases the load to endpoint $j$ is
$\int_{X^{-1}(\mathcal U)}U_j\,d\omega$. Indeed in \eqref{eq:equilibrium} use the field
$(n_j-\cos\theta\,n_{1-j})/\sin^2\theta$ on the portion of $\mathcal U$
with $\theta\ge1/k$, and zero elsewhere. Pass to the limit by positivity.
Thus the area and pressure on this family are obtained by integrating
$1$ and $H$ against the same measure.

\par\medskip\noindent\emph{A chart for disjoint intervals.}
In rotated coordinates use $(s,z)\mapsto(s,z,1)/|(s,z,1)|$.
Partition the creases into countably many Borel classes in which the full
normal intervals appear as straight segments in a fixed bounded coordinate
box, crossing a fixed strip $-\delta\le s\le\delta$ with both ends outside
it. This follows by using a countable dense set of frames, integer box
sizes and positive rational $\delta$, taking the first choice that works.
A frame centered at the midpoint and aligned with the interval gives the
required strict conditions, which persist under small rotations.

In one class the point with normal $(0,y,1)/|(0,y,1)|$ is denoted by $P(y)$.
The heights $y$ for which $P(y)$ is in the class form a Borel set $Y$.
The Lipschitz map $P$ is one-to-one there. Write the segments as
$z=y+s k(y)$ with endpoints at $s_-(y),s_+(y)$. Their disjointness
at $\pm\delta$ gives $\delta|k(y)-k(y')|\le |y-y'|$. Extend $k$
Lipschitzly to the bounded height interval. On
$\{(s,y):y\in Y,\ s_-(y)\le s\le s_+(y)\}$ put
\[
 b=(s,y+sk,1),\qquad N=b/|b|,\qquad e=(-k,1,-y)/|(-k,1,-y)|.
\]
The vector $e$ is normal to the plane of the great circle. Thus the
transverse derivative is
\[
 J=e\cdot N_y=-e'\cdot N
    =\frac{1+s k'(y)}{|b|\sqrt{1+k^2+y^2}} .
\]
For fixed $s$ the heights $y+sk(y)$ increase on the slice where the
segments reach $s$, since a reversal forces an intersection. Differentiating
along density points of that slice gives $1+sk'\ge0$ almost everywhere
there. By Fubini, for almost every $y$ this holds almost everywhere in its
segment. The numerator is affine in $s$ and equals one at zero. Thus $J$
is positive in the interior and nonnegative at the ends.

\par\medskip\noindent\emph{Area and motion.}
The map $N$ is injective on the parameter set and has area Jacobian
$|N_s|J$ there. The endpoint graphs are planar null sets by Fubini.
The area formula and positivity therefore allow differentiation of $X$
at almost every parameter pair. Differentiating $X(N(s,y))=P(y)$ at
density points gives $QN_s=0$ and $QN_y=P'$, where $Q=dX$. The equality
of derivatives holds because a differentiable difference vanishing on a
set of density one has zero differential. By symmetry, $Qe=\rho e$
for some $0\le\rho\le1$. In particular $P'=\rho J e$ and $v=|P'|=\rho J$.
Changing from $s$ to angle separately on each segment, with
$|dt/ds|=|N_s|$, now gives
\[
 d\sigma=J\,dt\,dy,\qquad d\omega=(J-v)\,dt\,dy,\qquad
 dm=v\,dt\,dy .
\]
The last two identities use $\det(I-Q)=1-\rho$ and $\det Q=0$.
For almost every $y$, $J=-e'\cdot N$ is linear in the normal and hence
continuous in $t$. Consequently $J\ge v$ up to both ends. With
$d_j=J(j\theta)-v$ we have the exact splitting
\[
 J-v=v(H-1)+d_0U_0+d_1U_1 .
\]
Both terms are nonnegative since $H=\cos(t-\theta/2)/\cos(\theta/2)\ge1$.
Integrating the first term and the remaining sum separately defines the
two area components. Multiplication by $H$ gives their pressure components.
All formulas apply with an arbitrary nonnegative Borel weight on $P(y)$.

\par\medskip\noindent\emph{Bounds on the two ratios.}
Set $a=\theta/2$. Integrating $H$ and $H^2$ in $t$ gives respectively
$I_1=2\tan a$ and $I_2=a\sec^2a+\tan a$. The first term above contributes
$v(I_1-\theta)$ to area and $v(I_2-I_1)=2v\psi(\theta)$ to pressure per
unit $dy$. The length formula for $P$ sends $v\,dy$ to arclength, proving
\eqref{eq:crease-speed} upon summing the classes. Reflection in the midpoint
exchanges $U_0,U_1$, so for the remainder the ratio is
$I_2/I_1=1/2+\theta/(2\sin\theta)\le B_1$ wherever defined. For the other term
\[
 \frac{I_2-I_1}{I_1-2a}
 =\frac12\left(\frac{af'(a)}{f(a)}-1\right),\qquad f(a)=\tan a-a.
\]
The Taylor coefficients of $f$ are nonnegative by $\tan'=1+\tan^2$.
Thus $\log f(\exp u)$ is convex by H\"older's inequality for the series, so
$af'/f$ increases. At $a=\pi/6$ the displayed ratio is
$(2\pi-3\sqrt3)/(3(2\sqrt3-\pi))<B_e$.
\end{proof}

\paragraph{A weighted estimate.}
For a Borel family $\mathcal U$ of creases let $G_{\mathcal U}$ be the union
of the open outward normal intervals. This is Borel by the endpoint labels.
Since $2\psi(\theta)/\theta=(1-\sin\theta/\theta)/(1+\cos\theta)$ increases
to $\kappa$, the formula for $m$ gives, for $w\ge0$ Borel,
\begin{equation}\label{eq:speed}
 \int_{\mathcal U}w\,d\eta^s
 \le\kappa\int_{\mathcal U}w\theta\,d\mathcal H^1
 =\kappa\int_{G_{\mathcal U}} w(X(n))\,dm(n).
\end{equation}
The opposite of an interior normal supports a smooth mate, so this union
misses its antipode. Evenness and $m(\sph)=2T$ bound the total speed
pressure $\Pi$ by $\kappa T$.

\paragraph{Return to a fixed vertex.}
Restrict to the heights for which $P(y)-n_0=p_0$ is a prescribed vertex,
interchanging endpoints if needed. On this set $e\cdot(P-p_0)=0$.
Differentiation at density points gives $J(0)=-e'\cdot n_0=e\cdot P'=v$.
This argument needs no regularity of the moving endpoint labels.
Thus $d_0=0$ and the remaining area density is $d_1 U_1$.
The speed contribution is divided equally between endpoints. The remainder
load at the fixed vertex is at most half the remainder pressure, since
$\int U_0U_1\,dt\le\int U_1^2\,dt$ by symmetry and Cauchy--Schwarz.
Relative to the remainder area the coefficient is
\begin{equation}\label{eq:crease-end}
 \frac{\int_0^\theta U_0U_1\,dt}{\int_0^\theta U_1\,dt}
 =\frac{\sin\theta-\theta\cos\theta}{2\sin\theta(1-\cos\theta)}
 \le C_1 .
\end{equation}
Indeed the middle expression is half the ratio of the integrals of
$t\sin t$ and $\cos t-\cos 2t$ from zero to $\theta$. The reciprocal
of the integrand ratio is
$(\sin x/x)(4\cos x-\sec x)/2$ for $x=t/2$, positive and decreasing.
Thus the ratio is largest at $\pi/3$. Summing the classes shows that the
return from creases to $p_0$ is bounded as a measure by both $\eta/2$
and $\eta^s/2+C_1\nu^r$. If both mates are fixed vertices, the same
argument at the other endpoint gives $d_1=0$ as well.

\subsection{The surplus at a vertex} For any site put $m_i=\eta(\{i\})$ and
$\Omega_i=\nu(\{i\})=\sigma(D_i)$. Thus $m_i\ge\Omega_i$ and both
vanish at a nonvertex. Set
\[
 B=\frac{\pi}{12\sqrt3(1-\sqrt3/2)},\quad S_i=m_i-B\Omega_i,\quad
 H=\{i:S_i>0\},\quad G=.03880,\quad S_0=.01932 .
\]
We call the members of $H$ \emph{high vertices} and the remaining
vertices \emph{low vertices}. The term refers to the surplus $S_i$,
independently of any choice of vertical coordinate. For a spherical triangle in $D_i$
let $t$ be its squared chord sum
minus two, $O$ its area and $L$ the linear form taking value one on its three corners. Put
$U=\int L\,d\sigma$ on the triangle and $T_i=U-BO$. The triangle is balancing if $t>0$ and
$L\ge1$ throughout $D_i$.

\subsection{Chord and triangle estimates}

\paragraph{A local chord estimate.} Suppose $L(n)=e\cdot n/c_0\ge1$ on a closed convex part of a normal disk,
where $|e|=1$ and $c_0>0$. Take a nondegenerate chord of length
$2\sin\theta\le1$ with endpoints in this part on $L=1$.
On the side away from the pole $e$, the integral of $L-B$ is
nonpositive. Either side is allowed when the pole lies on the chord.

Indeed, in central projection to the tangent plane at $e$ the density
$c_0^{-1}(1+r^2)^{-2}-B(1+r^2)^{-3/2}$ decreases radially since
$3Bc_0\sqrt{1+r^2}\le3B<4$. Replacing it by its value on the chord
increases the integral. The projected segment has a concave height
above the chord, zero at both ends. Symmetrize it and scale the chord
to $[-1,1]$. On $[0,1)$ the ratio of this height to $1-s$ increases
by concavity. Its covariance with the decreasing chord density for
weight $1-s$ is nonpositive.

It therefore suffices to use this triangular weight.
The projected half-length is $\sin\theta/c_0$, and the test is
\[
 \frac{\int_0^1(1-s)(\cos^2\theta+s^2\sin^2\theta)^{-2}ds}
 {\int_0^1(1-s)(\cos^2\theta+s^2\sin^2\theta)^{-3/2}ds}
 =\frac{\theta\tan\theta}{2(1-\cos\theta)}\le B .
\]
The logarithmic derivative $1/\theta-1/\sin\theta+\tan\theta$ is positive since
$\theta-\sin\theta<\theta(1-\cos\theta)<\theta\sin\theta\tan\theta$.
The maximum at $\pi/6$ is $B$.

\paragraph{Scalar functions.} Put $t_0=.4489$. For $0<t\le1$ use the following
functions, extended by continuity at zero.
\[
\begin{aligned}
 P(t)&=\sqrt{2t/(3-t)},&
 P_0(t)&=\frac{\sqrt{2/3}\,t}{\sqrt{1-(3-t)^2/12}},&\quad p_*(t)&=P(t)/\sqrt6,\\
 D(t)&=\tfrac12\sqrt{t(3-t)},&
 E(t)&=\tfrac{2+t}{6}\sqrt{(7-t)/3},&
 F(t)&=\frac{\arcsin(\sqrt{t}/2)}{\sqrt{t(1-t/4)}} .
\end{aligned}
\]
Define
\[
\begin{aligned}
 I(t)&=\pi t/18+t(F(1)-F(t))/(2\sqrt3),&
 o(t)&=2\arctan\frac{2D(t)}{6-t},\\
 A(t)&=\frac{2F(1)+(2-t)F(t)}{3-t},&
 u(t)&=D(t)A(t),\\
 s(t)&=u(t)-B o(t),& J(t)&=s(t)/D(t),\qquad s_+(t)=E(t)[J(t)]_+ .
\end{aligned}
\]

\subsection{Pressure on a spherical triangle}
To estimate vertex pressure we apply \eqref{eq:vertex} on spherical triangles. Fix the
vertex $i$ and abbreviate $\mathcal D=D_i$, $\mu=\mu_i$. All chords in
$\mathcal D$ have length at most one, since they join directions to mates.

\paragraph{Finite majorants.}
For Borel data $f\colon\mathcal D\to[0,1]$ set
\[
  M_f(n)=\inf\{v\cdot n:v\cdot w\ge f(w)\text{ for every }w\in\mathcal D\}.
\]
We have
\[
                 \int f\dd\mu\le\int_{\mathcal D} M_f\ds .
\]
Indeed $2a$ is feasible for any $a\in\mathcal D$, since $a\cdot w\ge1/2$.
Restrict to $|v|\le N$ with $N\ge2$. The negative of this restricted
infimum is a support function. Apply \eqref{eq:vertex} and then let $N$ increase,
using the bounds zero and two on the majorants.

Choose nested finite samples so that the pairs $(w,f(w))$ from their
union are dense in the graph of $f$. Include any prescribed marks in the
first sample. In the plane $a\cdot x=1$ project each
sample ray to $w/(a\cdot w)$ and give it height $f(w)/(a\cdot w)$.
An affine majorant on this plane is the restriction of a feasible
linear form for the sample. Triangulating the upper faces of the lifted
convex hull therefore computes the finite majorant on the spherical
sample polygon. On each cell with corners $n_1,n_2,n_3$ it is
$\sum_j\lambda_j(n)f(n_j)$, where $n=\sum_j\lambda_j(n)n_j$ and
$\lambda_j(n)\ge0$.

The integrals of these finite majorants over the sample polygons converge
to $\int_{\mathcal D} M_f\ds$. In fact, a neighborhood of any interior
direction $n$ eventually lies in the sample polygon, by approximating
three directions surrounding it. Feasible vectors with $v\cdot n\le3$
are then uniformly bounded. Otherwise a limit of their unit directions
would be nonnegative on this neighborhood and orthogonal to $n$.
Approximate minimizers therefore have a convergent subsequence. Its
limit is feasible on the whole graph by nesting and density. Since the
finite infima increase and are bounded above by $M_f(n)$, they converge
to $M_f(n)$. After extension
by zero the functions take values in $[0,2]$, and the boundary of the
convex disk has zero area. Only the area integrals need to converge.

\paragraph{Triangle comparison.}
On a cell put $t_{jk}=|n_j-n_k|^2$, $t=\sum_{j<k}t_{jk}-2$ and
$\delta=|\det(n_1,n_2,n_3)|$. For $\ell_j\ge0$, $\sum_j\ell_j=1$, set
\[
 y=\sum_j\ell_j n_j,\qquad
 Z=|y|^2=1-\sum_{j<k}t_{jk}\ell_j\ell_k\ge\tfrac23 .
\]
Under $n=y/\sqrt Z$ the coefficients are $\lambda_j=\ell_j/\sqrt Z$,
and the area element is $\delta Z^{-3/2}\dd\ell_1\dd\ell_2$ by the scalar
triple product. Thus $(U-\rho O)/\delta$ is the simplex integral of
$Z^{-2}-\rho Z^{-3/2}$. For $0\le\rho\le\sqrt{3/2}$ this integrand is
increasing and convex in $1-Z$. Its derivatives have the signs of
$2-\tfrac32\rho\sqrt Z$ and $6-\tfrac{15}4\rho\sqrt Z$.
The integral is consequently symmetric, increasing in each squared
chord and convex on the entire cube $[0,1]^3$.

If $t\le0$, increase the coordinates to sum two and use convexity at
the permutations of $(1,1,0)$. At that triple the two simplex integrals
are $\int_0^1(1-s)(1-s+s^2)^{-j}ds$, with values
$\tfrac13+2\pi/(9\sqrt3)$ for $j=2$ and $2/3$ for $j=3/2$.
Their ratio is $B_1$, so $U\le B_1 O$.

If $t>0$, the squared chords form a convex combination of permutations
of $(1,1,t)$. We have
\[
                 D(t)\le\delta\le E(t)\le1/\sqrt2 .
\]
Indeed the Gram matrix has entries $1-t_{jk}/2$, with $t_{jj}=0$.
Its log determinant is concave, as the second derivative in a symmetric
direction $H$ at $M$ is $-\operatorname{tr}((M^{-1/2}HM^{-1/2})^2)$.
The model matrices are positive definite with determinant $D(t)^2$.
Taking their convex combination proves the lower bound. Averaging the
actual matrix over permutations can only increase the determinant and
gives eigenvalues $h,h,3-2h$, where $h=(2+t)/6$. Their product equals
$E(t)^2$ and increases up to $1/2$.

For clarity, the solid angle and vector integral of the cell are
\[
 O=2\arctan\frac{2\delta}{6-t},\qquad
 \int_{\rm cell} n\ds
    =\sum_{\rm cyclic}F(t_{jk})\,n_j\times n_k ,
\]
where the vertices are ordered positively. For the area, integrate
$(n_1\times n)\cdot dn/(1+n_1\cdot n)$ around the boundary. In polar
coordinates about $n_1$ this form is $(1-\cos r)\,d\phi$, so only the
opposite edge contributes. Write that edge as $n_2\cos s+e\sin s$,
$0\le s\le\alpha$, with $e$ a unit tangent. If
$(a,b,c)$ are the coordinates of $n_1$ in the basis $(n_2,e,n_2\times e)$,
the substitution $q=\tan(s/2)$ gives the primitive
$2\arctan(cq/(1+a+bq))$ starting at zero.
At $\alpha$ the tangent of half the area is
$\delta/(1+\sum_{j<k}n_j\cdot n_k)$ as claimed.
The vector formula follows by integrating $\tfrac12 n\times dn$ along
each edge, since an edge of angle $\alpha$ has coefficient
$\alpha/(2\sin\alpha)$.

In the model $t_{12}=t_{13}=1$, $t_{23}=t$, the vector representing $L$
is $((2-t)n_1+n_2+n_3)/(3-t)$. The two formulas give $O=o(t)$ and
$U=D(t)A(t)=u(t)$. Thus for every triangle with $t>0$ the determinant
bound and the convex comparison give
\begin{equation}\label{eq:triangle}
 O\ge o(t),\qquad
 \frac{U-\rho O}{\delta}\le A(t)-\rho\,o(t)/D(t)=:J_\rho(t)
 \qquad(0\le\rho\le\sqrt{3/2}).
\end{equation}
The simplex formula shows that $J_\rho$ is increasing and convex on
$[0,1]$ with the limiting value at zero. In particular $J_{B_1}(0)=0$.

\subsection{The balancing triangle}
\begin{lemma}[Balancing triangle]\label{lem:balance}
If $m_i>B_1\Omega_i$ there is a balancing triangle. For every balancing
triangle, including a prescribed one, $\|L\|\le\sqrt{3/2}$ and
\begin{equation}\label{eq:balance}
 m_i\le U+B_1(\Omega_i-O),\qquad
 S_i+\int(L-1)\dd\mu_i\le T_i .
\end{equation}
\end{lemma}
\begin{proof}
Apply the finite construction to $f=1$. The plane $L=1$
through the vertices of each cell has the entire sample on the side
$L\ge1$. If $t>0$, the largest squared chord is at most one and the
other two sum to more than one. The flat triangle is acute. The foot
from zero to its plane is the circumcenter and lies in its interior.
The plane inequality makes this foot the unique closest point of the
Euclidean convex hull of the sample to zero. Its direction is interior
to the spherical cell, so at most one cell has $t>0$. At the foot
$Z\ge2/3$ gives the asserted norm bound.

When $m_i>B_1\Omega_i$, for all large samples the exceptional cell
must exist, with $U-B_1O$ bounded below by a fixed positive number.
The simplex integral is bounded, so $\delta$ stays away from zero.
Take a limit of the three vertices. The limiting triangle has positive
excess, hence $t>0$, and the plane inequality holds on $\mathcal D$ by
density. This proves existence. Conversely include the three corners
of any prescribed balancing triangle in every sample. They belong
to a common upper face, since $L$ is feasible with equality there.
The contact points in its plane lie on a circle. We can triangulate
the face retaining the prescribed cell, so every other cell satisfies
$U\le B_1 O$. Summation and passage to the limit prove the first
bound in \eqref{eq:balance}.

By equality for linear tests in \eqref{eq:vertex},
\[
 S_i+\int (L-1)\dd\mu_i=\int_{\mathcal D}(L-B)\ds .
\]
Project centrally about the pole of $L$. The projected triangle contains
the center of the bounding circle in its interior. Its complement in
the projected disk is the union, up to edges, of the three regions
beyond its sides. Each has nonpositive integral by the chord estimate.
The integral on the triangle is $T_i$, proving the second bound.
\end{proof}

\paragraph{Area required by a high vertex.}
Write $\delta_*=1/\sqrt2$, $U_*=u(1)=\tfrac{\pi}{6}\sqrt{3/2}$,
$O_*=o(1)=3\arccos(1/3)-\pi$ and $S_*=U_*-BO_*$. For a high vertex and
any balancing triangle,
\[
 t>t_0,\qquad
 0<S_i\le T_i\le S_*\frac{t-t_0}{1-t_0}
           <.01932\frac{t-.4489}{.5511},\qquad
 \Omega_i\ge O>.38088+8.81T_i .
\]
Indeed $B>B_1$, so \eqref{eq:balance} gives $0<S_i\le T_i$. We have
\[
 .01931529<S_*<.01931530,\qquad
 .3808852<o(t_0)<.3808854,\qquad u(t_0)/o(t_0)<1.12806<B .
\]
Thus $J_B(t_0)<0$. By \eqref{eq:triangle}, $J_B(t)>0$, and interpolation between
$t_0$ and one followed by $\delta\le\delta_*$ proves the surplus bound.
The derivative $o'(t)=(2-t)/((4-t)\sqrt{t(3-t)})$ is positive decreasing.
The chord of $o$ gives $O\ge o(t_0)+(O_*-o(t_0))T_i/S_*$, as required.

In addition, $T_i\le E(t)[J_B(t)]_+=s_+(t)$ by \eqref{eq:triangle}. Both factors
increase weakly. At $t_1=.82^2$ the explicit formulas give
\[
      s_+(t_1)<.00628,\qquad u(t_1)/o(t_1)<1.14135 .
\]
Hence $t\le t_1$ gives $T_i<.00628$ and $U/O<1.1414$, the latter by
\eqref{eq:triangle} with $\rho=1.1414$ and monotonicity of $J_\rho$. By \eqref{eq:balance} this also
bounds $m_i/\Omega_i$ by $1.1414$.

\subsection{Pressure in a transverse direction}
Let $z$ be a linear form of norm one and write
$\Sigma=\int|z|\dd\mu_i$, $I_z=\int_{\mathcal D}|z|\ds$ and
$E=(\Sigma-I_z)/2\ge0$ by \eqref{eq:vertex}. We claim that
\[
            \Sigma-.36E\ge5.3993(m_i-B_1\Omega_i) .
\]
Set $K_*=(\pi/18)/(U_*-B_1O_*)>5.3993$.
For any spherical triangle, put $z_j=z(n_j)$. We first show
\[
 .82\sum_j|z_j|\int_{\rm cell}\lambda_j\ds
     +.18\int_{\rm cell}|z|\ds\ \ge\ K_*(U-B_1O).
\]
Only $t>0$ requires proof. By \eqref{eq:triangle}, $K_*(U-B_1O)/\delta\le
t\pi/(18\delta_*)$ since $J_{B_1}(0)=0$. Write
\[
 M_j=\frac1\delta\int_{\rm cell}\lambda_j\ds
      =\int \ell_j Z^{-2}\dd\ell_1\dd\ell_2,\qquad
 M_*=\frac{U_*}{3\delta_*}>.302 .
\]
At three unit chords $M_j=M_*$ by symmetry. Each partial derivative
with respect to a squared chord lies between zero and
$2(3/2)^3/60=.1125$, since the integral of
$\ell_j\ell_k\ell_l$ with $k\ne l$ on the simplex is at most $1/60$.
The chord deficits sum to $1-t$, so
$M_j\ge M_*-.1125(1-t)\ge M_*(1+t)/2\ge M_*\sqrt t$.

Reverse $z$ if necessary so that $a=\sum_j(z_j)_+$ and
$b=\sum_j(-z_j)_+$ satisfy $a\ge b$. Replacing $|z|$ by $z$ in
the second integral bounds the left side divided by $\delta$ below
by $M_*\sqrt t\,(a+.64b)$. For cyclic indices put
$v_j=n_k\times n_l$ and $R=\sqrt3/2$. Duality gives
$|\sum z_jv_j|=\delta$. We have $|v_j|\le R$ and
\[
 -v_j\cdot v_k=n_j\cdot n_k-(n_j\cdot n_l)(n_k\cdot n_l)
 \le R^2(1-2t/3)
\]
because each squared chord is at least $t$. Grouping by sign gives
\[
 \delta\le R\sqrt{(a+b)^2-4tab/3}
         \le R\sqrt{(3-t)/2}\,(a+.64b).
\]
The square root is convex in $b$, being the norm of the sum of two
vectors of lengths $a,b$ with cosine $1-2t/3$. The affine bound holds
at $0$ and $a$ since $1.64>\sqrt{8/3}$.
As $\delta\ge D(t)=\delta_*\sqrt{t(3-t)/2}$, our lower bound is at least
$tM_*\delta_*/R=t\pi/(18\delta_*)$. This proves the cell inequality.

Finally apply the finite majorant construction to
$f(n)=1-.82|z(n)|/K_*\in[0,1]$. On each cell the integral of the majorant
is bounded above by $B_1 O+(.18/K_*)\int_{\rm cell}|z|\ds$.
Summing and taking the area limit gives
$m_i-.82\Sigma/K_*\le B_1\Omega_i+.18I_z/K_*$.
This yields the claim since $\Sigma-.36E=.82\Sigma+.18I_z\ge0$.

The scalar comparisons here can be verified using $\pi=6\arcsin(1/2)$,
$O_*=o(1)$ and the formulas above. For $0\le x\le1/2$, retaining terms
through degree $31$ in the series for $\arcsin x$ and $\arctan x$ leaves
an error at most $x^{33}/(1-x^2)$ in either case.

\paragraph{Returns to a specified vertex.} One specified atom has mass $l_1\le C_1\Omega_i$. For two distinct marks we prove the refinement
\begin{equation}\label{eq:marks}
 l_1\le .39541\Omega_i,\qquad l_1+l_2\le .429m_i+.276463\Omega_i
\end{equation}
in Appendix~\ref{app:marks}. Thus the return $R_i$ to a fixed vertex $i$, defined by
$R_i(E)=\Lambda(E\times\{i\})$, satisfies on all sites
\begin{equation}\label{eq:return}
 R_i\le\tfrac12\eta,\qquad
 R_i\le C_1(\nu-\nu^s)+\tfrac12\eta^s
 \le .39541\nu+.1481\eta^s .
\end{equation}
Here the speed measures are extended by zero off creases. On vertices,
use the one-mark bound of Appendix~\ref{app:marks} and
$C_1\Omega_j\le m_j/2$. Smooth sites send no pressure to a vertex.
On creases use the fixed-vertex estimate following \eqref{eq:crease-end},
then $\nu^s\ge\eta^s/B_e$ and $1/2-C_1/B_e<.1481$.

\paragraph{The signed surplus.} Put $\Dtot=B\nu-\eta$. Off $H$ we have
$\Dtot\ge .0041\eta^s$ since $B/B_e-1>.0041$. For every finite set
of sites $P$,
\begin{equation}\label{eq:surplus}
 \sum_{i\in P}S_i=T-BA+\Dtot(\partial K\setminus P),\qquad
 T-BA>G+(1+B)(T-\TM).
\end{equation}
Indeed $\TM-B(2\pi-\TM)>.03880556$. The area bound makes $H$ finite.
Taking $P=H$ gives $s=\sum_H S_i>G>2S_0$, hence $|H|\ge3$.

\subsection{Separation by the variance of the mates}
We now bound the number of high vertices and their mutual distances.
For the scalar estimates we use supporting vectors and polynomial
inequalities on a half-line.
A $b$-triple at $p$ consists of three mates whose three squared mutual
distances sum to at least $2+b^2$. The corners of a balancing triangle
give actual mates by translation. Each high vertex therefore has a
$.67$-triple.

\begin{proposition}[Separation and cardinality]\label{prop:high}
Under \eqref{eq:hypothesis}, the high vertices satisfy
\begin{equation}\label{eq:separation}
 3\le |H|\le4,\qquad
 |i-j|>.74+.16\min\bigl(1,(S_i+S_j)/S_0\bigr)
 \qquad(i\ne j\in H).
\end{equation}
If $|H|=4$, every site outside $H$ has at most two mates in $H$.
\end{proposition}

The lower bound follows from \eqref{eq:surplus}. For the separation estimate we
compare two probability distributions on triples of mates. We then
apply an affine dependence argument to rule out five high vertices.

\paragraph{Two distributions of mates.}
The separation bound is automatic at distance one. Let $p,p'$ be
distinct sites with $d=|p-p'|<1$ and put $a=(p-p')/d$.
Choose any acute triangle of mates $y_i$ at $p$ and write $v_i=p-y_i$.
Then $a\cdot v_i\ge d/2$. For a random choice $Y$ among the $y_i$ let
\[
 g=.9,\qquad
 F_p=2g\bigl(a\cdot(p-\mathbb EY)-d/2\bigr)
       +\mathbb E|Y-\mathbb EY|^2 .
\]
Use the direction $-a$ and an independent choice $Y'$ at $p'$.
With $w=\mathbb EY'-\mathbb EY$ one has
\[
 F_p+F_{p'}=\mathbb E|Y'-Y|^2+g^2-|w-ga|^2\le1.81 .
\]
Every $b$-triple used below is acute since the smaller two squared sides
sum to more than one.

The foot of zero on the plane of the $v_i$ is their circumcenter. It lies
inside the triangle and is nonzero, since all $v_i\cdot v_j\ge1/2$.
Thus the $v_i$ form a basis. The coordinates of $a$ have both signs.
Indeed all $a\cdot v_i>0$, and if $a$ were in the positive cone it would
be an outward normal at $p$. Then $p-a\in K$ by width and $p'$ would be
interior to this chord, impossible for a site with a mate.
Scale the coordinates to get
\[
 \sum_i\xi_i v_i=L a,\qquad L>0,\qquad
 \sum_i\xi_i^+=1,\qquad q=\sum_i\xi_i^-<1,\qquad
 \xi_i^\pm=\max(\pm\xi_i,0).
\]
The bound on $q$ follows by taking the scalar product with the circumcenter,
whose scalar product with $a$ is positive and with each $v_i$ is the same
positive number. Use probabilities $\xi_i^+$ for $Y$. With
$\tau_{ij}=|v_i-v_j|^2$ and $D\ge d$ this gives
\[
 \begin{aligned}
 F_p&\ge J_\xi(\tau,D)
   :=V+g\bigl(2L-D(1-q)\bigr),\\
 V&=\sum_{i<j}\xi_i^+\xi_j^+\tau_{ij},\qquad
 L^2=(1-q)^2-\sum_{i<j}\xi_i\xi_j\tau_{ij}.
 \end{aligned}
\]
Indeed $a\cdot\sum_i\xi_i^+v_i\ge L+qd/2$.
For fixed $\xi$ the lower bound is concave in the squared sides and affine
in $D$. The constraints $\tau_{ij}\le1$, $\sum\tau_{ij}\ge2+b^2$ form a
simplex with vertices $(1,1,1)$ and the permutations of $(1,1,b^2)$.
All four come from acute triangles on the unit sphere, so the square root
defining $L$ is valid throughout.

\paragraph{Scalar tests.}
We claim $J_\xi(\tau,D)>R$ for each column of Table~\ref{tab:variance}.
\begin{table}[htbp]
\centering
\caption{Parameters and strict lower bounds for the variance test.}\label{tab:variance}
$\displaystyle
\begin{array}{cccccc}\toprule
 b&.67&.82&.67&1&.67\\
 D&.74&.85&.85&.90&.90\\
 R&.905&.958&.854&.9815&.8287\\ \bottomrule
\end{array}
$
\end{table}
It suffices to check the simplex vertices. At a trial triangle use unit
vectors $v_i$ realizing its squared sides. The expression $L$ is now
$|\sum_i\xi_i v_i|$.

With a single positive coefficient $\xi_1=1$, the smallest $L$ occurs
when one of the two squared sides from $v_1$ is reduced to $b^2$, by the
signs in $L^2$. Take $\tau_{12}=b^2$. Put $s=(v_2+v_3)/\sqrt3$ and
choose a unit normal $n$ to $v_2,v_3$ pointing towards $v_1$. Projection
on the orthonormal basis $s,v_2-v_3,n$ gives
\[
 s\cdot v_1=(3-b^2)/(2\sqrt3),\qquad
 n\cdot v_1=b\sqrt{1-b^2/3}.
\]
Test the norm against $(D/\sqrt3)s+\sqrt{1-D^2/3}\,n$. Its products
with $v_2,v_3$ are both $D/2$, so the negative coefficients cancel and
\[
 J_\xi\ge \frac{gb}{3}\bigl(2\sqrt{(3-b^2)(3-D^2)}-bD\bigr)>R+.0002 .
\]

With positive coefficients $x,1-x$, put $U=xv_1+(1-x)v_2$,
$V=1-|U|^2$ and $c=U\cdot v_3$. Test $|U-qv_3|$ against the unit vector
with component $D/2$ along $v_3$ and transverse part parallel to the
projection of $U$. Thus
\[
 J_\xi\ge \Phi_D(V,c)
 =V+g\bigl(\sqrt{(4-D^2)(1-V-c^2)}-D(1-c)\bigr).
\]
If $c=1/2$, concavity reduces $0\le V\le1/4$ to its two ends, both
giving more than $R+.0001$ in each column. These radical checks follow
by squaring. For $c\ne1/2$ the shortened side meets $v_3$, so relabel to take $\tau_{13}=b^2$. Then
$V=x(1-x)$ and $c=(1+(1-b^2)x)/2$. It suffices to prove positivity of
\[
 P(x)=g^2(4-D^2)(1-V-c^2)-\bigl(R-V+gD(1-c)\bigr)^2 .
\]
On each interval $[l,r]$ below, substituting $x=(l+ru)/(1+u)$ gives
the following coefficients of $10^4(1+u)^4P(x)$ in increasing order,
rounded down by direct expansion.
\[
 \begin{array}{cc|c|rrrrr}
 b&D &[l,r]&0&1&2&3&4\\ \hline
 .67&.74 &[0,1] &5646&16221&1856&1307&25\\
 .82&.85 &[0,3/4]&1941&7220&2341&282&55\\
 .82&.85 &[3/4,1]&55&203&478&453&83\\
 .67&.85 &[0,1]&4621&14565&1110&1225&59\\
 .67&.90 &[0,1]&4159&13858&862&1248&86
 \end{array}
\]
All are positive, including the leading coefficient which tests $x=r$.
This proves the claim.

\paragraph{Coupling the two triangles.}
The first column of Table~\ref{tab:variance} gives separation $>.74$ for high sites, since
$2(.905)=1.81$. The second and third give separation $>.85$ if either
has an $.82$-triple. To recover the variation with surplus, let
$z_i=S_i/S_0$. The bound $S_i\le T_i\le S_0(t-.4489)/.5511$ gives
$\sum(1-\tau_{jk})=1-t\le.5511(1-z_i)$. Thus the barycentric weight of
the regular triangle in the $.67$ simplex is at least $z_i$.

For a pair $i,j$, realize both barycentric decompositions on $[0,1]$,
putting the regular part for $i$ first and that for $j$ last. On the union
of $[0,z_i]$ and $[1-z_j,1]$ assign $D=.90$. At least one triangle there
is regular, so the last two columns give a sum greater than $1.81$.
Elsewhere assign $D=.74$ and use the first column. At the mean value
$\overline D=.74+.16\min(1,z_i+z_j)$ the sum of the two lower bounds
on the actual squared sides is therefore greater than $1.81$ by concavity.
Here the signed coordinates are fixed at their actual values throughout.
If $d\le\overline D$ the variance inequality is contradicted. This proves
the distance assertion in \eqref{eq:separation}.

\paragraph{Counting the high sites.}
First, $\sum_{i\in H}\Omega_i>.38088|H|+8.81G$ and $A<2.93412$
give $|H|\le6$. Hence the largest surplus exceeds $G/6>.00628$ and its
site admits an $.82$-triple. If there are at least five high sites, choose
five including this one. An affine dependence gives two probability distributions
on disjoint groups with equal means. No site is a convex combination
of the others by strict convexity. Hence we have groups of sizes two
and three, assigning zero weight to an unused site if necessary.
Let $u$ be the weight of the distinguished site in its group of size
$j$. The mean squared distance between independent draws is greater
than $.74^2+\delta u$, with $\delta=.85^2-.74^2$. On the other hand
it equals the sum of the variances. A group with weights $w_k$ has
variance at most $(1-\sum w_k^2)/2$. By Cauchy--Schwarz the sum is at most
\[
 \frac7{12}-\frac{j}{2(j-1)}(u-1/j)^2 .
\]
The difference of the two bounds is at least
$.74^2-7/12+\delta/j-\delta^2(j-1)/(2j)>.012$ for both $j$, a
contradiction. This proves \eqref{eq:separation}. The two largest surpluses both exceed
$(G-S_0)/3>.00649$. Both sites have $.82$-triples since $t\le.82^2$
would give $T_i<.00628$.

\paragraph{Excluding an exterior triple contact.}
Let $|H|=4$ and suppose $x\notin H$ has three mates $y_1,y_2,y_3$ in $H$.
Write $h$ for the remaining high site, $d=|x-h|$, $a=(x-h)/d$,
$v_i=x-y_i$ and $e_i=1-|h-y_i|^2$. Then $2d\,a\cdot v_i=d^2+e_i$.
The bounds $|y_i-y_j|\ge l$ for $i\ne j$ and $0\le e_i\le E$ hold with
\[
 (l,E,D)=
 \begin{cases}
 (.74,1-.85^2,.55)&\text{if $h$ is one of the two distinguished sites},\\
 (.85,1-.74^2,.74)&\text{otherwise}.
 \end{cases}
\]
Indeed in the second case each pair of $y_i$ contains a distinguished site.

We first show $d<D$. Since $2l^2>1$ the triangle of the $v_i$ is acute.
Its circumcenter $cz$ with $|z|=1$ is a convex combination of the
$v_i$, so $c^2\ge2/3$ by the scalar product bounds and
$0<2dc\,a\cdot z\le d^2+E$. Each altitude is at least $\sqrt{l^2-1/4}$,
since its foot is within $1/2$ of the closer base vertex. This bounds
the planar width from below in every direction. Indeed a minimizing
direction supports a side, since between such directions the width
is a positive cosine multiple and strictly concave. The spread of the
$a\cdot v_i$ is at most $E/(2d)$, hence
$2d|a-(a\cdot z)z|\sqrt{l^2-1/4}\le E$. Adding the squared bounds gives
\[
 4d^2\le \tfrac32(d^2+E)^2+\frac{E^2}{l^2-1/4}.
\]
The right side minus the left is convex in $d^2$ and is less than
$-.25$ at $D^2$ and $1$ in both rows. Thus $d<D$.

Use the same variance test at $h$ and $x$. At $h$ the first scalar
column gives $F_h>.905$ since $d<.74$. At $x$ put $c_0=1-l^2/2$.
With one positive coefficient,
$L^2\ge1-2c_0q+3q^2/4$, since the sum of the other two vectors
weighted by $\xi_i^-$ has length at least $\sqrt3\,q/2$. Write the
lower bound as $1-4c_0^2/3+(2c_0/\sqrt3-\sqrt3\,q/2)^2$.
Testing this two-dimensional norm against $(\sqrt{1-D^2/3},D/\sqrt3)$
gives
\[
 F_x\ge g\bigl[\sqrt{(1-4c_0^2/3)(4-4D^2/3)}
                     +D(4c_0/3-1)\bigr]>.914 .
\]
With two positive coefficients use $\Phi_D$ on
$[0,1/4]\times[1/2,c_0]$. Its radicand is positive and concave there,
so the four corners suffice. They all give $F_x>.93$ in both rows by
squaring. Either case contradicts $F_x+F_h\le1.81$.
This completes the proof of Proposition~\ref{prop:high}.

\section{A unit triangle in the diameter graph}\label{sec:triangle}
Assume \eqref{eq:hypothesis}. We seek a regular tetrahedron of edge one, so we may
suppose for a contradiction that no such tetrahedron occurs in $K$.
We first show that $K$ contains three points at pairwise distance one.
The unit edges within $H$ can carry only a limited part of the total
pressure. The remaining pressure must come from outside $H$. A site
serving two opposite corners of a four-cycle can contribute more than
the single-return estimate. We bound this extra contribution by the area
occupied by its normal directions and by the pressure deficit at low sites.
This allows the common contacts on a circle to have arbitrary gaps.

\subsection{Crossing the plane of a unit triangle} Let $a_1,a_2,a_3$ form a unit equilateral triangle.
We call its corners \emph{pins}. The pin balls bound the orthogonal
projection by the planar Reuleaux triangle, and the normal cones at the
pins place its three boundary arcs in the section. Thus projection and
section agree. An open arc has only its center as mate by the interior
direction test. A relative interior point of the section has no mate by
strict convexity of the unit ball about that mate. If both endpoints of
a diameter had positive heights, projecting the lower one to the section
would increase their distance. The negative case is identical.

Every diameter missing the pins therefore crosses the plane strictly.
In particular two unit triangles must share a corner, since a disjoint
triangle cannot have all three edges crossing the plane.

\subsection{A common circle with gaps}
Write $\Pi=\int d\eta^s$ and abbreviate $\Lambda(U,V)=\Lambda(U\times V)$, suppressing braces on
singletons. For this section put
\[
\begin{gathered}
 B_0=1.12819<B<1.12820,\quad o=.3808,\quad b=8.81,\quad S_0=.01932,\\
 c_1=.39541,\quad \alpha=.1481,\quad \rho=.0041,\quad
 G=.03880,\quad A_0=2.93412,\quad \Pi_0=.390 .
\end{gathered}
\]
Here $B_0,o,b,G$ are lower bounds and $S_0,c_1,\alpha,A_0,\Pi_0$ upper bounds. $\rho$ bounds the
speed deficit from below. Use $d=.429$ and $e=.2765$ in the relaxed form
$l_1+l_2\le d\,m_i+e\,\Omega_i$ of \eqref{eq:marks}. Letters in this section denote local constants.
\par Put two sites with at least two common mates at $(0,0,\pm c)$, $0<c\le1/2$. Their common mates lie at
$y(t)=R(\cos t,\sin t,0)$, $R=\sqrt{1-c^2}$. Write $F\subset[0,\gamma]$
for the compact set of actual angles, with both extremes present.
Indeed, seen from any member the allowed angles are in
$[-\theta_0,\theta_0]$, $\theta_0=\arccos(1/3)<\pi/2$, and the diameter
bound then gives $\gamma\le 2\arcsin(1/(2R))\le\theta_0$. Put
\[
 f=\frac{\arcsin c-cR}{R},\qquad L(t)=2\arctan(c\tan(t/2))-ct .
\]
We use $f\le .21c$ since
$f/c=(2c^2/R)\int_0^1 s^2(1-c^2s^2)^{-1/2}\,ds$ increases and at $1/2$
is $2\pi/(3\sqrt3)-1<.21$.

\paragraph{Where high sites can occur.} At $t\in F\cap(0,\gamma)$ write an outward unit normal
$(r,v,h)$ in the radial, tangential and axial frame. Testing its mate
$y(t)-(r,v,h)$ against members at $t-\xi$ and $t+\zeta$ gives
\[
 -(r-R)\tan(\xi/2)\le v\le(r-R)\tan(\zeta/2).
\]
Thus $r\ge R$, $|h|\le c$. Denote the infima of the angular separations
on the two sides by $\delta_\pm$, and set $T_\pm=\tan(\delta_\pm/2)$.
A positive $\delta_\pm$ is the length of an adjacent gap. The disk area
$w_t$ is at most
\[
 (T_++T_-)\int_{-c}^c\frac{\sqrt{1-h^2}-R}{R}\,dh
 =f(T_++T_-)\le .105/\sqrt2<o,
\]
by $d\sigma=dv\,dh/r$ and superadditivity of the tangent. In particular
every high common mate is an extreme one.

\paragraph{Area at a backer.} At either fixed site, called a backer, the pole
towards the other has scalar product at least $c$ with every inward
direction, by the other unit ball. Equality gives exactly the common rays.
Write $\lambda_F=|F|/\gamma$ for the fraction of the interval occupied
by contacts, with $|F|$ Lebesgue measure. Their spherical convex hull
has area
\begin{equation}\label{eq:sector}
 L_F=L(\gamma)-\sum_{\text{gaps }U}L(|U|)
       \ge\lambda_F L(\gamma).
\end{equation}
Indeed central projection onto the plane of the circle converts the
hull into the circular segment less the segments over the gaps.

In spherical area the sector of angle $t$ has area $(1-c)t$, and the
triangle from its pole has area $t-2\arctan(c\tan(t/2))$ by spherical
excess. Their difference is $L(t)$. For countably many gaps take decreasing
hulls after deleting finitely many gaps. The intersection is the limiting
hull, by compactness of representations with at most three points in the
plane. Finally $L'(t)=cR^2\sin^2(t/2)/(1-R^2\sin^2(t/2))$ increases, so
$L$ is convex. Since $L(0)=0$, each gap costs at most
$|U|L(\gamma)/\gamma$. This proves \eqref{eq:sector}.

Consider any triangle supported by a linear form $L_i\ge1$ at the two
extreme common rays, with $\|L_i\|\le\sqrt{3/2}$ and value one at
its corners. On the candidate arc $L_i$ is a constant of absolute value
at most $c\sqrt{3/2}<1$ plus a sinusoid. The sinusoid is positive at the
ends and strictly above its smaller endpoint value between them, since
$\gamma<\pi$. Thus $L_i>1$ on the open arc, even across gaps.
Radial normalization strictly increases the value on any nontrivial
convex combination of arc points. In the projected disk, the triangle
therefore lies on the other side of the chord from the open segment.
This observation will apply also to the fans in Section~\ref{sec:height}. For a high
backer, take its balancing triangle to obtain
\begin{equation}\label{eq:fan-area}
                   \Omega_i\ge o+bS_i+L_F .
\end{equation}

\paragraph{Pressure on common creases.} Suppose both backers are vertices.
Remove the countably many vertices from $F$, and call the remaining
set of angles $E$. Each $y(t)$ for $t\in E$ is a crease. Its two
nonsmooth mates are precisely the backers, so the entire outward
normal interval is, with $a=\arcsin c$ and $e_r(t)=(\cos t,\sin t)$,
\[
 n(t,s)=(\cos s\, e_r(t),\sin s),\qquad -a\le s\le a .
\]
On $E\times[-a,a]$ we have $X(n(t,s))=y(t)$. The two Lipschitz maps
have equal derivatives almost everywhere on this measurable set.
Indeed, a nonzero differential of their difference at a density point
would exclude a cone of nearby points from the set. Thus the eigenvalues
of $Q$ along the two coordinate directions are $R/\cos s$ and zero.
Since $d\sigma=\cos s\,ds\,dt$, it follows that
\[
 d\omega=\det(I-Q)\,d\sigma=(\cos s-R)\,ds\,dt .
\]
The pushforward gives all of $\nu$ on these sites, and $\eta\ll\nu$
excludes any extra singular pressure. Only the two endpoints can
carry pressure by Section~\ref{sec:high}. Apply \eqref{eq:equilibrium} on arbitrary Borel subsets of
$E$. The axial component gives equal endpoint loads. The radial component
gives, in the angle coordinate,
\[
 R\,d\eta=\left(\int_{-a}^a\cos s\,(\cos s-R)\,ds\right)dt
          =(a-cR)\,dt .
\]
Hence $d\eta=f\,dt$ on $E$, half to each backer. This coincides with
the speed component in \eqref{eq:crease-speed}, since arclength is $R\,dt$ and the
normal angle is $2a$. The argument needs no interval in $E$.

\paragraph{The cost of double returns.} Sum only over vertices with
$0<t<\gamma$, and set
\[
 J=\tfrac12 f|F|+.3801\sum_t w_t,\qquad
 D=\sum_t(Bw_t-m_{y(t)})\ge0 .
\]
Having allowed one return by \eqref{eq:return}, the extra cost of serving both
backers is at most $J$. On a crease the allowance covers half the
pressure. At a vertex \eqref{eq:marks} gives a \emph{joint} bound
$d\,m_{y(t)}+e w_t\le(dB+e)w_t\le(c_1+.3801)w_t$.
Thus $.3801w_t$ bounds the excess over the allowance $c_1w_t$,
without assigning it to a particular atom.

\begin{lemma}[Cost of double returns]\label{lem:double}
With the preceding notation,
\begin{equation}\label{eq:double}
                         J-7D-1.5L_F<.022 .
\end{equation}
\end{lemma}
\begin{proof}
On the outward normal disk at an interior vertex the tangent bounds give
\[
 M=R^{-1}\big[r-\max(v/T_+,-v/T_-)\big]\ge1 .
\]
Use $T_\pm+\epsilon$ in place of $T_\pm$ and let $\epsilon\downarrow0$
after integration if necessary. Since $-M$ is a maximum of linear forms,
\eqref{eq:vertex} reflected to the outward disk yields $m_{y(t)}\le\int M\,d\sigma$.

\par Put $k=7$, $C=B_0-.3801/k$ and $\delta=1-C\sqrt3/2<.071$. Then
\[
\begin{aligned}
 .3801w_t-k(Bw_t-m_{y(t)})
 &\le k\int (M-C)_+\,d\sigma\\
 &\le \frac{k(T_++T_-)}{2R^2}\int_{\mathbb R}
             (\delta-h^2/2)_+^2\,dh\\
 &\le (T_++T_-)\frac{32k\sqrt2}{45}\delta^{5/2}.
\end{aligned}
\]
Here $r\le1-h^2/2$. Integrating the two linear tents in $v$ gives
the second line, and the integral in $h$ is $16\sqrt2\,\delta^{5/2}/15$.
The resulting coefficient is below $.01$. Each gap has at most two
interior ends. By convexity of $\tan$,
$\sum_t(T_++T_-)\le2(1-\lambda_F)\tan(\gamma/2)$.
Together with \eqref{eq:sector} this gives
\[
 J-7D-1.5L_F\le
 \lambda_F\big[f\gamma/2-1.5L(\gamma)\big]+(1-\lambda_F)\,.01\sqrt2 .
\]
To bound the first term, for $u=t/2\le\tan(\gamma/2)\le1/\sqrt2$ we have
$\sin^2u\ge u^2-u^4/3\ge u^2/(1+R^2u^2)$.
Thus $L'(t)\ge cR^2t^2/4$. Setting $X=R\gamma$ gives
\[
 f\gamma/2-1.5L(\gamma)
 \le \frac{(.105X-.125X^3)_+}{\sqrt3}
 \le .070\sqrt{.28/3}<.022 .
\]
\end{proof}

\subsection{Unit distances within the set of high vertices}
Put $n=|H|$, $X_H=\nu(H)$, $e_H=\eta(H)=BX_H+s$ and $X_n=no+bG$.
By \eqref{eq:surplus}, $X_H>X_n$ and $s>G+T-\TM$. Consequently
\[
 \Lambda(H,H)\ge 2e_H-T>2(B_0X_3+G)-\TM>.077,\qquad
 T-e_H<\TM-B_0X_n-G .
\]
Thus there is an internal edge. We also have
$A\le2\pi-\TM<A_0$ and $\Pi\le\kappa T<
\kappa(\TM+(4S_0-G)/(1+B))<\Pi_0$.

\paragraph{Internal edges.} Suppose no exterior vertex mates three high
sites. This is automatic for $n=4$. A vertex outside $H$ returns
at most $(d+e)m_i=.7055m_i$ to $H$ by \eqref{eq:marks}. The same fraction works
off vertices except on creases with two high mates, whose pressure is
pure speed. Thus $\Lambda(H^c,H)\le.7055(T-e_H)+.2945\Pi_0$.

For $n=3$ suppose there is only one unit edge in $H$. For $n=4$
suppose at most three internal edges carry pressure. In either case
\[
 \Lambda(H,H)\le(n-2)c_1(X_H-o).
\]
For three sites sum the two endpoint bounds on the one edge. For four,
assign each loaded edge to a distinct endpoint, possible since any
subfamily of at most three edges meets at least as many sites. One
site remains unused. Count both orientations by doubling the assigned
bounds. Symmetry now requires
\[
 \underbrace{[B_0-(n-2)c_1]X_n+G+(n-2)c_1o}_{\text{lower bound on }\Lambda(H,H^c)}
 <
 \underbrace{.7055(3.34908-B_0X_n-G)+.2945\Pi_0}_{\text{upper bound on }\Lambda(H^c,H)} .
\]
This is impossible. For $n=3$ the bounds are $>1.27698$ and $<1.26891$.
For $n=4$ they are $>.96914$ and $<.96582$. Thus four high vertices
have at least four loaded edges. With three high vertices, a single unit
edge forces an exterior vertex mated to all three.

\paragraph{A path on three high vertices.} Assume $H=\{p,q,r\}$
with $|p-q|=|q-r|=1$ and $|p-r|<1$. For a contradiction,
suppose $q$ is the only common mate of $p,r$. Each exterior supplier
serves at most one end, so \eqref{eq:return} bounds their return by
$c_1(A_0-3o-bG)+\alpha\Pi_0<.632$. Removing one atom at each end
leaves demand exceeding
$(B_0-c_1)(2o+b(G-S_0))+G-S_0>.703$. Thus there is a second common site. The high corner $q$ is
extreme by the circle estimate. Choose the other extreme $u$, possibly a crease.

\subsection{Exterior returns and the diagonal}

Let $P=(p,q,r,u)$ be a cyclic list of four sites with unit consecutive
distances and neither diagonal unit. Assume $H=P$ as sets or
$H=\{p,q,r\}$ with $u$ chosen as the other extreme common mate of $p,r$.
The common corners of each opposite pair are then the extremes by the
interior area bound. At most one opposite pair has further common mates.
Indeed put the pairs at $(\pm a,0,h)$, $(0,\pm a',0)$ with
$a^2+(a')^2+h^2=1$, $h>0$. Additional mates on the two minor arcs have
forms $(X,0,h+v)$ and $(0,Y,-w)$ with $v,w>0$. The two circle equations
give squared distance $1+2vw$, impossible.

There is a corner $j$ incident to every cycle edge having an exterior
common mate. Otherwise two opposite edges have exterior common mates.
By strict plane crossing two unit triangles must share a point, so these
mates coincide and serve both opposite pairs, a contradiction. When
there is no such edge choose $j$ arbitrarily. For $U=P\setminus\{j\}$
or either opposite pair put $J_U=J$ if $U$ contains both backers of
the extra common mates, and $J_U=0$ otherwise. Set $J=D=L_F=0$ if
there are none. Then
\begin{equation}\label{eq:exterior}
 \Lambda(U,P^c)\le c_1(A_0-\nu(P))+\alpha\Pi+J_U .
\end{equation}
Indeed an exterior supplier can serve at most two selected corners,
and two must be opposite. First consider the possibility that $u$ is a
crease. Then
$m_u=\Omega_u=S_u=0$ and its only nonsmooth mates are $p,r$.
No exterior site can then mate both $q,u$, since two mates make it
nonsmooth. Moreover $\Lambda(\partial K,\{u\})=\eta(\{u\})=0$ by symmetry.
Thus whenever $J$ is needed both backers are vertices. Partition
the exterior sites according to the selected corners they meet.
These sets are Borel since the unit-distance relations are closed.
Apply \eqref{eq:return} to single returns and the joint bound defining
$J$ to double returns. Summing the disjoint contributions and using
$\nu(P^c)\le A_0-\nu(P)$ gives \eqref{eq:exterior}.

Putting $\ell=(-S_u)_+$, \eqref{eq:surplus} with $P=H$ gives
\begin{equation}\label{eq:sum}
             s\ge G+\rho\Pi+D+\ell .
\end{equation}
The three charges are disjoint, since speed is nonatomic and $D$
counts only low vertices outside $P$.

\paragraph{Four high corners.} Write $F_\Pi=c_1 A_0+\alpha\Pi$, $s_0=G+\rho\Pi_0$, $F_0^*=F_{\Pi_0}$
and $N=(1-d)B_0-e=.36769649$. At each selected corner the two internal
returns leave at least $N\Omega_i+(1-d)S_i$ to be supplied from outside.
With $U=P\setminus\{j\}$, \eqref{eq:exterior} implies
\[
 N\nu(U)+(1-d)(s-S_j)+c_1\nu(P)\le F_\Pi+J_U .
\]
Use \eqref{eq:fan-area} at every corner, retaining two copies of $L_F$ in both area sums
when both backers are selected. Insert \eqref{eq:sum} and $S_j\le S_0$. With
$\chi$ the indicator that both backers are selected, the result is
\[
\begin{aligned}
 .02545&<N[3o+b(s_0-S_0)]+(1-d)(s_0-S_0)+c_1(4o+bs_0)-F_0^*\\
 &\le J_U-[1-d+b(N+c_1)]D-2\chi(N+c_1)L_F .
\end{aligned}
\]
Here and below replacing $\Pi$ by $\Pi_0$ decreases the left side,
as its coefficient is negative. The two coefficients before $D,L_F$
when $\chi=1$ exceed $7,1.5$ respectively. This contradicts \eqref{eq:double},
or just nonpositivity when $\chi=0$.

\paragraph{Three high corners.} Write $x,y,z,w$ for the areas at $p,r,q,u$, respectively,
$\lambda_{ij}=\Lambda(\{i\},\{j\})$ and
$W_i=\lambda_{pi}+\lambda_{ri}$ for $i=q,u$. Put $h=x+y$,
$V=B_0+c_1$, $W=2B_0-c_1$ and $U_0=B_0-2c_1$.
We use
\[
 W_q\le c_1\min(h,2z),\qquad W_u\le c_1\min(h,2w),\qquad
 2W_u\le Vw-2d\ell .
\]
The last follows from $2(dB+e)<V$ and also holds for a crease.

If $j=q$ or $u$, both choices in \eqref{eq:exterior} for the three remaining corners
imply the same inequality
\[
 B_0h+U_0z+S_p+S_r-\ell\le F_\Pi+J_{\{p,r\}} .
\]
For $j=q$ subtract internal loads $W_q+2W_u\le c_1 h+Vw$ from
the selected masses and add $c_1\nu(P)$, using $c_1>U_0$.
For $j=u$ use $W_u\le c_1(h/2+w)$ and
$2W_q\le c_1(h/2+3z)$ and discard $S_q$.
Using \eqref{eq:fan-area}, \eqref{eq:sum}, $S_q\le S_0$ and $\chi$ for backers $p,r$ gives
\[
\begin{aligned}
 .05777&<(2B_0+U_0)o+(1+bB_0)(s_0-S_0)+bU_0S_0-F_0^*\\
 &\le J_{\{p,r\}}-(1+bB_0)D-2\chi B_0L_F ,
\end{aligned}
\]
again impossible.

Finally let $j=p$ by symmetry. Add \eqref{eq:exterior} for $\{r,q,u\}$ and $\{p,r\}$
with equal weights. Exactly one of these sets can contain both backers
when additional mates occur. The internal loads satisfy
\[
 2\lambda_{pq}+3\lambda_{rq}+2W_u+\lambda_{ru}
 \le c_1(x+z)+3c_1y+(V+c_1)w-2d\ell .
\]
Here $2\lambda_{pq}\le c_1(x+z)$ by symmetry. The $w$ terms cancel. Consequently
\[
 V(x+z)+Wy+S_p+S_q+2S_r-(1-2d)\ell\le2F_\Pi+J .
\]
The area coefficient of $L_F$ is at least $V$ regardless of the backers,
since $q$ is high. Put $P_1=1+bV$, $P_2=2+bW>P_1$.
The surplus part after \eqref{eq:fan-area} is bounded below using $S_p+S_q\le2S_0$.
By \eqref{eq:sum} this yields
\[
\begin{aligned}
 .02281&<(2V+W)o+2P_1S_0+P_2(s_0-2S_0)-2F_0^*\\
 &\le J-P_2D-VL_F ,
\end{aligned}
\]
contradicting \eqref{eq:double}. All three final decimal lower bounds are direct
rational substitutions. The coefficients of $\Pi$ used in order are
$\rho[1-d+b(N+c_1)]-\alpha$, $\rho(1+bB_0)-\alpha$ and
$\rho P_2-2\alpha$, all negative. Thus a diagonal is forced in both
cycles without selecting a circular arc.

\subsection{The three possible contact graphs}\label{sec:cases}
For the path on three high vertices the forced diagonal is $qu$, so $u$ has three
nonsmooth mates and is a vertex. In the one-edge case the exterior
triple supplier gives the pendant configuration. With four high
vertices at least four edges give a triangle or a cycle. The diagonal
then gives a triangle, and the remaining high vertex meets one or two
corners. This leaves the following possibilities, each containing $H$.
\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1cm,y=1cm, every node/.style={font=\small},
 high/.style={circle,fill=sea,draw=sea,inner sep=2.8pt},
 opt/.style={circle,fill=white,draw=ink,line width=.95pt,inner sep=2.8pt},
 edge/.style={ink,line width=1.05pt},miss/.style={rust,dashed,line width=.85pt}]
 \begin{scope}[xshift=-5.14cm]
 \coordinate(A) at (-1.32,0); \coordinate(B) at (1.32,0);
 \coordinate(C) at (0,1.05); \coordinate(D) at (0,-1.05);
 \draw[miss] (C)--(D); \draw[edge](A)--(B)--(C)--(A)--(D)--(B);
 \node[high,label=left:$a_2$] at(A){};
 \node[opt,label=right:$a_3$] at(B){};
 \node[high,label=above:$a_1$] at(C){};
 \node[high,label=below:$D$] at(D){};
 \node[text=ink,font=\sffamily\small\bfseries] at(0,-1.92){I\quad Five unit distances};
 \end{scope}
 \begin{scope}
 \coordinate(A) at (0,.16); \coordinate(B) at (-1.28,-1.02);
 \coordinate(C) at (1.28,-1.02); \coordinate(D) at (0,1.05);
 \draw[edge](D)--(A)--(B)--(C)--(A);
 \node[opt,label=right:$a_1$] at(A){};
 \node[high,label=left:$a_2$] at(B){};
 \node[high,label=right:$a_3$] at(C){};
 \node[high,label=above:$D$] at(D){};
 \node[text=ink,font=\sffamily\small\bfseries] at(0,-1.92){II\quad One pendant edge};
 \end{scope}
 \begin{scope}[xshift=5.14cm]
 \coordinate(A) at (0,1.05); \coordinate(B) at (-1.28,-1.02); \coordinate(C) at (1.28,-1.02);
 \draw[edge](A)--(B)--(C)--cycle;
 \node[high,label=above:$a_1$] at(A){};
 \node[high,label=left:$a_2$] at(B){};
 \node[high,label=right:$a_3$] at(C){};
 \node[text=ink,font=\sffamily\small\bfseries] at(0,-1.92){III\quad Three high vertices};
 \end{scope}
\end{tikzpicture}
\caption{Contact graphs up to relabeling. Solid segments denote unit
distances and the dashed segment denotes a shorter distance. Filled
vertices are high. An open vertex may be high or low. In III there
may be further common mates outside $H$.}\label{fig:graphs}
\end{figure}

Sections~\ref{sec:three} and~\ref{sec:pendant} exclude, respectively,
configuration III under \eqref{eq:small} and configuration II.
Sections~\ref{sec:large} and~\ref{sec:polygons} treat I and the
remaining case of III together.

\section{Vertical pressure at the vertices of a unit triangle}\label{sec:height}
We now use the triangle from Section~\ref{sec:cases} to fix a vertical
direction. Our aim is to compare the vertical component of the pressure
at each of its three vertices with the pressure supplied by the rest
of the boundary. We continue to call the vertices of this triangle
\emph{pins}. The arm from one pin consists of
the common mates of the other two, excluding the pin itself. When this set is nonempty we call
that pin the issuer and the other two its backers.

\paragraph{Orientation of the arms.} At $a_i$ use inward coordinates $(\xi,v,z)$, with $v$ pointing to the
opposite midpoint. Write $R=\sqrt3/2$. The pin rays are $(\pm1/2,R,0)$ and an
arm point has displacement $(0,R(1-\cos\phi),R\sin\phi)$, where
$0<|\phi|\le\arccos(1/3)$ by diameter. Testing a mate against this point gives
\begin{equation}\label{eq:arm}
 z\sin\phi\ \ge\ (R-v)(1-\cos\phi).
\end{equation}
Thus a single ray with $v<R$ fixes the sign of the whole arm. A point of a
\emph{different} arm is itself a mate of $a_i$ with
$v/R=(1+\cos\phi')/2<1$, by projection onto the midpoint axis.
Consequently any two distinct nonempty arms agree in sign, with no assumption
on their gaps.

\subsection{Supporting triangles at a pin}
A single construction will serve both for the whole disk and for either
of its halves. For a ray $(\xi,v,z)$ put $t=3-2\sqrt3\,v$. The sum of
the three squared chords from this ray and the pin rays is $2+t$.
The two pin balls give $|\xi|\le(1-t)/2$, hence $t\le1$ and
\[
 H(t):=\sqrt{t(1-t/3)}\le |z|\le\sqrt{1-(3-t)^2/12}
 \quad(t>0).
\]
We distinguish the height $H(t)$ from the high set $H$.
On either half of the disk take
\[
 \tau=\max_{t>0}\frac{t}{3|z|},\qquad L=v/R+\tau|z|.
\]
Set $\tau=0$ if there is no such ray. Since $t/(3|z|)\le
\min(|z|/2,1/\sqrt6)$, a positive maximum is attained. Then $L\ge1$
on this half, with equality at the pin rays and at the maximizing ray.
These three rays form the supporting triangle, of parameter $t$ given
by that last ray. At zero tilt we assign parameter, surplus and triangle
moment zero.

For a nonempty arm oriented upwards, \eqref{eq:arm} puts every ray with $t>0$
above the plane. Below it, $|z|\le(v-R)/\sqrt2$. Hence the \emph{linear}
form $v/R+\tau z$ of the upper triangle is at least one on the entire
disk. The lower mates need not be excluded.

\paragraph{Estimates for pin triangles.}
We use the functions $P,P_0,p_*,D,E,F,I,o,A,u,s,J,s_+$ defined in Section~\ref{sec:high}.
Apply \eqref{eq:triangle} to the triangles just constructed.

Using $\rho=B$ and the appropriate determinant bound according to the
sign, we get $T_i\le s_+(t)$ and, if $J(t)\le0$, the sharper
$T_i\le s(t)$. For model triangles $T_i=s(t)$ exactly. For our pin
triangles the height bounds give $P_0(t)\le\sqrt6\tau\le P(t)$.
The integral of $z$ over the upper triangle is at least $I(t)$. In fact,
$\int n\,d\sigma=\tfrac12\oint n\times dn$ gives $\pi/6$ minus the sum of
\[
    F\big((1+t)/2\pm\xi\big)(v/2\pm R\xi).
\]
The sum is even and convex in $\xi$, since $F$ has nonnegative series coefficients and
both affine multipliers are nonnegative for $|\xi|\le(1-t)/2$. Substituting either
extreme gives the stated lower bound.  Reflection handles the lower triangle.

\paragraph{Shape of the profiles.} The positive series coefficients of $F$
give concavity of $I$, which increases since $I'(1)>0$.
Both $A=J_0$ and $J=J_B$ are increasing convex functions by \eqref{eq:triangle}.
Since $J(t_0)<0$, wherever $J>0$ we have $J\le(t-t_0)J'$.
Thus $s_+$ is convex, as $E'>.17$ and $-.05<E''<0$ give
$(EJ)''\ge(2E'+(t-t_0)E'')J'>0$ there. Taking the positive part
preserves the upward slope jump. Also $s$ is convex. For $J\le0$
this follows from $D'>0>D''$. For $J>0$ use
\[
 8[t(3-t)]^{3/2}\big(2D'+(t-t_0)D''\big)
 =4(3-2t)t(3-t)-9(t-t_0)\ge9t_0-t>0 .
\]
In particular $s_+$ increases weakly, and $s$ increases on $[.801,1]$.

\paragraph{Pressure thresholds.} Suppose the pin has a nonempty arm and
$m_i>\rho\Omega_i$ in any row below. Then the upper supporting triangle
exists after orienting the arm upwards and its parameter is $t>a$.
\begin{equation}\label{eq:thresholds}
 \begin{array}{lccc}
 \toprule
  &\rho & a & \text{upper bound for }J_\rho(a)\\ \midrule
 \text{high pin}&1.12819&.4489&-.000094\\
 \text{large common vertex}&1.1194&.2916&-.000008\\
 \text{sharper test on another arm}&1.1096&.10&-.000069\\ \bottomrule
 \end{array}
\end{equation}
Indeed $m_i>B_1\Omega_i$ gives a balancing triangle. If all rays had
$v\ge R$, the midpoint of the two pin rays would be the nearest point
of $\operatorname{conv}D_i$ to zero. A balancing triangle is acute and
has this point in its interior, so its three rays would lie in $v=R$.
By \eqref{eq:arm} those rays lie on a closed semicircle there, a contradiction.
Thus a ray with $v<R$ fixes the orientation. Our upper triangle supports
the full disk, and \eqref{eq:balance} implies $U-\rho O>0$. By \eqref{eq:triangle} and the last column
of \eqref{eq:thresholds}, evaluated from the model formulas, $t>a$.

\paragraph{Applying the tests.} With three high pins, \eqref{eq:arm} and \eqref{eq:thresholds} orient every arm upward after one common
choice of sign. Empty arms impose no condition.

For the pendant case let $D$ mate $a_1$ alone, with $D,a_2,a_3$ high.
Only the coarse separation $|D-a_j|>1/\sqrt2$ for $j=2,3$ is needed here,
which follows from high-site separation $>.74$. Write $e_j=1-|D-a_j|^2$.
Then $0<e_j<1/2$ and the ray from $a_1$ to $D$ has
$t=1-e_2-e_3>0$. Subtracting squares gives
\[
 3z_D^2=2-e_2-e_3-e_2^2-e_3^2+e_2e_3>3/4 ,
\]
since the right side decreases in each variable on $[0,1/2]^2$.
Take $z_D>1/2$. This orients the arm from $a_1$ by \eqref{eq:arm}, even for a low
$a_1$. A downward arm from either other pin would give by \eqref{eq:thresholds} a mate at
depth at least $\sqrt{.4489(1-.4489/3)}>1/2$, impossible by diameter.

For a large common vertex $D$ backed by $a_2,a_3$, the missed pin $a_1$ is
high. Apply \eqref{eq:thresholds} in the two triangles with third pin $a_1$ and $D$
respectively, in each case orienting the other endpoint upward.
Each frame has a nonempty arm and \eqref{eq:arm} orients all other arms in that frame.
The two parameters exceed $.4489$ and $.2916$, respectively.
Label the larger one $q$ and the smaller one $r$, exchanging the endpoints
and using the second plane if needed. Then $q>.4489$, $r>.2916$,
both supporting inequalities still hold and the new fourth site still has
ratio above $1.1194$. No claim that the new third pin is high is required.
All subsequent heights and patch integrals must use the chosen frame.

\subsection{The height identity}\label{sec:heightid}
Choose the origin in the plane of the pins. Write $z$ for the vertical
linear functional, oriented so that all nonpin common mates of two pins
are above the plane. We use $z$ both on points and on normal vectors.
Let $\Ga^\pm=\{\pm z>0\}$ on the boundary and $h=-z$ below. Put
\[
 R=\sqrt3/2,\quad H_0=\sqrt{2/3},\quad A_\circ=(\pi-\sqrt3)/2<.70478,\quad
 \Delta=\Dtot|_{\partial K\setminus\{a_1,a_2,a_3\}} .
\]
For a site $Y$ write $\eta_Y=\eta(\{Y\})=m_Y$, $\Delta_Y=\Delta(\{Y\})$,
and put $\lambda_{ij}=\Lambda(\{i\}\times\{j\})$.
The only possible negative contribution to $\Delta$ comes from a high
vertex outside the chosen triangle. Every pin in the three configurations
is a vertex. Indeed a pin left open in Figure~\ref{fig:graphs} has three nonsmooth mates,
which excludes a crease by Section~\ref{sec:high}. This also applies after exchanging
the two possible triangles in configuration I.
Summing the pin-ball constraints about the centroid gives $|z|\le H_0$.
By \eqref{eq:surplus}, equilibrium and \eqref{eq:speed}, respectively, we have
\[
 \sum_i S_i>G+\Delta(\partial K),\qquad
 \int |z|\dd\eta=A_\circ+\sum_i E_i,\qquad
 \int |z|\dd\eta^s<.19978 .
\]
Here pin sums run from 1 to 3. Let $I_i^\pm$ and $\Sigma_i^\pm$ be the
integrals of $(\pm z)_+$ on $D_i$ against spherical area and inward pressure,
respectively. By \eqref{eq:vertex} the two excesses coincide and are nonnegative, so
$\Sigma_i^\pm=I_i^\pm+E_i$ with $E_i\ge0$. By symmetry of $\Lambda$ and the definition of $R_i$,
$\Sigma_i^+=\int_{\Ga^+}z\,dR_i$ and
$\Sigma_i^-=\int_{\Ga^-}h\,dR_i$.

To see the height identity, plane crossing and symmetry give
$2\int|z|\,d\eta=\int|z(p)-z(y)|\,d\Lambda$. When $p$ is not a pin
the integrand is $\operatorname{sgn}z(p)(z(p)-z(y))$, including the case
$z(p)=0$ since then $y$ is a pin. Apply \eqref{eq:equilibrium} on this
set. At a pin the pressure contributes $\Sigma_i^++\Sigma_i^-$,
while the contribution of its normal region to $\int |z(n)|\,d\omega$
is $I_i^++I_i^-$. Hence
\[
 2\int|z|\,d\eta=\int|z(n)|\,d\omega(n)+2\sum_i E_i .
\]
Projection onto the pin plane has Jacobian $|z(n)|$ on the surface
and covers almost every point of the projected Reuleaux triangle twice.
Consequently the first integral on the right is $2A_\circ$.
For the speed bound use $|z(X(n))|\le|z(n)|$ on every oriented diameter.
Fold \eqref{eq:speed} into the upper hemisphere and use $m=\sigma-S_K-S_{-K}$ to get
\[
  \int_{z(n)>0}z(n)\,dm(n)=\pi-2A_\circ=\sqrt3,\qquad \kappa\sqrt3<.19978 .
\]

\subsection{Weighting the returns}
The three configurations require different weights, but the following
inequality is common to all of them. The coefficient $k$ weights the
surplus, $c$ weights the height identity and $w_i$ weights the pressure
returning to pin $i$.

\begin{lemma}[Weighted returns]\label{lem:weighted}
For $w_i\ge0$, $k>0$ and $c\ge0$ one has
\begin{equation}\label{eq:weighted}
\boxed{\begin{aligned}
 kG+\sum_i\big[w_i I_i^++(w_i-c)E_i-kS_i\big]
 &< c A_\circ +\int_{\Ga^+} z\left(\sum_i w_i\dd R_i-c\dd\eta\right)\\
 &\quad-c\int_{\Ga^-} h\dd\eta-k\int\dd\Delta .
\end{aligned}}
\end{equation}
\end{lemma}
\begin{proof}
The right side minus the left is exactly $k(T-BA-G)$ by
$\int_{\Ga^+}z\,dR_i=\Sigma_i^+$ and the height identity.
\end{proof}

Partition the nonpin sites by height sign and by the pins they serve.
Planar sites contribute no height and have nonnegative deficit.
We use the following estimates on the other parts.

\paragraph{Lower sites.} Each serves at most one pin. Since $R_i\le\eta/2$,
moving the lower height integral to the left allows us to add
$2c\sum_i\Sigma_i^-$. The resulting term at pin $i$ is
\[
 w_iI_i^++2cI_i^-+(w_i+c)E_i-kS_i .
\]
In particular we may retain just $w_i I_i^+-kS_i$.
Alternatively, for a high pin use the transverse estimate
\begin{equation}\label{eq:lower}
 V_i:=\Sigma_i^++\Sigma_i^--.36E_i\ge .0485+6.52S_i
 \qquad(i\in H),
\end{equation}
by the transverse and area bounds in Section~\ref{sec:high} applied to $m_i-B_1\Omega_i=S_i+(B-B_1)\Omega_i$.
The cost of replacing $w_i I_i^++(w_i-c)E_i$ in \eqref{eq:weighted} by $w_iV_i$ is
$w_iI_i^-+(.64w_i+c)E_i\le M_i\Sigma_i^-$, where
$M_i=\max(w_i,.64w_i+c)$. We pay this instead of retaining the preceding
$2c\Sigma_i^-$, using the next estimate if needed.

\paragraph{Single returns.} Put $\alpha=C_1/B<.3505$. By \eqref{eq:return} and $B\nu^s\ge\eta^s$,
on nonpin sites with $\Delta\ge0$,
\[
 dR_i\le\alpha(d\eta-d\eta^s)+\tfrac12 d\eta^s+\alpha\,d\Delta .
\]
Thus for any multiplier $m\ge0$ with $m\alpha\le c$ and $k\ge H_0m\alpha$,
\begin{equation}\label{eq:single}
 m|z|\dd R_i\le c|z|\dd\eta+k\dd\Delta+
                (m/2-c)_+|z|\dd\eta^s .
\end{equation}
Use $m=w_i$ above or $M_i$ below. Since the lower sets serving distinct
pins are disjoint, the choices can be made separately. At a site with
two returns we shall estimate them jointly, using its deficit only once.

\paragraph{Tilt of a full supporting plane.} Whenever a specified triangle
of positive parameter supports the whole disk, \eqref{eq:balance} gives
\begin{equation}\label{eq:tilt}
 S_i+\int (L-1)\dd\mu_i\le T_i .
\end{equation}
Thus $-kS_i$ can be replaced by $-kT_i+k\int(L-1)\,d\mu_i$ as a lower
bound, even at a low pin. The integral deducts $k(L-1)$ per unit of
actual returning pressure. We never add the area loss from the first
bound of \eqref{eq:balance}.

\subsection{Deductions at the two backers}
At a backer $i$ let $P_i=\sqrt6\tau_i$ for the upper supporting form. On the arm put
$p=\sqrt2\tan(\phi/2)$ and $z(\phi)=R\sin\phi$. At squared chord $t$ from the issuer one has
$p=P(t)$ and $z(\phi)=H(t)$. Then $v/R=(1+\cos\phi)/2$, hence
\begin{equation}\label{eq:arm-tilt}
          L_i-1=z(\phi)(P_i-p)/\sqrt6,\qquad P_i\ge p.
\end{equation}
This holds on the upper side whether or not the form supports the whole disk. We will deduct \eqref{eq:arm-tilt}
from pressure only when \eqref{eq:tilt} holds.

\paragraph{Area outside the triangle.} The second deduction comes from
$w_iI_i^+$ whenever we retain this moment.
In coordinates at a backer, the rays to the common sites are $m(\phi)=(1/2,R\cos\phi,R\sin\phi)$.
Here $\phi$ is measured from the issuer. Let $F_{\rm arm}$ be the closed set of actual angles
including zero. The spherical convex hull of these rays contains the radial projections of
$(1-s)m(0)+sm(\phi)$ for $0\le s\le1$, $\phi\in F_{\rm arm}$. Call their union the fan. Its
vertical area moment satisfies
\begin{equation}\label{eq:fan}
\int_{\rm fan}z\ds\ \ge\
 \frac18\int_{F_{\rm arm}}(1-\cos\phi)\big(1+3t/10\big)\,z(\phi)\dd\phi,
 \qquad t=2R^2(1-\cos\phi).
\end{equation}
Indeed central projection to the plane of the circular arc gives distinct straight segments from
$m(0)$ with disjoint interiors. The parametrization is injective off the collapsed edges. For
$b=(1-s)m(0)+sm(\phi)$ the integrand including the Jacobian is
\[
 \frac{s^2z(\phi)}{|b|^4}\,|\det(m(0),m(\phi),m'(\phi))|
    =\frac{s^2z(\phi)R^2(1-\cos\phi)}{2|b|^4}.
\]
Use $|b|^{-4}=[1-s(1-s)t]^{-2}\ge1+2s(1-s)t$ and integrate in $s$.
This also applies to a closed angle set with empty interior.

\paragraph{Disjointness.} At each backer the two possible fans are disjoint up to area zero. In
horizontal coordinates with the other pins $(1,0,0)$ and $(1/2,R,0)$, let $t$ be the largest
angle from the second. The separating form $\sqrt3 x-y-\tan(t/2)z$ is nonpositive on that arm and
nonnegative on the other, since there it equals $\sqrt3\cos s-R\tan(t/2)\sin s\ge0$. This also
separates the hulls.

At either backer, the fan lies in the circular segment beyond the chord
of its extreme rays. The argument preceding \eqref{eq:fan-area} applies to both an upper
triangle and a full balancing triangle. In either case the normal disk
projects inside the circle and the support form has norm at most
$\sqrt{3/2}$ by acuteness and the circumradius bound. For the upper
triangle both extreme rays are above or in the pin plane, which suffices.
Thus neither triangle loses area when the fans are removed.

\paragraph{Common creases.} For backers at distance one the density formula of Section~\ref{sec:triangle} gives $d\eta^s=f\,d\phi$
split equally, where $f=(\pi/6-R/2)/R<.1046$.
Since $R^2(1-\cos\theta_0)=1/2$ for $\theta_0=\arccos(1/3)$,
$\int_{\rm arm}z\,d\eta^s\le f/(2R)<.0604$. Per unit of $z\,d\eta^s$,
the fan at backer $i$ contributes at least
\[
 \frac{w_i(1-\cos\phi)(1+3t/10)}{8f}
 = w_i p^2\,\frac{(1-t/3)(1+3t/10)}{8f}\ \ge\ w_i p^2 ,
\]
since $t=3p^2/(2+p^2)\le1$ and $13/(120f)>1$.
This uses area outside the retained triangle. Independently, if \eqref{eq:tilt}
applies, the half of the pressure reaching that backer contributes
$k(P_i-p)/(2\sqrt6)$ by \eqref{eq:arm-tilt}.

\section{Three high vertices and small common returns}\label{sec:three}
In configuration III assume $H=\{a_1,a_2,a_3\}$ and that every common vertex outside the triangle satisfies
\begin{equation}\label{eq:small}
             \eta_Y\le 1.1194\Omega_Y .
\end{equation}
Failure of \eqref{eq:small} will be considered together with a fourth high vertex mated to two pins.

\paragraph{Common vertices.} If the two return coefficients are $u\ge v\ge0$, \eqref{eq:marks} gives a sufficient
condition for coverage by $cz_Y\eta_Y+k\Delta_Y$,
\begin{equation}\label{eq:common}
 c\ \ge\ \frac{.39541u+.36128v-.00879 k/H_0}{1.1194}.
\end{equation}
Indeed use $(u-v)l_1+v(l_1+l_2)$ and $\Delta_Y\ge .00879\Omega_Y$. After moving all terms to the
left the coefficient of $\eta_Y$ is $k+z_Y(.429v-c)>0$ for the choices below. It suffices to set
$\eta_Y=1.1194\Omega_Y$. Here $.429(1.1194)+.276463-.39541<.36128$.

\paragraph{Common creases.} An issuing backer of weight one has $P_i\ge P_0(.4489)>.54$. For $k\ge3$
its contribution from \eqref{eq:arm-tilt}--\eqref{eq:fan} per unit of $z\dd\eta^s$ is at least
\[
 p^2+\frac{3}{2\sqrt6}(.54-p)>.21
\]
by minimizing the quadratic. Indeed $P_i-p\ge0$, so one can first
replace $k$ by $3$ in the tilt deduction and then use $P_i>.54$.

\subsection{Zero, one or two issuing pins}
Use \eqref{eq:tilt} at issuers and \eqref{eq:lower} elsewhere. Table~\ref{tab:weights}
lists the weights of the issuing pins first.
The coefficient $b$ bounds the speed contribution at all sites, and
$e$ bounds the additional contribution from each common crease. Thus the upper bound in
\eqref{eq:weighted} after the deductions is $cA_\circ+.19978b+.0604\,n e$ if $n$ pins issue.
\begin{table}[htbp]
\centering
\caption{Weights for $n$ issuing pins. The last column gives a lower bound for the excess of the left side over the right side in \eqref{eq:weighted}.}\label{tab:weights}
$\displaystyle
\begin{array}{ccccccc}\toprule
 n&w&k&c& b&e&\text{margin greater than}\\\midrule
 0&(1.7,1.7,1.7)&7&.61&.25&0&.0390\\
 1&(1.7,1,1)&7&.61&.25&.14&.0089\\
 2&(1,1,.59)&4.55&.5&0&.085&.0020\\ \bottomrule
\end{array}
$
\end{table}
For single returns the multipliers in \eqref{eq:single} are at most $1.7$ in the
first two rows and at most one in the last. In particular for $n=2$ the
nonissuing pin has $M_i=.64(.59)+.5=.8776$. For common vertices use
\eqref{eq:common} with $(u,v)=(1,1)$ or $(1,.59)$. With one issuer neither backer is
issuing, so we take no fan or tilt deduction. The outstanding coefficient
is at most $1-.61-.25=.14$. With two issuers exactly one backer of each
arm issues, leaving at most $(1+.59)/2-.5-.21=.085$.
For the lower bound add $kG$ and the following terms over pins, using
concavity of $w_i I-ks_+$ on $[t_0,1]$ in the first line and \eqref{eq:lower} in
the second,
\[
 \begin{cases}
 \min\{.08657w_i,\ .17453w_i-kS_0\}&\text{issuing},\\
 .0485 w_i+\min\{0,(6.52w_i-k)S_0\}&\text{otherwise}.
 \end{cases}
\]
Direct subtraction gives the displayed positive margins. In each
row the lower bound is larger than the upper bound in \eqref{eq:weighted}, a
contradiction.

\subsection{Three issuing pins}
Take unit weights and let $q_i$ be the parameter of the upper supporting triangle at $a_i$. Let $F_*$ interpolate
$(0,.08657),(.00695,.12844),(.01932,.17453)$ linearly.
The knots $.4489,.693,1$ give these upper bounds on $s_+$ and
strict lower bounds on $I$, respectively. Convexity of $s_+$ and
concavity of $I$ give $I(q_i)>F_*(T_i)$.

Now $U=\sum_i T_i\ge\sum_i S_i>G>2S_0$ by \eqref{eq:balance}
and \eqref{eq:surplus}, since all three triangles support the full
normal disks. Concentrating $U$ at the
endpoints of $[0,S_0]$ minimizes the concave sum, hence
\[
 \sum_i I(q_i)>2F_*(S_0)+F_*(U-2S_0).
\]
Use $(k,c)=(6.1,.6174)$ for $U-2S_0\le.00695$ and $(3,.6472)$
otherwise. Both pass \eqref{eq:common}. Each common crease has two issuing backers,
so the deductions exceed $.42>1-c$. By \eqref{eq:weighted},
$\sum_i I(q_i)<cA_\circ+k(U-G)$. The difference of the two bounds
is smallest at the breakpoint on each piece by their slopes. There
the margins are $.000949828$ and $.000996384$. This excludes the last
possibility under \eqref{eq:small}. Thus in configuration III at least one vertex
outside the triangle meets two pins and violates \eqref{eq:small}.

\section{A high vertex adjacent to a single corner}\label{sec:pendant}
We next exclude configuration II. Write $D$ for the vertex adjacent
only to $a_1$ among the three pins. Here $D,a_2,a_3$ are high,
whereas $a_1$ may be low. Keep the orientation
and the distance deficits $e_j=1-|D-a_j|^2$ of Section~\ref{sec:height}. Write
$h_D=z_D$ and $d=S_D/S_0$.
By high-site separation, $e_j\le.19+.29(1-d-S_j/S_0)_+$ and $e_j<.4524$. The positive parts sum
to at most $1-d$ since $S_2+S_3+S_D>S_0$. Thus $e_2+e_3\le .67$. Indeed, if both positive parts
are nonzero, their sum is $2-2d-(S_2+S_3)/S_0<1-d$, and the assertion for one is immediate.
Height decreases in each variable on this range. Its minimum for fixed sum is at an extreme pair.
The pair $(.4524,.2176)$ gives $h_D>.626$, so all depths are below $.374$. The weaker
constraints $e_j\le.19+.29(1-d)$,
$e_2+e_3\le.38+.29(1-d)$ give
\begin{equation}\label{eq:height}
 h_D>.620+.106d
\end{equation}
by concavity along $(.48-.29d,.19)$. If $a_1$ is low, then $S_2+S_3+S_D>2S_0$ and both $e_j<.19$.

\subsection{The inequality with unit weights}
Take $c=.6742$, $k=4.54$. At each pin write $J_i^+$ for the upper area moment left after removing
the two fans, and $J_i^-=I_i^-$. We prove below that
\begin{equation}\label{eq:pin}
              J_i^++2cJ_i^-+(1+c)E_i-kS_i\ge .080.
\end{equation}
Here we keep $S_i$ in \eqref{eq:weighted} and use only \eqref{eq:fan} on common creases.
Moving the negative height term to
the left as in \eqref{eq:weighted} gives the expression in \eqref{eq:pin} plus the removed fan moments.

On the upper side, apart from $D$, all vertices have mass at most $B\Omega$. Thus
$c>.429+.276463/B$ covers both marks after the deficit, as in \eqref{eq:common} with the endpoint $B$ in place
of $1.1194$. Single returns cost at most half the pressure. For a common crease, set
$v=1-\cos\phi$. Deduct \eqref{eq:fan} at both backers. The residual per arm is bounded by
\[
 R\int_0^\infty \left[f(1-c)-v/4\right]_+\dd v
       = 2R f^2(1-c)^2 <.002012 ,
\]
using $z\dd\phi=R\dd v$ and integrating a nonnegative function over a larger set.

At $D$, the negative deficit costs $kS_D$ on the right, but the only pin atom is at most
$.39541\Omega_D$. Consequently the net amount available on the left is at least
\[
 h_D(c\eta_D-\lambda_{Da_1})-kS_D
 \ \ge\ (.620+.106d)\left[(cB-.39541)(.3808+8.81d S_0)+c dS_0\right]-kd S_0
 >.0678 .
\]
The quadratic decreases on $[0,1]$. Thus \eqref{eq:weighted} would imply
\[
           3(.080)+4.54G+.0678 < .6742(.70478)+3(.002012),
\]
yet the left side exceeds the right side by $.002753324$. This excludes the pendant case.

\subsection{Proof of the pin estimate}

\paragraph{Combining the two halves.} Take the supporting triangles of Section~\ref{sec:height}
with parameters $q,r$ and surpluses $T_+,T_-$ above and below.
Put $P_*=p_*(q)+p_*(r)$, where $p_*(t)=P(t)/\sqrt6$.
Then $r<.15$ since $H(.15)>.374$. The forms $v/R+\tau_\pm|z|$
on their respective halves agree on the equator. For the resulting
piecewise function $L$, linear equilibrium and
$\Sigma_i^\pm-I_i^\pm=E_i$ give
\begin{equation}\label{eq:halves}
 \begin{aligned}
 S_i+\int(L-1)\dd\mu_i
 &=\int(L-B)\ds+(\tau_++\tau_-)E_i\\
 &\le T_++T_-+P_*E_i .
 \end{aligned}
\end{equation}
For positive tilt the pole projects inside the acute triangle. The exterior regions beyond its
sides are disjoint up to boundaries within the circumdisk, and the chord
estimate applies to each. With zero tilt the entire half lies in $v\ge R$
and is a single such segment with the pole on the pin chord.
Both triangles survive removal of the fans, so $J_i^+\ge I(q)$ and
$J_i^-\ge I(r)$. At a low pin the ray to $D$ has parameter $>.62$,
whence $\tau_+\ge .62/(3H_0)>p_*(.4489)$ and $q>.4489$.

\subsection{Small parameters}
Suppose $Q=\max(q,r)\le .4489$. The pin is high, so $P_*>0$ by \eqref{eq:halves}.
For $0\le t\le .4489$ put $w(t)=.0403-.0903t$. We claim
\[
 T_i\le s(t)=-p_*(t)(1-t/3)U(t)\le-p_*(t)w(t),\qquad
 U(t)=-\tfrac{3\sqrt3}{2}J(t).
\]
Indeed $U$ is concave by \eqref{eq:triangle}. At $0,.225,.4489$ its values exceed $.04087$, $.02204$ and
$.00026$. Multiplying the two lower
interpolating chords by $1-t/3$ gives quadratics exceeding $w$ by more
than $.00012$ and $.00002$. Thus \eqref{eq:halves} gives $S_i\le P_*(E_i-w(Q))$.

The azimuthal width at each height is at most $\pi/3$. In fact each planar pin ray requires a
scalar product at least $1/2$, and the two planar axes are $\pi/3$ apart. A region of area $x$ on
either half contributes at least $3x^2/(2\pi)\ge .477x^2$ to its unsigned moment by filling the
lowest levels first. Write $\max(J_i^+,J_i^-)=.477X^2$ and $\min(J_i^+,J_i^-)=.477Y^2$. The full
balancing triangle, disjoint from the fans, gives $X+Y\ge .3808$. We have
$.477X^2\ge I(Q)\ge .1928Q$ by concavity. Weighted Cauchy gives
\[
 J_i^++2cJ_i^-\ge .477(X^2+2cY^2)\ge
 .785(.1928)Q+.477(.3808)^2\,\frac{.215(2c)}{.215+2c}.
\]
Since $P_*>0$ we have
\[
 (1+c)E_i-kS_i\ge(1+c)w(Q)+\big[(1+c)/P_*-k\big]S_i .
\]
If $P_*\le(1+c)/k$, drop the last term. The sum of the two lower
bounds is affine in $Q$ and exceeds $.08029$ at both ends.
Otherwise $q>.42$ and $r>.13$, by checking
$p_*(.42)+p_*(.15)$ and $p_*(.4489)+p_*(.13)$. Now the two moments
give at least $.1928(.42+2c(.13))$. The last display is $>-.002$
using $S_i\le S_0$ and $P_*\le p_*(.4489)+p_*(.15)$. Both cases
give \eqref{eq:pin}.

\subsection{Large upper parameter}
For $q\ge.4489$ write $D_q=.376+.32(q-.4489)$. Then $P_*\le D_q$, since $p_*(.4489)<.243$,
$p_*(.15)<.133$ and $p_*'\le.32$ on $[.4489,1]$ by checking the endpoints (the minimum is at
$3/4$). Let $\lambda=1.674/D_q<k$. Combine $S_i\le s_+(q)+P_*E_i$ with $S_i\le S_0$ using
coefficients $\lambda$ and $k-\lambda$. Thus the left side in \eqref{eq:pin} is at least
\[
 I(q)-kS_0+1.674(S_0-s_+(q))/D_q .
\]
At the knots $.4489,.693,1$ used for three issuers, interpolate the
lower bounds $.08657,.12844,.17453$ for $I$ and the upper bounds
$0,.00695,.01932$ for $s_+$. Subtract $.080$ and multiply by $D_q$.
Every Bernstein coefficient of each of the two resulting quadratic
lower bounds exceeds $.00071$. This proves \eqref{eq:pin} and completes the exclusion of configuration II.

\section{Two unit triangles with a common edge}\label{sec:large}
In configuration I two triangles already share an edge. In configuration
III a common vertex violating \eqref{eq:small} supplies the second triangle. The
argument in both cases has two steps. The geometry at the ends of the
common edge limits the possible parameters. The moment of the four
cross contacts then sharpens the pressure estimate. Use the reordered frame of
Section~\ref{sec:height}. Write $a_1=C$, let $D$ mate $a_2,a_3$ and put $d=|C-D|<1$, $x=d^2$. Both endpoint mass
ratios exceed $1.1194$ and their supporting parameters satisfy $q>.4489,\ .2916<r\le q$. Since
all high sites occur among the four vertices, the other vertices are low. By
\eqref{eq:balance} and \eqref{eq:triangle},
\[
 \eta_D:=m_D\le\rho\Omega_D,\qquad \rho=\max(B,u(r)/o(r)).
\]
Indeed $B_1<\rho\le\sqrt{3/2}$ by the norm bound for the model
triangle, and $J_\rho(r)\le0$ gives $U\le\rho O$. Use coordinates
\[
 A_\pm=(\pm1/2,0,0),\quad C=(0,R,0),\quad D=(0,R\cos\gamma,R\sin\gamma),\quad
 \gamma=2\arcsin(d/\sqrt3),
\]
where $A_\pm$ are the two backers $a_2,a_3$. A \emph{witness} at
$C$ is a mate attaining the upper tilt in the frame with $D$ above
the triangle $A_-A_+C$. Its coordinates are $(\xi,q/(2\sqrt3),z)$
with $z>0$. Choose a witness at $D$ independently, using the frame
with $C$ above $A_-A_+D$. Its parameter is $r$.

\subsection{The two backing caps}
At each backer $A_\pm$ consider the linear form taking value one on the three directions to the
other backer, $C$ and $D$. Call the cap \emph{locked} if this form is at least one throughout the
mate disk. We derive the distance tests from two individual witnesses.
Set $\tau=\tan(\gamma/2)=d/\sqrt{3-d^2}$.

\paragraph{Excluding exterior directions.} At $A_-$ the form on a unit ray
$(\cos\rho,\sin\rho\cos\varphi,\sin\rho\sin\varphi)$ is
\[
 L=\cos\rho+\frac{\sin\rho}{2R}(\cos\varphi+\tau\sin\varphi).
\]
The axial ray has value one. Otherwise $0<\rho\le\pi/3$. For $l=\sqrt3\tan(\rho/2)$ the tests
against $C,D$ give $\cos\varphi,\cos(\varphi-\gamma)\ge l/3$. Thus we
may take $\gamma-\pi/2<\varphi<\pi/2$. The cap test is
$\cos\varphi+\tau\sin\varphi\ge l$, automatic for $0\le\varphi\le\gamma$ since $l\le1$. Consider
an exterior azimuth $\varphi=-\theta<0$. A witness at $C$ has coordinates $(\xi,t/(2\sqrt3),z)$
in the original frame. Set $u=1-t$, so $|\xi|\le u/2$. Expanding the unit-ball constraints from
$D$ and this witness gives
\[
 \cos(\theta+\gamma)\ge l/3,\qquad
 t\cos\theta-2\sqrt3z\sin\theta
 \ge tl-\frac{3(u+2\xi)(1-l^2)}{4l}.
\]
If $L\le1$, we have $0<\cos\theta\le l+\tau\sin\theta$. Substituting in the first inequality and
squaring the last bound respectively yield
\[
 \frac{\sin\theta}{l}\le\frac{\cos\gamma-1/3}{\tau},\qquad
 \frac{1-l^2}{l\sin\theta}\le(1+\tau^2)\frac{\sin\theta}l+2\tau
 \le\frac{2(1+\tau^2)}{3\tau}.
\]
The second ball constraint and $z\ge\sqrt{t(3-t)/3}$ now imply
\[
 2\sqrt{t(3-t)}\le t\tau+\frac{(1-t+2\xi)(1+\tau^2)}{2\tau}.
\]
For $\varphi>\gamma$, reflect the coordinate frame across the
bisecting plane and use the witness at $D$ with $t=r$. For $\varphi<0$
we used $t=q$. Passing to the other backer reverses the sign of the
corresponding axial coordinate $\xi$. Thus the right side can be
bounded above by $\tau+(1-t)/\tau$ at both backers, or by
$\tau+(1-t)(1-\tau^2)/(2\tau)$ at the backer with signed coordinate $\xi\le0$. On $[.321,.708]$
these upper bounds are convex in $\tau$. The first is strictly below the left side for
$t\ge.4489$, and the second for $t\ge.2916$, by endpoint evaluation and monotonicity in $t$.

\paragraph{Facing witnesses.} Put $Y_t=t/(2\sqrt3)$, $Z_t=\sqrt{t-t^2/3}$, $c=\cos\gamma=1-2d^2/3$ and
$s_\gamma=\sin\gamma$. The two witnesses have coordinates
\[
 (\xi,Y_q,z),\qquad (\xi',Y_r c+z's_\gamma,Y_r s_\gamma-z'c).
\]
Their squared distance equals
$\tfrac12+(q+r)/2-2\xi\xi'+2(zz'-Y_qY_r)c-2(zY_r+Y_qz')s_\gamma$.
It increases in $z,z'$ since $Z_t\ge\sqrt8 Y_t$ and $s_\gamma/c\le\sqrt8$. Using their lower
bounds and $4\xi\xi'\le(1-q)(1-r)$ gives
\begin{equation}\label{eq:facing}
 1\ge\Phi(q,r,d):=q+r-qr/2+2(Z_q Z_r-Y_qY_r)c-2(Z_qY_r+Y_qZ_r)s_\gamma .
\end{equation}
This decreases in $d$, and is nondecreasing in $q,r$. For instance the term with $Z'_q$ in
$\partial_q\Phi$ is nonnegative, leaving a lower bound $1-r/2-\sqrt{r-r^2/4}/\sqrt3\ge0$. In
particular $d>.54$ since $\Phi(.4489,.2916,.54)>1.0278$. Thus $\tau>.321$. The test near $C$
excludes exterior directions at both backers, and the test near $D$ excludes them at the backer
with the favorable sign. Hence at least one cap is locked. Both are locked if $r\ge.4489$ or if
$d>.895$. For the latter, $\tau>.60354$ and $2\sqrt{.2916(3-.2916)}>\tau+.7084/\tau$ at both ends
of $[.60354,.708]$. A locked triangle has parameter $x$, tilt $P(x)$ in the units of \eqref{eq:arm-tilt}, and
surplus bound $s(x)$. The ray to $D$ is a maximizing ray by equality in the locked form.

\paragraph{Forcing both caps to be locked.} The four sites
$Q_4=\{C,D,A_+,A_-\}$ contain $H$. Thus \eqref{eq:surplus} gives the signed bound
\[
 \sum_{i\in Q_4}S_i=T-BA+\Dtot(\partial K\setminus Q_4)>G .
\]
This retains $S_D$ even when $D$ is low. Suppose $d\le.895$.
By convexity of $s$ and $s(0)=0<s(.895^2)$, each locked site has
surplus at most $s(.895^2)<.01069$.

If $r\ge.4489$ both are locked. Since $\Phi(.70,.4489,.895)>1.00028$,
\eqref{eq:facing} forces $q<.70$. The sum is at most
$2s_+(.70)+2s(.895^2)<.036<G$.

If $r<.4489$ write $r=.2916+.1573t$. Then $q<.805-.065t$.
Indeed in $\Phi(.805-.065t,.2916+.1573t,.895)$ replace both $H$
terms by endpoint chords. They still dominate $\sqrt8Y$ and hence
give a lower bound. The resulting quadratic has Bernstein coefficients
above $1.0026,1.0078,1.0221$, the middle one being the average of
the two cross evaluations. This proves the claim by \eqref{eq:facing}.
Since $J(r)<0$, \eqref{eq:triangle} and convexity give
\[
 T_D\le D(.2916)\big[(1-t)J(.2916)+tJ(.4489)\big]\le-.00270(1-t).
\]
Also $T_C\le.01096(1-t)+.00857t$ by convexity of $s_+$.
Thus $T_C+T_D\le.00857$. With one locked site and the remaining
surplus bounded by $S_0$, the total is at most
$.00857+.01069+.01932<G$. Both cases contradict the signed bound.
We conclude $d>.895$, so both backers are locked.

\subsection{Uniqueness of the exception}
The identity
\[
 \Phi(x,t,d)=1+(1-x)\big[t(1-x/3)+2H(t)H(x)-1\big]
\]
has positive bracket for $t\ge.2916$ and $.801\le x\le1$.
Indeed it increases in $t$, and at $t=.2916$ it is concave in $x$ with
endpoint values $>.000041$ and $>.032$. Thus \eqref{eq:facing} gives $q<x$.
On another arm let $y$ be the squared chord of a site $Y$ from its issuer.
At $C$, \eqref{eq:arm-tilt} gives $P(y)\le\sqrt6\tau_C\le P(q)$, so $y\le q<x$.
To apply the facing test again, suppose for example that $A_+$ issues
this arm. The two endpoints are now $A_+$ and $Y$, backed by $C,A_-$.
In the original pin plane both $D$ and $Y$ are on the positive side.
Since the cap at $A_+$ is locked, $D$ is a witness there of parameter
$x$. The case of issuer $A_-$ follows by symmetry. A witness of
parameter $t>.2916$ at $Y$ would therefore give
$\Phi(x,t,\sqrt y)\ge\Phi(x,t,d)>1$, impossible. On the original arm
$D$ is extreme, since its witness with $v<R$ forces $C$ and every other
common point to the same side in its own frame. At intermediate sites
the two signs in \eqref{eq:arm} force $v\ge R$ for all mates. By \eqref{eq:thresholds} every other
common vertex therefore satisfies \eqref{eq:small}.

\paragraph{A sharper bound on the other arms.} For the remaining returns put
\[
 M=\begin{cases}
 1.1096&\text{if }\Phi(x,.10,\sqrt q)>1,\\
 1.1194&\text{otherwise}.
 \end{cases}
\]
On either other arm $\eta_Y\le M\Omega_Y$. Indeed in the first case a ratio above $1.1096$ would
imply parameter $>.10$ by \eqref{eq:thresholds} in the frame with $Y$ as pin. The facing test precludes this. One
may always use the weaker bound $1.1194$.

\subsection{Restricting the speed moment to returns to $C$}
Take $p_-=a_1$, $p_+=D$, and write $y_\pm$ for the two backers. A rigid motion gives the
following frame and patch $\PP$ of outward normals,
\[
 \begin{gathered}
 p_\pm=(\pm d/2,0,b),\quad y_\pm=(0,\pm1/2,0),\quad b=\sqrt{3/4-d^2/4},\\
 \qquad n=\frac{(X,Y,1)}{\sqrt{1+X^2+Y^2}},\quad |X|\le\frac{d}{2b},\quad |Y|\le\frac{1}{2b}.
 \end{gathered}
\]
The original height is $Z(v)=(b v_1+d v_3/2)/R$. In particular $Z(n)\ge0$. Put $p=X_K(n)$,
$y=X_K(-n)$ for the support points, so $n=p-y$. On vertical sides $p=p_\pm$ and on horizontal
sides $y=y_\mp$, by taking positive combinations of adjacent corner normals.
We now fix the sign in Lemma~\ref{lem:moment}. Up the right side $y$ traverses $y_+$ to $y_-$
with $p=p_+$, and down the left side it reverses with $p=p_-$. Hence
\begin{equation}\label{eq:patch}
 \int_{\PP}n\,dm=d e_3,\qquad \int_{\PP}Z(n)\,dm=\frac{x}{2R}.
\end{equation}
Throughout $\PP$ we have $p_3\ge b$ and $y_3\le0$. These inequalities
hold on the boundary since $n_3\ge b$.

To extend the inequalities into the patch, consider the two convex
functions $F_+(v)=h_K(v,1)$ and $F_-(v)=h_K(-v,-1)$, where $v=(X,Y)$.
Their intercepts $F_\pm(v)-v\cdot\nabla F_\pm(v)$ are respectively
$p_3$ and $-y_3$. They decrease weakly along rays from zero. Indeed
for any radial restriction $g$ and $0\le s\le t$,
\[
 g(t)-tg'(t)\le g(s)-sg'(t)\le g(s)-sg'(s).
\]
Also $Z(p)\ge0\ge Z(y)$ by plane crossing and $Z(n)\ge0$.

Let $\mathcal U$ be the positive creases serving $a_1$. No open normal interval of such a crease
can meet the interior of $\PP$ or its antipode. A positive site cannot occur as $y$. If it occurs
as $p$, its full normal interval stays in $\PP$. Indeed an exit would pass through a vertical
side, where $p$ is a vertex, or the interior of a horizontal side, where $p$ is smooth by the
interior direction test at the fixed mate $y_\mp$. Thus all its mates have third coordinate at
most zero, whereas $(a_1)_3=b$. This excludes the positive crease in question.

\paragraph{The remaining speed moment.} On the open normal intervals of $\mathcal U$ use $Z(p)\le Z(n)$
by plane crossing. By \eqref{eq:speed} and the hemisphere identity of
Section~\ref{sec:height}, these disjoint intervals
therefore satisfy
\begin{equation}\label{eq:remaining}
 \int_{\mathcal U} z\dd\eta^s
 \le \kappa\left(\int_{Z(n)>0}Z(n)\dd m-\int_\PP Z(n)\dd m\right)
 =\kappa\left(\sqrt3-\frac{x}{2R}\right)<.19978-.06655x,
\end{equation}
since $m(\partial\PP)=0$. We apply \eqref{eq:remaining} only to this family of creases.

\subsection{Weights for the two-contact configuration}
Use \eqref{eq:weighted} with $(w_1,w_2,w_3)=(1,\beta,\beta)$, $.54\le\beta\le.96$, $1\le
k\le5$. Apply \eqref{eq:tilt} at all
three pins. Take $.3505\le c\le1$ and use the lower side to retain just $w_i I_i^+$, as in
Section~\ref{sec:height}. At upper sites with one return use \eqref{eq:single} for $a_1$
and the half-pressure bound for the
others.

\paragraph{Vertices on the arm from $a_1$.} At $D$ it suffices to take
\[
       c\ge c_D:=\beta(.429+.276463/\rho)+
                       \frac{k(\rho-B)}{H(x)\rho}.
\]
Indeed \eqref{eq:marks} bounds the two returns, $z_D=H(x)$, and the expression increases with the actual mass
ratio since $kB/H(x)>.276463\beta$. At an intermediate vertex the ratio is at most $B$, so it
suffices to use this formula with $B$ in place of $\rho$ and its actual height in place of
$H(x)$. Also $c_D\ge\beta/2$.

\paragraph{Vertices on the other arms.} At a locked backer the deduction per unit of height and
returning pressure in \eqref{eq:arm-tilt} is at least $k(P(x)-P(q))/\sqrt6\ge.295 k(x-q)$, since $P'$ is
minimized at $3/4$. The other return has weight one. Use \eqref{eq:common} with $\eta_Y/\Omega_Y\le M$ above,
retaining $.36128$ since $.429M+.276463-.39541<.36128$. Since $z_Y\le H(q)$ it suffices to take
\[
       a=[\beta-.295 k(x-q)]_+,\qquad
       c\ge c_Y:=\frac{.39541+.36128a-k(1.12819-M)/H(q)}{M}.
\]

\paragraph{Common creases.} With $b_0$ the mean weight of the two backers and $L$ a lower bound for
their mean tilt in the units of \eqref{eq:arm-tilt}, the remaining coefficient per unit of $z\dd\eta^s$ is at
most
\[
 C(b_0,L):=\max_{0\le p\le L}\left[b_0-\frac{k}{\sqrt6}(L-p)-2 b_0p^2\right].
\]
This follows from \eqref{eq:arm-tilt} and \eqref{eq:fan}, since the pressure splits equally. If $p>L$, discard the
nonnegative tilt deduction and use the value at $L$ instead. Accordingly one may choose any
$c\le1$ with
\[
 c\ge\max\left\{.3505,c_D,c_Y,C(\beta,P(x)),
 C\left(\frac{1+\beta}{2},\frac{P(x)+P_0(q)}{2}\right)\right\}.
\]

\paragraph{Two necessary inequalities.} Only single returns to $a_1$ still
need a speed allowance. Using \eqref{eq:remaining} in \eqref{eq:weighted} with the triangle estimates gives
\begin{equation}\label{eq:necessary}
 \boxed{\begin{aligned}
 I(q)+2\beta I(x)-k\big[s_+(q)+2s(x)-G\big]
  &< .70478c+(.5-c)_+(.19978-.06655x).
 \end{aligned}}
\end{equation}
On the other hand the four sites include $H$, so
\begin{equation}\label{eq:total}
                s_+(q)+s_+(r)+2s(x)>G.
\end{equation}
We use \eqref{eq:total} only to restrict the parameters. In \eqref{eq:necessary}, $c_D$
already accounts for the fourth site.

\section{Completion of the containment proof}\label{sec:polygons}
We show that the necessary inequalities \eqref{eq:necessary} and \eqref{eq:total} are
incompatible with the facing constraint \eqref{eq:facing}. The parameter range is
$t_0=.4489<q<x<1$, $.2916<r\le q$, $x>.801$. First we retain
the dependence on $r$ in a linear upper bound.

\subsection{A linear bound for the fourth atom} Writing $\rho=\max(B,u(r)/o(r))$, we claim
\begin{equation}\label{eq:atom}
 0\le1-B/\rho\le .0548(r-t_0)_+.
\end{equation}
As $J(t_0)<0$ and $1-B/\rho=[J(r)]_+/A(r)$, it suffices to show
$g(t)=J(t)-h(t-t_0)A(t)\le0$ on $[t_0,1]$, where $h=.0548$.
The endpoint values are negative by $J(t_0)<0$ and
$J(1)/A(1)<.030121<h(1-t_0)$.

To prove convexity, put $C(t)=o(t)/D(t)$. In the model simplex of \eqref{eq:triangle},
$Z=1-\ell_1\ell_2-\ell_1\ell_3-t\ell_2\ell_3$. Thus
$C''\le5A''/8$ by differentiating $Z^{-3/2}$ and $Z^{-2}$ twice
and using $Z\le1$. Also $A'=2\int\ell_2\ell_3Z^{-3}\,d\ell_1d\ell_2$
is log-convex by H\"older's inequality, so
$A''/A'\ge A''(0)/A'(0)>.418$. Here $A'(0)=2F(1)/9$ and
$3A''(0)=2A'(0)-1/10$ by expanding $F(t)=1/2+t/12+t^2/60+O(t^3)$.
Consequently
\[
 g''\ge[1-h(1-t_0)-5B/8]A''-2hA'
 >(.2646\cdot.418-.1096)A'>0 .
\]
This proves \eqref{eq:atom}.

\subsection{The facing constraint} Use $Y_t=t/(2\sqrt3)$ and write
\[
 \Psi(q,r,x)=q+r-qr/2+2(H(q)H(r)-Y_qY_r)(1-2x/3)
 -4(H(q)Y_r+Y_qH(r))H(x)/\sqrt3 .
\]
This is $\Phi(q,r,\sqrt x)$ in \eqref{eq:facing}. By \eqref{eq:facing} and \eqref{eq:total} we need
\begin{equation}\label{eq:domain}
 \Psi(q,r,x)\le1,\qquad s_+(q)+s_+(r)+2s(x)>G=.03880 .
\end{equation}
First $x>.85$, and $x>.93$ when $q\le.575$. To see this, suppose $x\le X$
on a row below with $l\le q\le h$. Then $r\le R$ by $r\le q$ when $R=h$,
and otherwise by $\Psi(l,R,X)>1$ and monotonicity.
The last column is an upper bound contradicting \eqref{eq:domain}.
\[
\begin{array}{ccccc}
 l&h&R&X&s_+(h)+s_+(R)+2s(X)\\ \hline
 .4489&.67&.67&.85&.03768\\
 .67&.75&.60&.85&.03824\\
 .75&.80&.48&.85&.03678\\
 .80&.85&.4489&.85&.03802\\
 .4489&.575&.575&.93&.03874
\end{array}
\]
Set $v=(1-x)/(1-q)$, $a=P(q)$, $b=P(r)$. Replacing $H(x)$ by its upper
tangent $\sqrt{2/3}(3+x)/4$ at one yields
\[
 (2+a^2)(2+b^2)(\Psi-1)\ge
 ab(8+a+b-ab)(1-x)-4(1-a)(1-b)(a+b+1).
\]
Consequently
\begin{equation}\label{eq:bound}
 v\le f(a,b):=\frac{2(a^2+2)(1-b)(a+b+1)}{ab(a+1)(8+a+b-ab)} .
\end{equation}
This decreases in each variable on $(0,1]$. For $a$ group the factors
$(a^2+2)/a$ and $(a+b+1)/(a+1)$, and for $b$ group $(a+b+1)/b$.
If $v\le .444$, applying the same implication with $q,x$ exchanged
and $r=.10$ proves $\Psi(x,.10,q)>1$, since
$.444 f(P(.85),P(.10))<1$. We may then use $M=1.1096$ in Section~\ref{sec:large}.
Otherwise take $M=1.1194$.

\subsection{Why the mixed moment matters}
The hemisphere bound alone cannot close this scalar argument by any choice of the weights. Take
\[
 q=r=.465,\qquad x=.999 .
\]
Then $\Psi<.756$, $s(q)>0$ and $s(q)+2s(x)>.03883$, so \eqref{eq:domain} holds and the term multiplied by $-k$
in \eqref{eq:necessary} is positive before multiplication. Also $\rho<1.13$ gives $c\ge c_D>.673\beta$. Thus the
left side in \eqref{eq:necessary} is at most
\[
 I(q)+2\beta I(x)<.0895+.519c .
\]
Without \eqref{eq:patch}, the right side using the full hemisphere is at least
$.7047c+.1996(.5-c)_+$. This exceeds the last upper bound by more than $.0033$ on $[0,1]$, by
checking $0,1/2,1$. This obstruction persists if one averages the two scalar tests with the
endpoints exchanged, since $q=r$. It concerns this relaxation only. There is no assertion that a
body realizing the triple exists.

\subsection{A concave lower bound on each polygon}
Each row of Table~\ref{tab:polygons} defines a closed polygon by
$l\le q\le h$, $v_0(1-q)\le1-x\le v_1(1-q)$, $x\ge.85$
(with $x\ge.93$ in row one). These cover the required region, since
$v\ge.444$ implies $q>.66$ and $v\ge.63$ implies $q>.76$.
In the first four rows take $R=q$ and $M=1.1096$. In the remaining
rows $R$ is a constant upper bound on $r$ since
$f(P(l),P(R))<v_0$ in \eqref{eq:bound}. Use $M=1.1194$ throughout
each of these rows, including the shared boundary $v=.444$.
Thus $M$ is constant and $R$ is affine on each polygon.
Let $x_0$ be its minimum $x$.
\begin{table}[htbp]
\centering
\caption{The ten polygons, their weights and the lower bounds on the margins. The column marked $\#$ counts the vertices tested in each row.}\label{tab:polygons}
$\displaystyle
\begin{array}{ccccccccr}\toprule
 v_0&v_1&l&h&R&\beta&k&\#&10^6\,\text{margin}\\ \midrule
 0&.444&.4489&.575&q&.540&2.77 &4&252\\
 0&.444&.575&.77&q&.675&2.174 &5&273\\
 0&.444&.77&.86&q&.693&2.08 &4&1321\\
 0&.444&.86&1&q&.88&1 &3&4864\\
 .444&.63&.66&.82&.601&.68&4 &4&2411\\
 .444&.63&.82&.86&.572&.819&2.74 &4&417\\
 .444&.63&.86&1&.565&.945&1 &3&2432\\
 .63&1&.76&.87&.466&.81&5 &4&2125\\
 .63&1&.87&.90&.4489&.91&3.25 &4&1209\\
 .63&1&.90&1&.4489&.96&1.66 &3&3227\\ \bottomrule
\end{array}
$
\end{table}
Rewrite the contribution of $D$ as
\[
 c_D=(.429+.276463/B)\beta+
 (1-B/\rho)\big(k/H(x)-.276463\beta/B\big).
\]
The last factor is positive, since $k\ge1$, $H(x)\le H_0$ and
$.245<.276463/B<.245051$. Thus \eqref{eq:atom} and $r\le R$
give the upper bound $\widehat c_D$ below. The affine expression
$\beta-.295k(x-q)$ is nonnegative at the vertices and hence throughout
each polygon. Using $H(q)\le H(h)$ in the negative term of $c_Y$
now gives the second upper bound. Take
\[
\begin{aligned}
 \widehat c_D&=.674051\beta+.0548(R-t_0)(k/H(x_0)-.245\beta),\\
 \widehat c_Y&=\big(.39541+.36128(\beta-.295k(x-q))
                -k(1.12819-M)/H(h)\big)/M,\\
 c&=\max(\widehat c_D,\widehat c_Y).
\end{aligned}
\]
For the two crease bounds take respectively
\[
 (b_0,L_0)=(\beta,P(x_0)),\qquad
 (b_0,L_0)=\left(\frac{1+\beta}{2},\frac{P(x_0)+P_0(l)}2\right).
\]
Since $P$ and $P_0$ are increasing, $L\ge L_0$ in each case.
Use $g=.4082k\le k/\sqrt6$ and complete the square in $p$ to get
$C(b_0,L)\le b_0-gL_0+g^2/(8b_0)<.674\beta$ in every row.
Also $.3505<.674\beta\le\widehat c_D$ and the two affine upper bounds
are at most one by the vertex tests. Thus $c$ is admissible.

Replace $.19978-.06655x$ by $s_0=.19978-.06655x_0$. The enlarged
right side of \eqref{eq:necessary} is the maximum of $.70478c$ and
$(.70478-s_0)c+s_0/2$, convex since both slopes are positive
and $c$ is convex. The left side is concave. Their difference
therefore has its minimum at a vertex. The last two columns of Table~\ref{tab:polygons} give
the vertex count and a rounded-down lower bound for this difference
in millionths. The smallest margin, at $(q,x)=(.4489,1)$, exceeds
$.0002523191$. The endpoints with $q=x=1$ are taken by continuity
after eliminating $v$. All 38 evaluations contradict \eqref{eq:necessary}.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:containment}]
Suppose that $K$ contains no regular tetrahedron of edge one.
Proposition~\ref{prop:high} and Section~\ref{sec:triangle} give one
of the configurations in Figure~\ref{fig:graphs}. The estimates of
Sections~\ref{sec:three} and~\ref{sec:pendant} leave two triangles
with a common edge, as in Section~\ref{sec:large}. Their parameters
must then satisfy both \eqref{eq:necessary} and \eqref{eq:domain}, contradicting the preceding
polygon estimates.
\end{proof}

\clearpage
\part{Completions and linked rectangles}\label{part:complete}
We now work locally with four prescribed sites. The vector moment
in Lemma~\ref{lem:moment} is fixed by the sites. The total mass of
the same measure on the patch can vary, and maximizing that mass
is the local area problem. The local comparison uses only the
width-one preliminaries of Section~\ref{sec:mixed}. In this part $P,Q$ are half-chord
lengths, $J$ is an area deficit, and $\mathcal S(F)$ denotes the saving of
a single filling. Subscripts or arguments distinguish the scalar functions
in the section estimates from the geometric parameters.

\section{Normal rectangles and their fillings}\label{sec:support}

\subsection{The two circular bands}
For a unit direction \(u\) write \(X(u),-Y(u)\) for opposite endpoints with \(X+Y=u\). A
patch carries an area reduction
\[
 \sav=\int\left[1-\det dX-\det dY\right]\du
     =\int\left[\tr dX-2\det dX\right]\du .
\]
The differentials act on \(u^\perp\). The formula subtracts the areas of the two images
from the spherical area, counting each opposite pair just once. The ordinary endpoint
fields defined below are piecewise smooth and continuous. On each piece \(dX,dY\) are
symmetric, tangent and between \(0\) and \(I\). A constant endpoint gives zero
reduction.

For \(0<P,Q\le1/2\) let \(d=\sqrt{1-P^2-Q^2}\).
A \emph{normal rectangle} is a rotated copy of the spherical convex hull
\(D(P,Q)\) of \((\pm P,\pm Q,d)\). Its sides are minor great-circle arcs.

The corners are the four differences $a_i-b_j$, where
$a_\pm=(\pm P,0,d)$ and $b_\pm=(0,\pm Q,0)$.
The two sites of the second pair are called backers of the first arc.
The fields below use these sites as the boundary normalization.

Use the following boundary values, up to \(X\mapsto X+t,\ Y\mapsto Y-t\).
\[
 X=(\pm P,0,d)\quad(u_1/u_3=\pm P/d),\qquad
 Y=(0,\pm Q,0)\quad(u_2/u_3=\pm Q/d).
\]
Write \(u=(\cos\varphi\sin\lambda,\sin\varphi,\cos\varphi\cos\lambda)\) and put
\[
 R=\sqrt{1-Q^2},\qquad \alpha=\arcsin(P/R),\qquad \beta=\arcsin Q .
\]
The rectangle has \(|\lambda|\le\alpha\) and
\(|\tan\varphi|\le(Q/d)\cos\lambda\). It contains the band
\(|\lambda|\le\alpha,\ |\varphi|\le\beta\), since \(\cos\alpha=d/R\).

The first \emph{ordinary filling} is specified by \(X+Y=u\) and
\[
 X=R(\sin\lambda,0,\cos\lambda)\quad (|\varphi|\le\beta),
 \qquad Y=(0,\pm Q,0)\quad(\pm\varphi\ge\beta).
\]
The formulas agree on the interfaces. On the band the differential of \(X\) in
orthonormal longitude and latitude directions is
\(\operatorname{diag}(R/\cos\varphi,0)\), and on the two caps it is \(I\). The required differential bounds follow. On the band, $X$ traces the circular arc between \((\pm P,0,d)\) on the unit spheres about \((0,\pm Q,0)\). For the second filling exchange the first two axes and \(P,Q\), exchange the resulting fields \(X,Y\), then add \((0,0,d)\) to \(X\) and subtract it from \(Y\). The boundary values agree in both constructions.

We recover the dual-edge contribution of \cite{bog}. The area reduction on the band has
integrand \(R/\cos\varphi\), while \(d\sigma=\cos\varphi\,d\lambda\,d\varphi\).
Consequently the two savings are \(W(P,Q)\) and \(W(Q,P)\), where
\begin{equation}\label{eq:W}
 W(P,Q)=4\sqrt{1-Q^2}\,\arcsin Q\,\arcsin\!\frac{P}{\sqrt{1-Q^2}},
 \qquad W_*(P,Q)=\max\{W(P,Q),W(Q,P)\}.
\end{equation}

\subsection{Admissible fillings and comparison}\label{sec:defs}
Let $g=\sqrt{1+s^2+t^2}$ and use the central coordinates
$u=(s,t,1)/g$ on $D=D(P,Q)$, so $|s|\le P/d$ and $|t|\le Q/d$.
An \emph{admissible filling} is a pair of convex functions $F,G$ with $F+G=g$, continuously
differentiable up to the sides. The boundary conditions, in homogeneous
form, are
\[
 X=(F_s,F_t,F-sF_s-tF_t)=(\pm P,0,d)\quad(s=\pm P/d),
 \qquad
 Y=u-X=(0,\pm Q,0)\quad(t=\pm Q/d).
\]
Here $G$ is the support of the reflected body. The conditions specify both
fields on the whole boundary. Adding a linear form to one homogeneous
support and subtracting it from the other translates the sites. We always
align the four sites before comparing two fillings. The convexity of the two
functions bounds each Hessian between $0$ and $D^2g$ as distributions, hence
both gradients are Lipschitz, as one sees by mollifying on interior
rectangles and passing to the limit. Define the paired area and saving by
\[
 \calA(F)=\int_D(\det dX+\det dY)\dd\sigma
 =\int g(\det D^2F+\det D^2G)\dd s\dd t,\qquad
 \sav(F)=\sigma(D)-\calA(F).
\]
Indeed, differentiating the endpoint formulas gives, almost everywhere,
\[
 X_s\times X_t=(s,t,1)\det D^2F,\qquad
 Y_s\times Y_t=(s,t,1)\det D^2G .
\]
On a body, $\sav(F)=2\mathcal S(K,-K)(D)$. A fixed endpoint gives zero saving.

\paragraph{Gluing along a prescribed boundary.}
Extend $F$ to the cone by $z F(x/z,y/z)$ for $z>0$ and use the corresponding
extension of $G$ at the negative of a direction on the opposite cone.
These perspectives are convex by the defining convex inequalities.
In a width-one completion of the sites, each side has its prescribed
constant support point on one of the two patches, since this is true at both
end normals. Its opposite is determined by width. The new homogeneous
supports therefore match the old values and gradients at each seam.
On each line avoiding the origin the convex pieces have matching one-sided derivatives.
Lines in a seam follow by continuity, and the slope jump at zero along a
unit direction is one. The resulting convex homogeneous function is a support
function (intersect its supporting half-spaces), of width one.
The same reasoning applies to a finite partition with matching endpoint data.

A finite family of normal rectangles contained in $D$ is \emph{linked} when the interiors are disjoint,
each parent corner occurs once among the child corners, and each other child
corner occurs exactly twice. Gaps and shared sides are allowed.

\begin{theorem}[Rectangle comparison and its finite form]\label{main}
For each parent rectangle $D(P,Q)$ the following inequalities hold.
Each implies the other.
\[
 \begin{aligned}
 \sav(F)&\le W_*(P,Q) &&\text{for every admissible filling},\\
 \sum_i W_*(P_i,Q_i)&\le W_*(P,Q) &&\text{for every linked family}.
 \end{aligned}
\]
The first ordinary filling is the unique maximizer if $P<Q$, and the second
if $P>Q$. In a square precisely the two ordinary fillings are optimal.
Equality in the finite problem consists of consecutive subdivisions of an
optimal arc, with its backers fixed. The trivial subdivision is included.
\end{theorem}
The statement for admissible fillings, including the equality cases, agrees with
\cite[Proposition~2.2]{liu}. We prove it by deriving a quantitative bound
on linked families and then preserving four contacts in the limit.

\subsection{Gluing by the corner rule}
Figure~\ref{fig:children} illustrates the incidence rule. A gap is a component of the
open complement of the closed children inside the parent.
\begin{lemma}[Gluing from corner incidences]\label{lem:glue}
Choose either ordinary filling on each child independently. After exchanging endpoints
and translating the fields on individual children as necessary, these fillings extend to
a continuous pair of fields of the parent with its prescribed boundary values. In each
gap one endpoint is constant. The parent reduction is exactly the sum of the chosen
reductions.
\end{lemma}
\begin{proof}
\emph{Incidences.}
The four angles of a normal rectangle are equal by reflection symmetry and exceed
\(\pi/2\) by spherical excess. Two children at a paired corner therefore occupy more
than a half-plane of directions. Such a corner cannot lie on the parent boundary or in
the interior of a third side. At a parent corner the available angle is less than
\(\pi\), so no child side passes through it. Transverse crossings would cause an overlap
of interiors. These facts exclude partial side overlaps. Any common side is a whole side
of both children, and a child side on the parent boundary is a whole parent side.

\emph{Coloring.}
Join each child center to its four corners inside the child. In the exterior disk join
an auxiliary point to the four parent corners by arcs disjoint except at that point. All
vertices of this embedded graph have even degree. Color complementary regions by the
parity of the number of crossing edges along a transverse path from a fixed base point.
The parity is well defined since the graph decomposes into cycles, each crossed evenly
by a transverse closed curve on the sphere. The four sectors of each star alternate in
color. An open side misses the graph, so its label agrees on both sides, including along
shared sides. Every gap has a single color. The exterior star gives alternating parent
labels, and we name the colors \(0,1\) to match the required tangential derivatives
\(0,du\) of \(X\) there.

\emph{Integration.}
On each gap of color \(j\) use the differential \(j\,du\). On each child use the
differential of its chosen \(X\), exchanging \(X,Y\) if necessary to match the colors.
This operation preserves the reduction. On every seam the two primitives have identical
tangential derivatives and so differ by a constant along it. In particular their
increments agree up to the endpoints.

These increments integrate to a single field. To see this, project centrally to a plane
and superimpose any simple polygonal loop on the finite arrangement of sides.
Triangulate its interior, adding edges inside pieces as needed. On each triangle the sum
of the three increments is zero by endpoint subtraction. Internal increments cancel, so
the integral around the loop vanishes. Loops through vertices and nonsimple polygonal
paths are handled by subdivision and cancellation. Integrate from a parent corner with
the prescribed initial value. The resulting \(X\) agrees with each local primitive up to
translation and with the required parent data by integration along its boundary. Along a
short great-circle segment its change is bounded by the length, since each piece has
this property. Thus \(X\) is Lipschitz, including at the vertices. Put \(Y=u-X\). The
differential bounds hold on every piece. Since $u\cdot dX=0$, the
homogeneous extension of $u\cdot X$ has gradient $X$ on every piece,
and these gradients match. The tangential Hessians $dX$ and $I-dX$
are positive semidefinite, so the two supports are convex by restriction
to lines. This gives an admissible filling. The gaps save zero area and the seams have
measure zero, giving additivity.
\end{proof}

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1.48cm,y=1.48cm,line width=.65pt,font=\small]
\foreach \offset in {0,3.8}{
\begin{scope}[shift={(\offset,0)}]
\fill[gold!32] (-1,-1) rectangle (1,1);
\fill[sea!13] (-1,1)--(0,.816497)--(0,-.816497)--(-1,-1)--cycle;
\fill[ink!10] (1,1)--(0,.816497)--(0,-.816497)--(1,-1)--cycle;
\draw[ink] (-1,-1) rectangle (1,1);
\draw[sea,thick] (-1,1)--(0,.816497)--(1,1) (-1,-1)--(0,-.816497)--(1,-1) (0,.816497)--(0,-.816497);
\foreach \x in {-1,1}{
\foreach \y in {-1,1}{\fill[ink] (\x,\y) circle (1.45pt);}
}
\foreach \y in {-.816497,.816497}{\fill[gold] (0,\y) circle (1.65pt);}
\end{scope}}
\node at (-.52,0) {\(D_1\)}; \node at (.52,0) {\(D_2\)};

\begin{scope}[shift={(3.8,0)}]
\foreach \x in {-1,1}{
\foreach \y in {-1,1}{
\draw[densely dashed,ink] (.45*\x,0)--(\x,\y) (.45*\x,0)--(0,.816497*\y);}
\fill[ink] (.45*\x,0) circle (1.3pt);
\node at (.82*\x,0) {\(0\)};
\foreach \y in {-1,1}{\node at (.45*\x,.61*\y) {\(1\)};}
}
\node[fill=white,inner sep=1.3pt] at (0,0) {\(0\)};
\end{scope}
\node[ink] at (0,-1.23) {Two linked children};
\node[ink] at (3.8,-1.23) {Alternating side labels};
\end{tikzpicture}
\caption{Central projection of a tetrahedral square, rescaled to \([-1,1]^2\). Bisecting the retained arc in longitude gives the two interior corners \((0,\pm\sqrt{2/3})\). The orange gaps have label \(1\), so \(Y\) is constant there. The shared meridian has label \(0\), so \(X\) is constant along it.}
\label{fig:children}\end{figure}

\section{Approximation with four prescribed sites}\label{sec:density}

The issue in approximating a filling is to retain its exact boundary data.
We give a version of Hynd's construction \cite{hynd} with four prescribed sites.
We include the relevant facts about diameter graphs and intersections of balls
\cite{kmp}. A site with just two unit neighbors will play the same role as a
vertex of higher degree.

\begin{proposition}[Approximation on a prescribed rectangle]\label{prop:fixed-density}
Every admissible filling of \(D(P,Q)\) is a uniform limit, in unit support
values, of fillings obtained from finite linked families with ordinary child
fillings. The four sites remain fixed and the paired areas converge.
\end{proposition}

Complete the four sites \((\pm P,0,d),(0,\pm Q,0)\), \(d=\sqrt{1-P^2-Q^2}\),
to a body of width one. The contact directions at the corners fix both
endpoints there. On a side the common endpoint stays fixed by convexity of
its normal cone, and width determines the other one. Thus the given filling
and its opposite can be inserted by the gluing argument, with all four sites
retained. Write \(K\) for the resulting body.

\subsection{The diameter bound and the normal rectangles}

For a finite set \(E\) of diameter one write \(e(E)\) for its number of unordered
unit pairs. Two points at distance one will be called mates. First observe that
if \(a+u_i\) are distinct mates of \(a\) and \(n=\sum_i\alpha_i u_i\) is a unit
vector with at least two positive coefficients and all coefficients nonnegative,
then \(\sum_i\alpha_i>1\). Every \(w\) within distance one of all the \(a+u_i\)
satisfies
\begin{equation}\label{eq:unique-mate}
 |w-a-n|^2\le 1+\bigl(1-\textstyle\sum_i\alpha_i\bigr)|w-a|^2 .
\end{equation}
Indeed \(2u_i\cdot(w-a)\ge |w-a|^2\). Hence if \(a+n\) belongs to a
diameter-one set containing the indicated contacts, its only mate there is \(a\).

\begin{lemma}\label{lem:contact-net}
If each site of \(E\) has at least two mates, then \(e(E)\le 2|E|-2\).
In case of equality, put
\[
 C_a=\sph\cap\operatorname{pos}\{a-b:b\in E,\ |a-b|=1\}\qquad(a\in E),
\]
where \(\operatorname{pos}\) denotes nonnegative linear span. The components
of the complement of the closed \(C_a,-C_a\) are open normal rectangles.
Every oriented unit pair occurs at exactly two rectangle corners.
\end{lemma}

\begin{proof}
Use a width-one completion of \(E\). On \(C_a\) its support point is \(a\).
Consequently polygons of the same sign are disjoint, and the only possible
point of \(C_a\cap(-C_b)\) is \(a-b\), which occurs precisely for a unit pair.
The generators of each polygon lie in an open hemisphere, since any two have
scalar product at least \(1/2\). Every generator is a vertex by
\eqref{eq:unique-mate} applied to directions from \(a\) to its mates.
In particular a site with two mates gives a geodesic arc.

In each signed polygon join a relative interior point to its vertices by
geodesic spokes, taking the midpoint for an arc. Join the two spokes at each
contact to form an edge. This gives a simple bipartite graph on the sphere
with \(2|E|\) vertices and \(2e(E)\) edges. Each component has minimum degree
at least two. Euler's formula gives at most \(2v-4\) edges in a component
with \(v\) vertices, since each face walk has length at least four.
This proves the bound. Equality forces connectedness and face walks of
length four. An immediate reversal would require a vertex of degree one.
In a simple bipartite graph a walk of length four returning to its start
without such a reversal has four distinct vertices. In particular no
edge occurs twice on the same face.

Inside each face replace the two successive spokes of each polygon by the
side between their contacts. This removes disjoint polygon sectors, of zero
area for an arc. The resulting simple boundary joins the four directions
\(a_i-b_j\), \(i,j=1,2\), for the cyclic labels
\(C_{a_1},-C_{b_1},C_{a_2},-C_{b_2}\).
Subtracting the four squared distance identities shows that the two chords
and the segment joining their midpoints are mutually perpendicular. Thus the
directions have coordinates \((\pm P',\pm Q',\sqrt{1-P'^2-Q'^2})\) in
suitable axes, with \(0<P',Q'\le1/2\). The region left in the face is
the small convex rectangle, since the other region contains the antipodal
contacts of the graph. Every edge borders two distinct faces, proving the
last assertion.
\end{proof}

The same bound \(e(E)\le 2|E|-2\) applies whenever \(E\) contains the four
prescribed sites. Successively delete sites with at most one mate. The four
sites survive, the lemma applies to the remaining set, and restoring each
deleted site in reverse order adds at most one unit pair.

\subsection{Enlargement and deletion of centers}

Take a finite \(\varepsilon\)-net \(E_0\subset K\) containing the four sites
and write \(B(E)=\bigcap_{a\in E}\overline B(a,1)\). For \(u\in\sph\),
\begin{equation}\label{eq:net-outer}
 h_{B(E_0)}(u)\le 1+\min_{a\in E_0}u\cdot a
 \le 1-h_K(-u)+\varepsilon=h_K(u)+\varepsilon .
\end{equation}
Starting with \(E_0\), adjoin any point of \(B(E)\setminus E\) on at least
three defining spheres, whenever one exists. Diameter one is preserved and
the nonnegative integer \(2|E|-2-e(E)\) decreases strictly. At termination
write \(Y\) for the enlarged set. Choose a minimal \(Z\subseteq Y\) with
\(B(Z)=B(Y)\).

Every site \(a\in Y\) with two mates \(a+u,a+v\) in \(Y\) survives. Indeed
take \(n=(u+v)/|u+v|\). By \eqref{eq:unique-mate}, \(a+n\) lies strictly
inside every ball other than the one about \(a\). Moving a short distance
farther in direction \(n\) violates just that ball. In particular \(Z\)
contains the four prescribed sites.

\begin{lemma}\label{lem:terminal-centers}
Each site of \(Z\) has at least two mates in \(Z\), and \(e(Z)=2|Z|-2\).
\end{lemma}
\begin{proof}
The intersection \(B(Z)\) has interior, since the midpoint of a unit pair
has distance at most \(\sqrt3/2\) from all centers. Its boundary is a sphere
topologically. For each \(a\in Z\) the face \(F_a=B(Z)\cap\partial B(a,1)\)
is a closed disk. Indeed its directions \(u\) at \(a\) satisfy
\(2u\cdot(b-a)\ge |b-a|^2\) for \(b\in Z\setminus\{a\}\), giving a spherically
convex set in an open hemisphere. It has interior by minimality, as seen
by joining an interior point of \(B(Z)\) to a point violating only the
constraint at \(a\). Along this segment all the other constraints are
strict until its far endpoint.

On the relative boundary of \(F_a\) at least one other sphere is active,
since otherwise all the other constraints would be strict. Conversely,
the spheres of two distinct centers intersect transversely, so a point
common to two faces is on the boundary of each. Call a point of \(B(Z)\)
on at least three defining spheres a triple point. There are finitely many
such points. Three noncollinear centers determine at most two, and three
distinct collinear centers have no common equidistant point.
All triple points belong to \(Y\) by termination and hence to \(Z\) by the
retention argument. Each face boundary contains at least two triple points.
Otherwise removing at most one point leaves a connected curve on which the
unique neighboring face is locally constant, say \(F_b\). By closure the
whole boundary would be in the intersection circle of the two spheres.
A simple closed curve in a circle is the whole circle. It would also be the
boundary of \(F_b\), so the two disks would exhaust the boundary sphere,
contradicting the existence of the other faces.

Thus \(a\) has at least two mates in \(Z\), and every center lies on the
boundary of at least two faces. Mark all centers as vertices on the face
boundaries. Between successive marks the neighboring face is constant,
since every triple point is marked. These arcs give a cell decomposition
with \(|Z|\) vertices and \(|Z|\) disk faces, allowing vertices of degree two.
Euler's formula gives \(2|Z|-2\) edges. Counting vertices on the face
boundaries gives twice the number of edges. It also gives \(2e(Z)\),
since \(b\) lies on the boundary of \(F_a\) exactly when \(|a-b|=1\).
\end{proof}

\subsection{Restriction to the parent and convergence}

\begin{proof}[Proof of Proposition~\ref{prop:fixed-density}]
Apply Lemma~\ref{lem:contact-net} to \(Z\). Prescribe the support point \(a\)
on \(C_a\) and \(a+u\) on \(-C_a\) at normal \(u\). Choose either ordinary
filling in each rectangle, with the complementary choice on its antipode.
The traces agree on every side, so gluing gives a width-one body \(M\)
containing \(Z\). In particular
\[
 M\subseteq B(Z)=B(Y)\subseteq B(E_0).
\]
By \eqref{eq:net-outer} we have \(h_M\le h_K+\varepsilon\). Applying this
at \(-u\) and using width gives \(h_M\ge h_K-\varepsilon\).
The net is used only for the upper estimate, so deleting some of its points
causes no problem. We also obtain uniform control of the endpoints.
Write \(x=X_K(u)\) and \(y=X_M(u)\). The upper support bound implies
\(M\subseteq K+\varepsilon B^3\), where \(B^3\) is the unit ball.
Since \(x-u\in K\) and \(K\) has diameter one, \(|y-x+u|\le1+\varepsilon\).
The lower support bound gives \(u\cdot(y-x)\ge-\varepsilon\), whence
\[
 |X_M(u)-X_K(u)|^2\le4\varepsilon+\varepsilon^2 .
\]

Each parent side belongs to the signed polygon of its common site \(a\).
No open rectangle crosses it. Orient a direction in the open side from
\(a\) towards its mate, reversing the normal if necessary. It is a positive
combination of the two end directions. By \eqref{eq:unique-mate} the mate
has no second mate and therefore cannot be in \(Z\). Thus the open side
contains no further corner.

At a parent corner exactly two signed polygons meet, and they intersect
only there. By finiteness a sufficiently small circle about the corner
misses every polygon and closed rectangle that does not contain the corner.
The sector inside the parent cuts out an arc of this circle whose ends
are in different polygons. Their traces are closed and disjoint, so some
point of the arc lies in an open rectangle. This rectangle is incident
at the corner and cannot cross a parent side. It is unique since its
angle exceeds \(\pi/2\) and the parent angle
is less than \(\pi\). Both incidences of every interior contact stay in the
parent. This gives the linked family. Each gap belongs to a single signed polygon,
since distinct signed polygons meet only at contacts, which are rectangle
corners. Thus one endpoint is constant there and the saving vanishes.

For completeness, paired areas converge directly in the chart
\(u=(s,t,1)/g\), \(g=\sqrt{1+s^2+t^2}\), on the fixed planar rectangle.
For a support \(f=h_M(s,t,1)\) the support point is
\((f_s,f_t,f-sf_s-tf_t)\), giving area density \(g\det D^2 f\).
The same formula applies to \(g-f\) for the opposite patch. By the
endpoint estimate the gradients converge uniformly as \(\varepsilon\to0\).
They have a common Lipschitz bound by the width-one support map
estimate. The Hessians converge weakly against integrable tests by
distributional convergence and uniform boundedness. The identity
\[
 \det D^2 f=\partial_s(f_s f_{tt})-\partial_t(f_s f_{st})
\]
holds in distributions by mollification. It gives distributional convergence
of both determinants by the uniform gradient convergence. The determinants
are uniformly bounded too, so testing against \(g\) on this rectangle follows
by approximation in \(L^1\). This proves the claimed convergence.
\end{proof}

In particular the bound \(\sum_i W_*(P_i,Q_i)\le W_*(P,Q)\) for linked
families implies \(\mathcal S(F)\le W_*(P,Q)\), since the actual child
savings are bounded by the optimized ones. Conversely, gluing best ordinary
fillings in any linked family gives the finite bound from the continuous
one. To transfer rigidity we will keep the actual fillings of the
approximating sequence.

\section{Plane sections in two orthogonal frames}\label{sweep}

Consider any finite linked family with ordinary child fillings, making
either choice independently on each child. By gluing and completion these
are patches of a genuine body, with the same exterior as either parent
model. Denote the actual savings by $W_i$. We adapt the section argument of
\cite[Sections~4--5]{strong}. Until Section~\ref{sec:cut} the parent is a square $D_\square=D(P,P)$. We set
\[
 J=W(P,P)-\sum_i W_i=\calA(F)-\calA(F_0).
\]
Here $F_0$ is either ordinary reference. In particular we may change
frames without changing $J$. We seek a bound independent of the number,
shape and orientation of the children. The method is to compare volumes
in two perpendicular frames and use the smaller volume to control a
section of the unknown surface.

Take orthogonal unit vectors \(l,e,n\) such that the four sites are \(dn\pm Pl\) and \(\pm Pe\). From now on put
\[
 0<P\le\tfrac12,\quad d=\sqrt{1-2P^2},\quad R=\sqrt{1-P^2},
\]
\[
 a=P/R,\quad\theta=\arctan(P/d)=\arcsin a,\quad
 n_\phi=n\cos\phi+e\sin\phi .
\]
Use the ordinary reference retaining the arc \(dn-Rn_\phi\), \(|\phi|\le\theta\),
between the sites \(\pm Pe\). The positive patch of this reference is a spindle surface.
Its section at coordinate \(p\) along \(l\) is the arc
\[
 dn+pl+c\,n_\phi,\qquad A=\sqrt{1-p^2},\quad c=A-R,\quad
 T=p/A,\qquad -P\le p\le P .
\]
Indeed the support point is \(dn-Rn_\phi+u\) when \(u=pl+A n_\phi\). The rest of the
positive patch maps to the two endpoints \(dn\pm Pl\).

\subsection{The planar sections}
In the plane \(l\cdot x=p\) measure points from \(dn+pl\). For \(|\phi|\le\theta\),
write \(c+h(p,\phi)\) for the support of this section in direction \(n_\phi\). The
origin of the plane lies on the chord of the two fixed sites. Parametrize the normal
square by
\[
 u=\sin s\,l+\cos s\,n_\phi,\qquad
 |\phi|\le\theta,\quad |\tan s|\le (P/d)\cos\phi .
\]
For fixed \(\phi\), \(p(s)=l\cdot X(u)\) increases weakly from \(-P\) to \(P\), since
\[
 0\le p'(s)=\cos s\,u_s\cdot dX(u_s)\le\cos s .
\]
Integrate first on generic meridians and use continuity. If $p(s)=p$, the supporting
inequality at $u$ restricted to that plane gives exactly the support at $n_\phi$. At
$\phi=\pm\theta$ the prescribed side data give the points $c n_{\pm\theta}$ in the
centered plane. At $p=\pm P$ all the specified directions support the corresponding
chord endpoint.

\paragraph{The end sections for smaller squares.}
We take only the part of the body with $|p|\le P$ in the closed wedge
\[
  dn+pl+r n_\alpha,\qquad r\ge0,\quad |\alpha|\le\theta.
\]
At either end the support in direction $n$ relative to the chord endpoint is zero, so
the clipped section is a single point. The whole plane need not be a supporting plane
when $2P<1$. At an interior level the origin of the centered section is interior by
strict convexity. As $\phi$ increases, its unique support point follows the section
boundary in positive order with possible pauses. Its radial angle has a continuous lift
differing from $\phi$ by less than $\pi/2$, and the radial map of this convex curve is
one-to-one. The two fixed end directions therefore sweep precisely the outer arc in the
wedge. Every point on this arc is realized by some \(X(u)\) in the normal
square, by the meridian argument. Conversely, every \(X(u)\) in the square
belongs to one of these arcs or is a chord endpoint. The radial sides join
the center to \(c n_{\pm\theta}\), independently of the filling. The same
clipping applies to the opposite patch in its own frame.
\begin{lemma}[Concavity of the excess]\label{tent}
For fixed \(\phi\), \(h\) is concave in \(T\in[-a,a]\), vanishes at both ends and is
nonnegative. At \(\phi=\pm\theta\) both \(h\) and \(h_\phi\) vanish.
\end{lemma}
\begin{proof}
Project onto the plane spanned by \(l,n_\phi\). The upper curve has height \(c+h\)
relative to \(dn\). A supporting slope is \(-\tan s\) at \(p=p(s)\). With \(v=\tan s\) a
monotone inverse slope parameter, \(h_p=T-v\) almost everywhere.
The inequality for \(p'\) gives, between any two inverse values,
\(\Delta p\le\Delta\sin s\). Consequently \(dv/dp\ge(1+v^2)^{3/2}\) at differentiability points, and any singular increase of \(v\) has the favorable sign. Since \(dT/dp=(1+T^2)^{3/2}\), the tangent inequality for the convex function \((1+x^2)^{3/2}\) gives
\[
 h_{pp}\le (3p/A^2)h_p,\qquad
 \frac{d}{dp}\big(A^3h_p\big)\le0 .
\]
These inequalities hold also as measure inequalities by the stated sign of the singular
part. As \(h_T=A^3h_p\), this proves concavity. The endpoint assertions follow from the
fixed points and the radial end normals.
\end{proof}
The section support point has coordinates
\((c+h)n_\phi+h_\phi n'_\phi\). Uniqueness gives continuity of \(h,h_\phi\)
jointly, by taking limits of support points using the compact normal
square and the sweep above. Slopes in \(p\) are uniformly bounded.
The section arcs are rectifiable, and at a corner the normal angle can
run over an interval.

At an outer point \(r n_\alpha\) of the clipped section choose a
supporting direction \(n_\phi\) in the sweep. By Lemma~\ref{tent},
\[
 r\ge r\cos(\phi-\alpha)=c+h(p,\phi)\ge c .
\]
Thus the section contains the entire reference sector.

Let \(L_p\) be the length of the section arc and \(b_p\) the area between it and the
circular arc of radius \(c\). Then \(b=\int_{-P}^P b_p\,dp\) is the
volume of the clipped body in excess of the clipped spindle reference.
Denote by \(d\ell_p\) arclength assigned to the normal angle of the curve, with zero
mass on the normal interval of a corner. The two planar area formulas are
\begin{equation}\label{plane}
 L_p-2\theta c=\int h\,d\phi,\qquad
 2b_p=\int c h\,d\phi+\int h\,d\ell_p .
\end{equation}
Indeed, for \(f=c+h\), \(d\ell_p=f\,d\phi+d f_\phi\) by differentiating \(f
n_\phi+f_\phi n'_\phi\) along the curve. This is also the elementary turning-angle
formula on each smooth arc, with the corner intervals included. The enclosed sector area
is \(\frac12\int f\,d\ell_p\) by summing oriented triangles from the center. The end
derivatives vanish. Subtracting the disk sector gives \eqref{plane}.

\subsection{Selecting the smaller sector volume}
Exchange the two edges by moving the origin to \(dn\) and using the frame \(e,l,-n\) in
place of \(l,e,n\). This views the opposite patch in exactly the same way. Write
\(\widehat b\) for the resulting volume, and \(b_1\) for the value of \(b\) on the other
ordinary reference. Then
\begin{equation}\label{bal}
 J/2=b+\widehat b-b_1.
\end{equation}
To see this, compare the body with the completion obtained by inserting
the spindle reference on \(D_\square\) and its opposite on \(-D_\square\).
In the flux formula for volume with vector field \(x/3\), the contributions
from all other normals cancel because the support maps coincide there.
On the positive patch the flux difference is \(b\). Indeed, close each
surface by the radial faces of its clipped body and apply the divergence
theorem. The radial faces agree and the end sections are points. On the
opposite patch the same calculation in the exchanged frame gives
\(\widehat b-b_1\), since the comparison body now presents the other
ordinary filling. Both calculations use the same ambient field \(x/3\).
This argument adds flux differences without requiring the two clipped
bodies to be disjoint. Finally, the change in total area is \(J\), so
the change in volume is \(J/2\) by \eqref{eq:area}.

Choose the frame with $b\le\widehat b$. For any $B_P>b_1$ we have
\begin{equation}\label{budget}
  J<2(B_P-b_1)\quad\Longrightarrow\quad 2b\le b_1+J/2<B_P .
\end{equation}
For an estimate valid at all sizes put $x=P^2$, $B(x)=.089+.429x$ and
$B_P=P^8 B(x)$. At $P=1/2$ we shall also use the separate budget $.000767$.

\subsection{The uniform volume bound}
At level $p$ on the other ordinary reference, the radial boundary in the wedge has radius
\[
 r_b(\alpha)=\sqrt{A^2-R^2\sin^2\eta}-R\cos\eta,\qquad
 \eta=\theta-|\alpha|.
\]
Indeed for $\alpha\ge0$ the cap has center $-Pe$, at centered planar offset $-R
n_\theta$, and the sphere equation gives the formula. Its outward normal has
$e$-component at least $P$ and lies in the normal square. For the latter assertion the
angle of $R n_\theta+r_b n_\alpha$ belongs to $[0,\theta]$, and $|p|/A\le
a\le(P/d)\cos\theta$. Reflection gives the other half. At $\alpha=0$ the two arcs meet.

Write $y=|p|/P$, $\delta=(1-y^2)/(A+R)=c/x$ and $t=R\sin\eta/P$. Put
\[
 A_t=\sqrt{1-x(y^2+t^2)},\qquad R_t=\sqrt{1-x(1+t^2)},\qquad
 Z_t=\frac{(A+A_t)^{-1}+(R+R_t)^{-1}}{A_t+R_t}.
\]
Rationalization gives $r_b/c=(A+R)/(A_t+R_t)=1+xt^2Z_t$. Polar integration of the
difference from the disk sector gives
\[
 b_1=\int_{-P}^P\!\!\int_0^\theta(r_b^2-c^2)\,d\eta\,dp,\qquad
 \frac{b_1}{P^8}=2\int_0^1\!\!\int_0^1
 \frac{\delta^2 t^2 Z_t(2+xt^2 Z_t)}{R_t}\,dt\,dy .
\]
This ratio is convex in $x$ on $[0,1/4]$. Each reciprocal of a sum of the displayed
square roots has nonnegative Taylor coefficients, by expanding the denominator about its
positive constant term and using the geometric series. The expansions converge uniformly
here since every radical is at least $1/\sqrt2$. Products and integration preserve the
signs. At zero the value is $4/45$.

For a reproducible check at the other end, the integral in $\eta$ equals
\[
 2RA\theta-R^2(\theta-\sin\theta\cos\theta)
 -P\sqrt{A^2-P^2}-A^2\arcsin(P/A).
\]
Integration in $p$ yields
\[
 b_1=2R\theta\arcsin P+\tfrac23xd-4P(1-x/3)\theta+\tfrac43\arctan(x/d).
\]
For the last integrand integrate by parts with primitive $p-p^3/3$ for $A^2$, and use
$p=R\sin v$ in the remainder. At $P=1/2$, $\arctan(x/d)=\pi/2-2\theta$, so
\[
 256 b_1=256\left(\frac{\pi\sqrt3}{6}\theta+\frac{2\pi}3+
             \frac1{6\sqrt2}-\frac92\theta\right)<.1961.
\]
Both endpoint upper bounds are strictly below $B(x)$ at the respective endpoints. Thus $b_1<P^8B(x)$ by convexity.

\section{A projection estimate for the area deficit}\label{sec:projection}
Integrals without limits in \(p,\phi\) range over \([-P,P]\times[-\theta,\theta]\).
The next estimate relates arc length to the weighted area of the triangles in
Figure~\ref{fig:slopes}. Write \(v=T-h_p\) as in Lemma~\ref{tent}, and set
\[
 E(v,T)=\int_{\min(v,T)}^{\max(v,T)}
            \frac{|x-v|}{(1+x^2)^2}\,dx .
\]
\begin{lemma}[Two projections]\label{projection}
The deficit of the linked family satisfies
\[
 J/2\ \ge\ b-\iint E(v,T)\,dp\,d\phi .
\]
\end{lemma}
\begin{proof}
Write \(S_X\) for the area of the positive surface and \(s(u)=X(u)\cdot u\). A subscript
\(0\) denotes the spindle reference. By the reduction formula and \(\tr
dX=\operatorname{div}_{\Sph}(X-su)+2s\),
\[
 J/2=S_X-S_{X,0}-\int_{D_\square}(s-s_0)\du.
\]
Indeed sum the surface divergence of \(X-su\) piece by piece. The seam fluxes cancel and
the difference of the outer boundary terms vanishes since the fields coincide there.

\emph{Projection of the surface.}
At a regular point with normal \(u=\sin s'\,l+\cos s'\,n_\phi\), use the unit vector \(p
l+A n_\phi\). Its scalar product with \(u\) is at most one, with equality on the
reference. The integral of the term \(p\sin s'\) changes by \(b\), by the divergence
theorem applied to \((l\cdot x)l\) on the swept sectors. The integral of \(A\cos s'\) is
\(\int A L_p\,dp\), since projection onto the slicing coordinate has tangential Jacobian
\(\cos s'\). This is Cavalieri's formula on the surface, applied on the finitely many
smooth pieces. Thus
\begin{equation}\label{pr1}
 S_X-S_{X,0}\ge b+\iint A h\,dp\,d\phi .
\end{equation}

\emph{Projection of the supporting lines.}
For a fixed \(\phi\) and \(x=\tan s'\), locally put \(B=(P/d)\cos\phi\). After removing
the translation \(dn\), the support in direction \(xl+n_\phi\) equals
\[
 g(x)=\max_{|p|\le P}\{c+h+px\}
     =-Px+\int_{-P}^P(x-v(p))_+\,dp .
\]
Indeed the concave function under the maximum starts at \(-Px\) and increases until its
derivative becomes nonpositive. For the circular reference replace \(v\) by \(T\). The
normal integral at this \(\phi\) is
\(\int_{-B}^{B}(g-g_0)(1+x^2)^{-2}dx\), using \(d\sigma=\cos s'\,ds'\,d\phi\) and the extra factor \(\cos s'\) for the unit support.
For \(-B\le v,T\le B\), subtracting two positive parts leaves a linear contribution and a triangle,
\[
 \int_{-B}^B\frac{(x-v)_+-(x-T)_+}{(1+x^2)^2}\,dx
   =(T-v)\int_T^B\frac{dx}{(1+x^2)^2}+E(v,T).
\]
Since \(T-v=h_p\), integration by parts in \(p\) turns the first term into \(\int
Ah\,dp\), using \(T_p=A^{-3}\) and \(1+T^2=A^{-2}\). This cancels the last term of
\eqref{pr1}, proving the lemma.
\end{proof}

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1.02cm,y=.8cm,font=\small]
\foreach \offset in {0,6.6}{
\begin{scope}[shift={(\offset,0)}]
\draw[->,ink] (-.15,0)--(4.65,0) node[right] {\(x\)};
\draw[->,ink] (0,-.08)--(0,2.7);
\end{scope}}
\fill[sea!18] (1,0)--(2.5,1.5)--(4.3,1.5)--(4.3,0)--cycle;
\fill[gold!42] (1,0)--(2.5,1.5)--(2.5,0)--cycle;
\draw[ink,thick] (0,0)--(1,0)--(2.5,1.5)--(4.3,1.5);
\draw[dashed] (2.5,0)--(2.5,1.5);
\node[below] at (1,0) {\(v\)}; \node[below] at (2.5,0) {\(T\)};
\node at (2,2.25) {\(v<T\)};
\begin{scope}[shift={(6.6,0)}]
\fill[sea!18] (1,0)--(4.3,0)--(4.3,-1.5)--(1,-1.5)--cycle;
\fill[gold!45] (1,0)--(2.5,-1.5)--(1,-1.5)--cycle;
\draw[ink,thick] (0,0)--(1,0)--(2.5,-1.5)--(4.3,-1.5);
\draw[dashed] (1,0)--(1,-1.5);
\node[above] at (1,0) {\(T\)}; \node[above] at (2.5,0) {\(v\)};
\node at (2,2.25) {\(T<v\)};
\end{scope}
\end{tikzpicture}
\caption{The graph of \((x-v)_+-(x-T)_+\). In each case subtract the signed step \((T-v)\mathbf1_{x>T}\). What remains is the positive orange triangle. Its area with density \((1+x^2)^{-2}\) is \(E(v,T)\).}
\label{fig:slopes}\end{figure}

\subsection{Controlling the triangles}
A point of a section has the form
\(dn+pl+r n_\alpha\). If it realizes \(h>0\) at some \(\phi\), then
\[
 h=r\cos(\phi-\alpha)-c,\qquad h_\phi=-r\sin(\phi-\alpha).
\]
Its two end projections $r\cos(\pm\theta-\alpha)$ are at most $c$. Since the projection
at $\phi$ exceeds $c$, the radial angle satisfies $|\alpha|<\theta$. Its distances from
\(\pm Pe\) are at most one, whence
\begin{equation}\label{circle}
 r^2+2Rr\cos(\theta-|\alpha|)\le A^2-R^2,\qquad
 \frac rc-1\le z_{\rm top}:=\frac{A+R}{\sqrt{A^2-P^2}+d}-1
 <.225 .
\end{equation}
Here and below use ratios with $c$ in the denominator only for $|p|<P$. The bound comes
from $\alpha=0$. By rationalization $1+z_{\rm top}$ is the average of $s/\sqrt{s^2-P^2}$
on $[R,A]$, hence is at most $R/d\le\sqrt{3/2}$.
Set \(\beta=A+.0104\). We claim
\begin{equation}\label{triangle}
                    2E(v,T)\le\beta A^3 h_p^2 .
\end{equation}
Reflect the \(p\)-axis to assume \(p\ge0\). If \(v\ge T\), the weight in the triangle is
at most \(A^4\) and the claim follows. Otherwise write \(w=T-v=h_p>0\). The left secant
of the concave function of \(T\) gives
\[
 w\le\frac{.225c}{A^3(a+T)}
      =\frac{.225R^2(a-T)}{A(A+R)} .
\]
Since $p(a-T)\le p(a-p)\le a^2/4$, we have
$pA^2w\le .225P^2/(4(1+R))$ and $\lambda=2pAw<.018$.
Use \(1+(T-yw)^2\ge A^{-2}(1-\lambda y)\) to obtain
\[
 \frac{2E}{A^3 w^2}\le A\int_0^1\frac{2(1-y)}{(1-\lambda y)^2}\,dy
 \le A+\frac{4pA^2 w}{3(1-\lambda)}<A+.0104 .
\]
The coefficients after integration are $2/(j+2)$.

\section{Interpolation of plane sections}\label{sec:interpolate}
Write \(\mu_\phi=-d h_T\), the nonnegative measure of slope drops on \((-a,a)\), and
\(d\mu=d\mu_\phi\,d\phi\). Its mass is bounded uniformly because the slopes are bounded.
Write \(\int f\,d\mu\) with \(p\) and \(T\) related as above. Define
\[
 \Psi(p)=\int_{|p|}^P\frac{C(s)}{(1-s^2)^{3/2}}\,ds,\qquad
 C(s)=\int_0^s c(q)\,dq=\frac{\arcsin s+s\sqrt{1-s^2}}2-Rs .
\]
The elementary tent kernel on \([-a,a]\) is
\[
 G(s,p)=\frac{(a+\min(T(s),T(p)))(a-\max(T(s),T(p)))}{2a}.
\]
It has a unit drop in slope and vanishes at the ends. Hence \(h(s,\phi)=\int
G(s,p)\,d\mu_\phi(p)\). Integrating the kernel against \(c(s)\,ds\) or \(ds\) gives
respectively \(\Psi(p)\) or \(c/(AR)\), as is checked by two differentiations in \(T\)
with zero end values. In particular
\begin{equation}\label{kernel}
 \iint ch\,dp\,d\phi=\int\Psi\,d\mu,\qquad
 \iint h\,dp\,d\phi=\int\frac c{AR}\,d\mu,\qquad
 \Psi\ge c x k.
\end{equation}
Use the following dimensionless chord bound, with $x=P^2$, $y=|p|/P$ as before,
\[
 L=\int_0^1\frac{t^2}{\sqrt{1-xt^2}}\,dt,\qquad
 k_c=\frac{1+R}{R}L-\frac1{2(1+R)},\qquad k_e=\frac{L}{R^2},\qquad
 k=k_c+(k_e-k_c)y^2.
\]
For the last estimate, \(\Psi/c\) is the average on \([R,A]\) of \(C(s)/(s(1-s^2))\),
\(s=\sqrt{1-\xi^2}\), in the variable \(\xi\).
The power series in \(s^2\) has constant term \(1-R\) and all higher coefficients
negative. Indeed \(1-R\le1-\sqrt3/2<1/6\), the first correction of
\(C(s)/s\) is \(-s^2/6\), and the later coefficients are negative.
Taking \(\xi=(1-\tau)R+\tau\sqrt{1-p^2}\), \(0\le\tau\le1\), shows
this average is concave in \(p^2\), as \(1-\xi^2\) is nonnegative, convex and increasing
in \(p^2\). The endpoint values of $\Psi/(cx)$ are exactly $k_c,k_e$. Indeed
$C(P)=P^3L$, and a primitive of $C(s)/(1-s^2)^{3/2}$ is
$sC(s)/\sqrt{1-s^2}-s^2/2-R\sqrt{1-s^2}$. At $p=P$ use the limit $\Psi/c=C(P)/(PR^2)$.
This proves \eqref{kernel}.

\subsection{An angular identity}
Let \(\calE(\phi)=\int h_T^2\,dT\). Then
\(\calE=\int h\,d\mu_\phi\) and \(\calE'=2\int h_\phi\,d\mu_\phi\).
For the second identity subtract the two energies at angles \(\phi,\psi\) and integrate
by parts once. The result is
\(\int(h(\cdot,\psi)-h(\cdot,\phi))\,d(\mu_\psi+\mu_\phi)\).
Divide by \(\psi-\phi\) and use continuity of \(h_\phi\). The measures converge against
continuous functions vanishing at the ends by uniform boundedness of mass and
distributional convergence, so corners cause no extra term. Since the end energies
vanish, integrating the derivative of \(\phi\calE/6\) gives
\[
 \int\beta h\,d\mu=\int Z\,d\mu,\qquad
 Z=u h-\tfrac13\phi h_\phi,\qquad u=A+.0104-\tfrac16 .
\]
Here \(u\) denotes a scalar throughout the estimates that follow. As \(\beta\) is
concave in \(T\) (\(\beta_{TT}=-(1-3p^2)A^3\)), integration by parts
with zero end values for \(h\) gives
\[
 \int\beta h_T^2\,dT
 =\int\beta h\,d\mu_\phi+\tfrac12\int\beta_{TT}h^2\,dT
 \le\int\beta h\,d\mu_\phi .
\]
Since \(dp=A^3\,dT\), we have \(A^3h_p^2\,dp=h_T^2\,dT\).
Combining Lemma~\ref{projection}, \eqref{triangle}, \eqref{plane}
and \eqref{kernel}, we obtain
\begin{equation}\label{central}
 J\ge 2b-\int Z\,d\mu
   =\int(\Psi-Z)\,d\mu+\calB,\qquad
 \calB=\int_{-P}^P\int h\,d\ell_p\,dp .
\end{equation}

\subsection{One section and two sections}
Let \(I\) denote piecewise linear interpolation in \(T\) at the two ends and any chosen
interior nodes. Then \(h\ge Ih\) and \(c\ge Ic\). The latter follows from
\(c_{TT}=-(1-3p^2)A^3\). Planar mixed area is symmetric, giving
\begin{equation}\label{mixed}
 \calB\ge\int\!\!\int (Ih)\,d\ell_p\,dp
 =\iint[c(Ih)-(Ic)h]\,dp\,d\phi+\int\!\!\int h\,(I\,d\ell)_p\,dp
 \ge\iint[c(Ih)-(Ic)h]\,dp\,d\phi .
\end{equation}
Indeed interpolate the section supports by Minkowski addition with the nonnegative
interpolation coefficients. Use \(d\ell_p=(c+h)d\phi+d h_\phi\) and integrate the mixed
term by parts. The boundary terms vanish, and the interpolated arclength measure is
positive.

\paragraph{One node.}
At a fixed \(p\) put \(\tau(s)=G(s,p)/G(p,p)\), so \(Ih(s)=\tau(s)h(p)\). Adding \(\iint
ch\) to \eqref{mixed} and using \((c-Ic)h\ge(c-Ic)Ih\) yields
\[
 2b\ge\left(\frac{2\Psi(p)}{G(p,p)}-c(p)\int_{-P}^P\tau(s)^2ds\right)
                      \int_{-\theta}^{\theta}h(p,\phi)\,d\phi .
\]
The squared tent has largest integral when its apex is centered. At each level its
superlevel length in \(T\) is fixed and the density \((1+T^2)^{-3/2}\) is even
decreasing away from zero. The centered value is
\[
 P M=2\left[P-2(1-R)/a+(\operatorname{arctanh}P-P)/a^2\right],
 \qquad M=2-\frac{4R}{1+R}+2R^2\sum_{j\ge0}\frac{x^j}{2j+3}.
\]
Using $G(p,p)=c(A+R)/(2PRA^2)$ gives
\begin{equation}\label{one}
 2b\ge P^3 m\int h(p,\phi)\,d\phi,\qquad
 m=\frac{4RA^2 k}{A+R}-M\delta .
\end{equation}
The scalar estimates below verify $m>0$ independently of the volume restriction.

\paragraph{Two nodes.}
Take $\pm p_0=\pm4P/5$. Write $c_0=c(p_0)$ and add a subscript $0$ for evaluation at $y_0=4/5$. Set
\[
 B_0(p)=\min\left(1,\frac{a-|T|}{a-T(p_0)}\right).
\]
Then \(Ic=c_0B_0\) and \(I\Psi=\Psi(p_0)B_0\). On functions with zero
end values use the inner product \(\langle f,g\rangle=\int f_Tg_T\,dT\).
Interpolation is an orthogonal projection, since the slope of an
interpolant is constant between nodes and \(f-If\) vanishes at every node.
As \(-\Psi_{TT}=cA^3\) and \(-d h_T=d\mu_\phi\), this gives
\[
 \int c(Ih)\,dp=\langle\Psi,Ih\rangle
 =\langle I\Psi,h\rangle=\int(I\Psi)\,d\mu_\phi .
\]
From \(Ic\le c_0\), \eqref{mixed}, \eqref{kernel} and \eqref{central} we obtain
\begin{equation}\label{Q}
  \boxed{\quad J\ge\int(cxQ-Z)\,d\mu,\qquad
  Q=k+\delta_0\left(k_0\,\frac{B_0}{\delta}-\frac1{AR}\right).\quad}
\end{equation}

We use the one-node bound only to restrict the size of an individual
section under \eqref{budget}. The two-node bound is the one entering $J$.
Section~\ref{sec:fixed} suffices for the three tetrahedral squares.
Appendix~\ref{sec:check} treats the entire range of sizes independently.

\section{An elementary estimate for the tetrahedral square}\label{sec:fixed}

The square used after tetrahedral containment admits a short check by polynomial
multiplication. We give all constants, since a positive margin will allow us
to pass from finite families to arbitrary fillings.

\begin{lemma}\label{lem:fixedscalar}
Let $P=1/2$ and choose the frame with $b\le\widehat b$. If
$J<2(.000767-b_1)$, then
\[
             J\ \ge\ 6\cdot10^{-5}\int c\,d\mu .
\]
The hypothesis holds whenever $J<2\cdot10^{-6}$.
\end{lemma}

\begin{proof}
Here $R=\sqrt3/2$, $d=1/\sqrt2$, $a=1/\sqrt3$ and $\theta=\arcsin a$.
The formula for $b_1$ gives $.0007658957<b_1<.0007658958$.
By \eqref{bal} our only volume restriction is
\[
                  2b\le b_1+J/2<.000767 .
\]
All finite decimals below denote rational numbers.

\paragraph{The coefficients at this scale.}
Write $t=1-A$, so $0\le t\le1-R$, and put
\[
       \kappa=.128-.06t,\qquad m_* =.069+.13t,\qquad
       Q_*=\kappa+c_0\kappa_0\,\frac{B_0}{c}-\frac{c_0}{AR}.
\]
The subscript $0$ means evaluation at $p_0=2/5$.
We claim that $\kappa\le xk$, $m_*\le P^3m$ and $Q_*\le xQ$.
Indeed $xk$ is affine in $p^2$, and the endpoint values $xk_c,xk_e$ in
\eqref{kernel} exceed $.1281,.12078$ respectively. Hence
$xk\ge .1281-.03p^2\ge\kappa$, since $p^2=2t-t^2$.
The bound for $Q_*$ follows from \eqref{Q} using $\delta=c/x$.
For \eqref{one} we have $PM<.37$, so
\[
 P^3m\ge \frac{3aA^2\kappa}{A+R}-.37c\ge m_* .
\]
The middle expression is convex in $t$, since $\kappa$ and $A^2/(A+R)$
are positive, decreasing and convex. At zero its value exceeds $.0692$ and
its derivative exceeds $.14$. We conclude that
\begin{equation}\label{eq:fixedinputs}
  2b\ge m_*\int_{-\theta}^{\theta}h(p,\phi)\,d\phi,\qquad
  J\ge\int(cQ_*-Z)\,d\mu .
\end{equation}

\paragraph{Two restrictions on the radius.}
At an interior level $p$ take a support point with $h(p,\phi)>0$,
radius $r$ and radial angle $\alpha$ as in \eqref{circle}.
Set $z'=r/c-1>0$. Testing the same point at angle $\xi$ gives
\[
  h(p,\xi)\ge c\big[z'-(1+z')(\xi-\alpha)^2/2\big].
\]
Since $|\alpha|<\theta$ and $h(p,\pm\theta)=0$, the whole positive part
of the parabola lies in this angular interval. Integration and
\eqref{eq:fixedinputs} give
\begin{equation}\label{eq:fixedvolume}
  \frac{4\sqrt2}3 m_*c\,\frac{(z')^{3/2}}{\sqrt{1+z'}}
         \le 2b<.000767 .
\end{equation}
For $0\le t\le .073$ set
\[
       z=.13+\frac{.5t}{1-7.3t},\qquad D=.099-.72t .
\]
For $.073<t<1-R$ use $z=z_{\rm top}$ from \eqref{circle} and $D=0$.
We shall verify the three inequalities
\begin{align}
  z'&\le z,\label{eq:fixedrad}\\
  \cos(\theta-D)&\ge
          \frac{1-z(c/R)(1+z/2)}{1+z},\label{eq:fixedang}\\
  Q_*&\ge uz+\frac{(1+z)D^2}{18(u-2/3)}+6\cdot10^{-5}.
       \label{eq:fixedmargin}
\end{align}

\paragraph{How these estimates control the angular derivative.}
By reflection take $\phi\ge0$. Since $h_\phi=-r\sin(\phi-\alpha)$,
\[
 Z+uc=r\{u\cos(\phi-\alpha)+(\phi/3)\sin(\phi-\alpha)\}
     =r\sqrt{u^2+\phi^2/9}\cos(\psi-\alpha),
 \qquad \psi=\phi-\arctan\frac{\phi}{3u}.
\]
We have $.709<u<.85$. The angle $\psi$ increases with $\phi$ and
$0\le\psi\le\theta-.1$, since $\arctan(\theta/2.55)>.1$.
Replacing $\alpha$ by $|\alpha|$ increases the cosine weakly, and the
cosine is positive since $2\theta<\pi/2$.

For $0\le\alpha\le D$ use $r\le c(1+z)$.
For $\alpha\ge D$, the ball constraint \eqref{circle} gives
\[
 r\le r_b(\alpha)=\sqrt{A^2-R^2\sin^2\eta}-R\cos\eta,\qquad
 \eta=\theta-\alpha .
\]
At $\alpha=D$, substituting $c(1+z)$ into the quadratic in \eqref{circle}
shows that \eqref{eq:fixedang} is exactly $r_b(D)\le c(1+z)$.
The logarithmic derivative of $r_b(\alpha)\cos(\psi-\alpha)$ is
\[
 \tan(\psi-\alpha)-\tan\!\left(\arcsin\!\big((R/A)\sin\eta\big)\right)<0 .
\]
Indeed $\eta-\arcsin(R\sin\eta)$ increases to $\theta-\pi/6<.1$,
while $\psi-\alpha\le\eta-.1$ and $A\le1$.
Consequently $Z+uc$ is bounded above by using $r=c(1+z)$ and some
$\alpha\in[0,D]$ in the expression in braces.
Put $v=\phi-\alpha$. Using $v\sin v\le2(1-\cos v)$ and
$\sin^2v\le2(1-\cos v)$ bounds those braces by
\[
 u-\tfrac12(u-2/3)\sin^2v+\tfrac13\alpha\sin v
 \le u+\frac{D^2}{18(u-2/3)} .
\]
Thus \eqref{eq:fixedmargin} gives $cQ_*-Z\ge6\cdot10^{-5}c$.
At zero excess we have $h_\phi=0$ by nonnegativity and the end conditions,
and the same conclusion follows from \eqref{eq:fixedmargin}.

\paragraph{Three polynomial signs.}
Put $A_0=\sqrt{.84}$ and define
\[
 C_- =.13397-t,\qquad
 L_*=\kappa+\frac{.00620}{.134-t}-\frac{.05831}{1-t}.
\]
We have $C_-<c<.134-t$, $\kappa_0 c_0>.00620$ and $c_0/R<.05831$.
For $t\le1-A_0$, $B_0=1$, hence $Q_*\ge L_*$.
On $0\le t\le .073$ consider
\begin{align*}
 F_1&=32m_*^2 C_-^2 z^3-9(.000767)^2(1+z),\\
 F_2&=(.81649+.53D)(1+z)-1+z\frac{C_-}{.86603}(1+z/2),\\
 F_3&=L_*-u z-\frac{(1+z)D^2}{18(u-2/3)} .
\end{align*}
Positivity of $F_1$ gives \eqref{eq:fixedrad} by \eqref{eq:fixedvolume}
and monotonicity of $z^3/(1+z)$. Positivity of $F_2$ gives
\eqref{eq:fixedang}, since $R<.86603$ and
$\cos(\theta-D)\ge .81649+.53D$ for $0\le D\le.099$.
This last bound follows from $\cos\theta=\sqrt{2/3}$,
$\sin\theta=1/\sqrt3$, $\cos D\ge1-D^2/2$ and $\sin D\ge D-D^3/6$.

For each row multiply $F_i$ by $B_i(t)/B_i(0)$, where
\[
 B_1=(1-7.3t)^3,\quad B_2=(1-7.3t)^2,\quad
 B_3=(.134-t)(1-t)(1-7.3t)(u-2/3).
\]
For a resulting polynomial $\sum_{j=0}^n a_j t^j$ set
\[
 b_i=\sum_{j=0}^i a_j(.073)^j\frac{\binom{i}{j}}{\binom{n}{j}}
                      \qquad(0\le i\le n).
\]
With $q=t/.073$ the polynomial equals
$\sum_i b_i\binom ni q^i(1-q)^{n-i}$ by the binomial theorem.
Direct multiplication gives the following lower integers in Bernstein order.
\[
\begin{array}{cccc}
\toprule
 & n&\text{scale}& \lfloor\text{scale}\cdot b_i\rfloor\\
\midrule
 F_1&7&10^{10}&245,\ 150,\ 80,\ 68,\ 104,\ 159,\ 201,\ 215\\
 F_2&3&10^7&33422,\ 4711,\ 50148,\ 70582\\
 F_3&5&10^7&27984,\ 14052,\ 6170,\ 2350,\ 899,\ 631\\
\bottomrule
\end{array}
\]
The Bernstein weights are nonnegative and sum to one. The first two
polynomials are positive. Since $0<B_3(t)/B_3(0)\le1$, we obtain
$F_3\ge631/10^7>6\cdot10^{-5}$, proving \eqref{eq:fixedmargin}.

\paragraph{Outer sections.}
Here \eqref{eq:fixedrad} follows from \eqref{circle}, and
\eqref{eq:fixedang} is an equality.
As a function of $t$, $1+z_{\rm top}$ is the average of
$s/\sqrt{s^2-P^2}$ on $[R,1-t]$. The integrand is convex, hence this
average is convex by linear parametrization of the interval. At $t=.073$
and $t=1-R$ the respective values of $z_{\rm top}$ are below $.2053$
and $.22475$, using the limit at the second endpoint. Thus
$z_{\rm top}\le .182+.34t$ on the whole outer interval.
Maximizing the quadratic gives $uz_{\rm top}\le u(.182+.34t)<.162$.
Up to $1-A_0$, differentiation gives $Q_*\ge L_*\ge L_*(.073)>.1623$.
For $t\ge1-A_0$ we have
\[
 \frac{B_0}{c}=\frac{4(A+R)}{3A^2(a+|T|)(a-T(p_0))}
 \ge\frac{4(1+R/A_0)}{3(a-T(p_0))} .
\]
Indeed $A(a+|T|)=aA+|p|\le1$ by monotonicity up to $P$.
Using $\kappa>.1199$, $A\ge R$ and the preceding bounds on
$\kappa_0c_0$ and $c_0/R$ gives $Q_*>.166$. This proves
\eqref{eq:fixedmargin} throughout. Integration in \eqref{eq:fixedinputs}
proves the lemma.
\end{proof}

All numerical bounds in this section can be checked by squaring for square
roots and by taking $0\le j<24$ in the series
\[
 \arcsin s=\sum_{j\ge0}\binom{2j}{j}\frac{s^{2j+1}}{4^j(2j+1)},\qquad
 \operatorname{arctanh}s=\sum_{j\ge0}\frac{s^{2j+1}}{2j+1}.
\]
Both tails are at most $s^{49}/(1-s^2)$ for $0\le s<1$.
Use $\pi=6\arcsin(1/2)$ and $\tan(.1)\le .1/(1-.1^2/2)$.

\section{Rigidity under approximation and equality for rectangles}\label{sec:limit}

\subsection{From the section estimate to the support norm}
Fix $P$. For a square let $d_\square$ be the smaller of the two uniform
distances of the unit support function $F/g$ to the ordinary choices on
the square with the four sites fixed. Either distance is unchanged on passing to
the opposite patch. Write $J=W(P,P)-\sav(F)$.
For a finite ordinary family this is the deficit for the actual choices.
In the frame with smaller $b$, the scalar estimates give
\begin{equation}\label{eq:measuregap}
 J<2(B_P-b_1)\quad\Longrightarrow\quad J\ge\delta_P\int c\,d\mu ,
\end{equation}
where $\delta_P>0$. For $P=1/2$ we may use $B_P=.000767$ and
$\delta_P=6\cdot10^{-5}$ by Lemma~\ref{lem:fixedscalar}. For all sizes
use $B_P=P^8(.089+.429P^2)$ and $\delta_P=4.7\cdot10^{-7}P^2$
by Appendix~\ref{sec:check}. In both cases the threshold is strictly positive.
In particular $J<0$ is impossible.

\begin{proposition}[Quantitative comparison on a square]\label{prop:square}
For every admissible filling of $D(P,P)$ one has $J\ge0$. With
$B_P$ and $\delta_P$ as above,
\begin{equation}\label{eq:stabsquare}
 J\ge \frac{4\sqrt2}3\,\delta_P aR^5 d_\square^{3/2}
 \qquad\text{if }J<2(B_P-b_1).
\end{equation}
\end{proposition}

\begin{proof}
First suppose the filling comes from a finite linked family with
ordinary fillings. In the frame of \eqref{eq:measuregap} put
$H=\max h$. Suppose $H>0$, attained at $(p_*,\phi_*)$ in the interior.
Here $h_\phi=0$, so the supporting point in this section is radial, with
$r=c(p_*)+H\le1$ by diameter. Testing this same point at every angle gives
\[
 h(p_*,\phi)\ge H-r(1-\cos(\phi-\phi_*))
                \ge H-\tfrac12(\phi-\phi_*)^2 .
\]
The end values vanish, so the positive part of this parabola fits in the
angular interval. Its integral is $4\sqrt2\,H^{3/2}/3$.
For each $\phi$, concavity in $T$ puts the graph above the tent with zero ends
through $(T(p_*),h(p_*,\phi))$. Its area is $a h(p_*,\phi)$, independent of
the peak position. As $dp=A^3\,dT\ge R^3\,dT$, \eqref{kernel} implies
\[
 \int c\,d\mu\ge R^2\iint h\dd p\dd\phi
        \ge \frac{4\sqrt2}{3}aR^5H^{3/2}.
\]
This holds also for $H=0$. On a meridian of slope $q$ the difference of the
unit supports from the selected reference is
\[
 \frac{\max_{|p|\le P}(c+h+pq)-\max_{|p|\le P}(c+pq)}
 {\sqrt{1+q^2}}\in[0,H].
\]
In particular $d_\square\le H$. Combining this estimate with
\eqref{eq:measuregap} proves \eqref{eq:stabsquare} for finite families.

Take the approximants of Proposition~\ref{prop:fixed-density}.
Their paired areas converge, hence $J_j\to J$. Distances to a fixed support
are $1$-Lipschitz in the uniform norm, as is their minimum, so
$d_{\square,j}\to d_\square$. This proves $J\ge0$ and passes
\eqref{eq:stabsquare} to any admissible filling since the strict threshold
holds eventually whenever it holds in the limit. No assumption on the
number or arrangement of children is required. In particular $J=0$ forces
one of the two ordinary supports.
\end{proof}

\subsection{Reduction to a square and equality for rectangles}\label{sec:cut}
We complete the proof of Theorem~\ref{main}. The square case has
just been proved. A single cut of an ordinary square reduces the
remaining cases to it.

For $P<Q$ put $R=\sqrt{1-Q^2}$, $\alpha=\arcsin(P/R)$ and $\beta=\arcsin(Q/R)$.
Use the first ordinary filling on $D(Q,Q)$. Split its band
$[-\beta,\beta]$ in longitude at $-\beta+2\alpha$. The two subintervals
give rotated copies of $D(P,Q)$ and $D(P',Q)$ with
$P'=R\sin(\beta-\alpha)>0$. Indeed the four band corners on each interval
are the corner normals of the corresponding rectangle. Convexity keeps
both inside the parent. They are separated by a meridian and the uncovered
regions are parts of the caps. The backers are unchanged.

Replace the first rectangle by the proposed filling after aligning its sites,
using the complementary replacement on its antipode. The saving changes
by $\sav(F)-W(P,Q)$, so square optimality gives $\sav(F)\le W(P,Q)$.
At equality the untouched open band has $dX$ of rank one. On the other
ordinary square filling the rank-one field on its open band is $dY$ and
$dX$ has rank two there, while on the caps $dX=0$. Thus the entire square
is the original model and its restriction gives the asserted uniqueness.
Interchange axes for $P>Q$. Applying this to the two ordinary choices also
proves strict preference for the shorter chord whenever the lengths differ.

\paragraph{Finite equality.}
Glue optimal children. If their total saving attains the bound, the resulting
parent is ordinary. On its open band denote the arc field by $X$, exchanging
the roles of $X,Y$ if needed. Its differential has eigenvalues $0,\lambda$
with $0<\lambda<1$, while off the band it is $I$ almost everywhere. Each
child band lies in the closed parent band and has the same rank-one field.
The kernel line there is the projection of the latitude axis onto the tangent
plane. Distinct axes up to sign would force a whole open patch of normals to
lie in their common plane. With the axis fixed, $\lambda=R/\cos\varphi$
fixes the radius, hence both latitude limits. The arc and its backers are
fixed by the parent field. The longitude intervals have disjoint interiors
and cover up to measure zero, since gaps and caps save nothing. Finitely
many closed intervals therefore tile the full interval. Conversely such
a tiling is linked and its chosen savings add by integration. This proves
Theorem~\ref{main}.

\section{Stability and the minimum-volume theorem}\label{sec:tetra}

\subsection{A uniform bound on one square}
We first extend Proposition~\ref{prop:square} to all deficits at
the tetrahedral scale. At $P=1/2$ the threshold in \eqref{eq:stabsquare} is greater than
$2\cdot10^{-6}$ and its coefficient is
$9\sqrt2/4\cdot10^{-5}>3\cdot10^{-5}$. We can use the latter lower bound
for every deficit. Indeed the endpoint balls alone give, at a positive
maximum of $h$,
\[
 r^2+2dr\le A^2-R^2,\qquad
 \frac rc\le\frac{\sqrt{A^2-P^2}-d}{A-R}\le R/d=\sqrt{3/2}.
\]
The final secant bound follows by concavity of $\sqrt{s^2-P^2}$ for $s>P$.
Thus $d_\square\le H\le .225(1-R)<.031$, first for finite families and then
by approximation. Since $3\cdot10^{-5}(.031)^{3/2}<2\cdot10^{-6}$, we obtain
\begin{equation}\label{eq:sqglobal}
  J\ \ge\ 3\cdot10^{-5}\,d_\square^{3/2}.
\end{equation}

\subsection{The three independent choices}
Let $V$ consist of four vertices of a regular tetrahedron of edge one.
The twelve oriented differences are permutations of $(\pm1,\pm1,0)/\sqrt2$
in suitable axes. Their convex hull has eight triangular faces and six
squares, as follows also by intersecting the cube $|x_i|\le1/\sqrt2$
with $\sum|x_i|\le\sqrt2$. Radial projection gives the normal partition.
On the triangle with corners $v_i-v_j$ for $j\ne i$, $X=v_i$, and
width gives the antipodal field. Each of the remaining pairs is
$D(1/2,1/2)$ and its antipode. Either ordinary filling can be used
independently by the boundary data. Denote the eight resulting bodies by
$\MM(V)$. They are the Meissner completions. In fact each pair retains one
of the two opposite circular edges of the intersection of the four unit
balls, replacing its dual by the spindle parametrized in Section~\ref{sweep}.
The retained edges form a star or a triangle. Symmetries of the tetrahedron
identify all choices of each type. To distinguish the two types, we
recover the retained edges from the body itself.

The only points whose normal sets have interior are the four sites.
Indeed, on a band the arc field has rank one and the spindle field
has rank two in the interior. On the triangles and caps a constant
endpoint is one of the four sites and the other field has rank two.
If a point other than a site has two distinct normals, the support
map is constant along the minor great-circle arc joining them.
This arc cannot lie entirely in the seams. The band boundaries inside
a square lie on small circles, and on a side of the square the support
point is either a site or \(u+v_i\) for a fixed site \(v_i\).
Thus some open subarc lies in the interior of a band on the rank-one
side. Conversely, every interior point of a retained circular edge
has an interval of normals by the band formula. Hence an isometry
preserves the four sites and the incidences of the retained edges.
Their degrees at the four sites are \(3,1,1,1\) or \(2,2,2,0\).

Taking one patch from each antipodal pair gives total spherical area
\(2\pi\) and counts each surface element once up to sets of area zero.
Since one endpoint is fixed on each triangle, its paired saving vanishes.
The common area and volume are therefore
\[
 A_{\rm M}=2\pi-3W(1/2,1/2)
     =2\pi-\frac{\pi\sqrt3}{2}\arccos(1/3),\qquad
 V_{\rm M}=\tfrac12 A_{\rm M}-\pi/3.
\]
Here $2\arcsin(1/\sqrt3)=\arccos(1/3)$.

\begin{proof}[Proof of Theorem~\ref{thm:stability}]
For any width-one $K$ containing
$V$ let $J_i,d_i$ be the three pair deficits and distances. We have
\[
 A(K)-A_{\rm M}=\sum_i J_i,\qquad
 \min_{M\in\MM(V)}d_H(K,M)=\max_i d_i .
\]
Indeed Hausdorff distance equals uniform support distance by the supporting
half-space characterization of inclusion in an outer parallel body. Every
choice incurs at least $d_i$ on pair $i$ and all minima can be attained
simultaneously. Opposite errors agree in absolute value. Consequently
\[
  \sum_{i=1}^3 J_i
  \ge 3\cdot10^{-5}\sum_{i=1}^3 d_i^{3/2}
  \ge 3\cdot10^{-5}\Big(\max_{1\le i\le3}d_i\Big)^{3/2}
\]
by \eqref{eq:sqglobal}. This is \eqref{eq:stability}.
\end{proof}

\paragraph{Dependence on the square estimate.}
For this application one can glue optimal children inside a single square,
or take the actual choices in the approximating sequence. Equations
\eqref{eq:fixedinputs}--\eqref{eq:fixedmargin} give the required positive
margin directly. Consequently neither the variable-size scalar estimate
nor the preference between unequal chords is used to prove
\eqref{eq:stability}.

\subsection{Minimization without prescribed vertices}

\begin{proof}[Proof of Theorem~\ref{thm:minimum}]
Fix a sequence whose volumes decrease to the infimum, translating each
body to contain the origin. All lie in the closed unit ball. Their unit
support functions are uniformly bounded and $1$-Lipschitz, so a subsequence
converges uniformly. The homogeneous limit is sublinear and has width one,
hence defines a convex body $K$ with interior. Uniform convergence yields
Hausdorff convergence. For example, after putting a ball $r B^3$ about the
origin inside the limit by a common translation, a support error at most
$\varepsilon<r$ traps each approximant between $(1-\varepsilon/r)K$ and
$(1+\varepsilon/r)K$. Thus volumes converge and $K$ minimizes volume.

Now let $K$ be any minimizer. By \eqref{eq:area} it also minimizes area and maximizes $T=S(K,-K)$.
The explicit Meissner bodies constructed above are competitors, so
$T\ge T_{\rm M}$. For any width-one $L$ the body $(1-t)K+tL$ has the same
width for $0\le t\le1$. Differentiation at $t=0$ gives
$2(S(L,-K)-T)\le0$. Hence both conditions in \eqref{eq:hypothesis} hold.
By Theorem~\ref{thm:containment}, $K$ contains the vertex set $V$ of
a regular unit tetrahedron. Minimality gives $A(K)\le A_{\rm M}$,
while Theorem~\ref{thm:stability} gives the reverse inequality.
Equality in \eqref{eq:stability} now gives $K\in\MM(V)$, since
$\MM(V)$ is finite. Conversely every such
completion has the stated volume. The equivalence of the two equality
statements follows from \eqref{eq:area}.
\end{proof}

\clearpage\appendix

\section{Pressure in two marked directions}\label{app:marks}

Use the finite majorants of Section~\ref{sec:high} with samples dense in the graph
of the data and containing all designated marks. For the indicator of a
single mark, integrate the interpolant in polar coordinates from that mark,
as detailed below. This gives the first inequality of \eqref{eq:marks}. We now prove
the joint estimate.

Put $C_2=2u(1)/(3o(1))$. For two marked directions at a vertex of mass
$m$ and normal area $\Omega$, their total mass $l$ satisfies
\begin{equation}\label{eq:joint}
             l\le a m+C\Omega,\qquad
       a=.429,\qquad C=(1-3a/2)C_2<.276463 .
\end{equation}
Apply the construction to $(\mathbf1_{\rm marks}(n)-a+e\cdot n)/2$,
with $e$ in the disk. Since $e\cdot n\ge1/2$ the data lie in $[0,1]$.
Undo the scaling and cancel the linear term by equilibrium.
On a triangle with a single mark the interpolant of the indicator is
$\sin(\theta-s)/\sin\theta$ at distance $s$ along a ray to the opposite side. Its mean
with weight $\sin s$ along a ray of length
$\theta\le\pi/3$ from the mark is
\[
 \frac{\sin\theta-\theta\cos\theta}{2\sin\theta(1-\cos\theta)}
 \le C_1
\]
by \eqref{eq:crease-end}. On any triangle with at most one marked corner the
shifted interpolant thus has mean at most $C_1-a<0$, since the interpolant
of constant one is at least one.

With the first two rays marked put $Z=tu_1u_2+xu_2u_3+yu_1u_3$ on
the ordinary simplex, using squared chords $t,x,y\in[0,1]$. It suffices
to show
\[
 Q_C(t,x,y)=\int\left[(.571-u_3)(1-Z)^{-2}-C(1-Z)^{-3/2}\right]\dd u_1\dd u_2
 \le Q_C(1,1,1)=0 .
\]
Equality at the regular triangle follows by symmetry. Increasing $C$ to $.2765$ decreases the
difference of the regular value and the general value, so prove the comparison at that rational
constant.

For $d=j+h$, $k=i+d$, the coefficient of $t^ix^jy^h$ in the new integral is
\[
 p_{ijh}=\frac{k!(i+j)!(i+h)!\,d!}{i!j!h!(2k+2)!}
 \underbrace{\left[(k+1)\left(.571-\frac{d+1}{2k+3}\right)
 -.2765(2k+1)\binom{2k}{k}4^{-k}\right]}_{B_{kd}} .
\]
Indeed the binomial series converge uniformly since $Z\le1/3$. The
simplex monomial has exponents $(i+h,i+j,j+h)$, so its weighted mean
of $u_3$ is $(d+1)/(2k+3)$. The bracket is positive for $i>0$ or $k\ge11$. Indeed $B_{k,k-1}>.32$
for $1\le k\le10$ by substitution, and $B_{11,11}>.022$. For $k\ge11$ compare the two terms in
$B_{k,k}/(k+1)$. The first is $.071+1/(4k+6)$, whose successive ratio exceeds $(2k+3)/(2k+4)$,
the ratio for the second.

Increase $t$ to one. For each degree $d=1,\ldots,10$ in $x,y$ keep $i=0,\ldots,6$, dropping only
nonnegative terms in the difference between the regular and general values. All terms with $d>10$
are likewise harmless. Write $a_{jh}=10^7\sum_{i=0}^6 p_{ijh}$ and $A_d=\sum_{j+h=d}a_{jh}$. The
small rational checks needed are
\[
\begin{array}{c|rrrrr}
 d &1&2&3&4&5\\\hline
 A_d>&-3615&1523&1363&644&248
\end{array}
 \qquad a_{0d}>0\ (3\le d\le10),\quad a_{11}>0 .
\]
For fixed $d$ the smallest $a_{jh}$ is at $j=0$ or $h=0$. The $i=0$ term is constant, and for
$i>0$ the dependence is through $\prod_{s=1}^i(j+s)(h+s)$, minimized there. Hence the mixed terms
are nonnegative for $d\ge2$.
The pure degree-two coefficient is negative, so apply
$x^jy^h\le(jx^d+hy^d)/d$ only to mixed terms, leaving the pure terms
unchanged. By symmetry, the retained difference times $10^7$ is bounded below by
\[
 \sum_{d=1}^{10} A_d\left(1-\tfrac{x^d+y^d}{2}\right)
 \ge \left(1-\tfrac{x+y}{2}\right)\sum_{d=1}^{10}A_d\ge0.
\]
Here $A_d>0$ for $d\ge2$ and $\sum_{d=1}^{10} A_d>292$. This proves \eqref{eq:marks}.

\subsection{Reproducing the scalar estimates}\label{sec:numbers} All finite decimals in inequalities are
rational bounds. To reproduce the finite tests with rational arithmetic,
enclose square roots by integer square roots at scale $10^{36}$.
Use $\pi=12\arctan(2-\sqrt3)$, $\arccos(1/3)=2\arctan(1/\sqrt2)$
and $\arcsin(\sqrt t/2)=\arctan\sqrt{t/(4-t)}$. Replace $\arctan z$
by $2\arctan(z/(1+\sqrt{1+z^2}))$. The reduced arguments are below
$.42$, so the alternating sums of 36 and 37 terms bracket the result.
For Table~\ref{tab:polygons} take both endpoints of the feasible $q$ interval
on the upper and lower boundaries and include the corner where the
lower boundary meets its horizontal cut, if present. Evaluate both
affine choices of $c$ and keep the smaller margin.

The accompanying scripts \texttt{verify\_cycles.py} and
\texttt{verify\_pressures.py} implement the scalar checks for
Part~\ref{part:contain}. The program \texttt{verify\_independent.py}
also checks the polynomial bounds of Section~\ref{sec:fixed} and gives
a separate subdivision for the interval calculation in
Appendix~\ref{sec:check}. These calculations verify numerical
inequalities only. The geometric reductions are proved in the text.

\clearpage

\section{An interval estimate for squares of all sizes}\label{sec:check}
This appendix completes the proof of Theorem~\ref{main} for general
rectangles. Theorems~\ref{thm:minimum} and~\ref{thm:stability} use
Lemma~\ref{lem:fixedscalar} in its place.

For $0<P\le1/2$ take $B_P=P^8B(x)$ and assume
$J<2(B_P-b_1)$. Choose the frame of \eqref{budget}. The goal is a lower
bound on $(cxQ-Z)/(cx)$ independent of the family. We use the circle of
radius $c$, the two endpoint balls and the budget of one section.

\subsection{Two bounds on a radial point}
Take a support point with $h>0$ and write $r/c-1=xz'>0$. By \eqref{circle}, $z'\le Z_1$,
using $Z_t$ of Section~\ref{sweep} at $t=1$. The whole supporting cosine minus $c$ lies
above the parabola
\[
 c\big[xz'-(1+xz')(\phi-\alpha)^2/2\big].
\]
The positive interval of this parabola lies between the angular ends because $h$
vanishes there. Integrating and applying \eqref{one} and \eqref{budget} gives
\[
 \frac{4\sqrt2}3 m\delta\,\frac{(z')^{3/2}}{\sqrt{1+xz'}}\le B(x).
\]
Thus any upper bound $z\ge z'$ may be improved by
\begin{equation}\label{tighten}
 z\ \longleftarrow\
 \min\left\{z,\ \sqrt[3]{\frac{9 B(x)^2(1+xz)}{32m^2\delta^2}}\right\}.
\end{equation}
We use two iterations on upper bounds for small boxes of parameters, starting with an upper bound on $Z_1$.

\subsection{Angular position of a radial point}
Given this $z$, put
\[
 H=\frac{z[1+x(\delta/R)(1+xz/2)]}{1+xz},\quad
 D=\max\{0,\theta-\arccos(1-xH)\},
\]
\[
 D_*=\frac{1.08}{R}\,[1-xH-d\sqrt{H(2-xH)}]_+ .
\]
Then $D/P\le D_*$ since $D\le\theta<.62$, $D\le1.08\sin D$, and $\sin\theta=P/R$,
$\cos\theta=d/R$. At $D$ the endpoint bound satisfies $r_b(D)\le c(1+xz)$. Indeed
substituting that radius into the circle inequality gives equality when
$\cos(\theta-D)=1-xH$. If $D=0$, the cosine is at least this large. The scalar check
ensures $H>0$ and $1-xH>0$.

Recall $Z=u h-\phi h_\phi/3$, $u=A+.0104-1/6$. Reflect to take $\phi\ge0$. Then
\[
 Z+uc=r\{u\cos(\phi-\alpha)+(\phi/3)\sin(\phi-\alpha)\}
 =r\sqrt{u^2+\phi^2/9}\cos(\psi-\alpha),\qquad
 \psi=\phi-\arctan\frac{\phi}{3u}.
\]
Here $.709<u<.85$. The angle $\psi$ increases with $\phi$ and belongs to
$[0,\theta-\arctan(\theta/2.55)]$. We can replace $\alpha$ by $|\alpha|$ for an upper
bound, since $2\theta<\pi/2$. The product $r_b(\alpha)\cos(\psi-\alpha)$ decreases on
$[0,\theta]$. Its logarithmic derivative is
\[
 \tan(\psi-\alpha)-\tan\left(\arcsin((R/A)\sin\eta)\right),\qquad \eta=\theta-\alpha.
\]
Indeed $\eta-\arcsin(R\sin\eta)\le (1-R)\tan\eta\le .16\theta$ by integration, while
$\arctan(\theta/2.55)>.36\theta$. For these bounds use $\theta<.62$,
$\arctan t\ge t-t^3/3$ for $t\ge0$, and
\[
 \frac{\tan\theta}{\theta}
 =\frac{1}{\theta}\int_0^\theta\sec^2 t\,dt
 \le\frac{1}{\sqrt2\,\arcsin(1/\sqrt3)}<1.16 .
\]
The average increases with $\theta$ and is largest at $P=1/2$.
Thus it suffices to use $r=c(1+xz)$
and $0\le\alpha\le D$ for an upper bound, by evaluating at $D$ when $\alpha>D$.

With $v=\phi-\alpha$, use $v\sin v\le 2(1-\cos v)$ and $\sin^2v\le2(1-\cos v)$. The braces are at most
\[
 u-\tfrac12(u-2/3)\sin^2 v+\tfrac13\alpha\sin v
 \le u+\frac{D^2}{18(u-2/3)}.
\]
Using $D^2\le xD_*^2$ and subtracting $uc$ gives
\[
 \frac{cxQ-Z}{cx}\ge Q-uz-\frac{(1+xz)D_*^2}{18(u-2/3)}
 \qquad (|p|<P).
\]
When $h=0$ we have $h_\phi=0$, so the left side is $Q$ and the
same bound holds. Thus it suffices to prove
\begin{equation}\label{target}
 \boxed{\quad Q-uz-\frac{(1+xz)D_*^2}{18(u-2/3)}>0.\quad}
\end{equation}

\subsection{Exact verification of the scalar inequalities}
The program in Appendix~\ref{app:code} uses integer arithmetic. The following bounds
specify the truncation and rounding errors.

Cover $[0,1/4]\times[0,1]$ in $x,y$, splitting first at $y_0=4/5$. Use the continuous expressions
\[
 \frac{B_0}{\delta}=
 \begin{cases}
 (A+R)/(1-y^2),& y\le y_0,\\[2pt]
 \displaystyle\frac{(A+R) A_0(A_0+y_0R)}
 {(1-y_0^2)A(A+yR)},&y\ge y_0,
 \end{cases}
\]
which follow by rationalizing $a-|T|$. For $L$ use the sum through $j=19$ of
$\binom{2j}{j}(x/4)^j/(2j+3)$. For the series in $M$ use the same truncation of
$x^j/(2j+3)$. Both tails lie in $[0,2\cdot10^{-12}]$ by geometric summation. To verify
the endpoint volume bound use $\pi=6\arcsin(1/2)$ and the first 40 terms of the arcsine
series, with tail at most $.6^{81}/(1-.6^2)<10^{-16}$.

All interval endpoints are on a grid of step $10^{-16}$. Products, positive reciprocals
and square roots are rounded outwards by integer division and integer square root. In
each box take a \emph{single} upper value of $Z_1$ and improve this value twice by
\eqref{tighten}, using an upper cube root by integer bisection. Skip the improvements
when the lower bound on $m\delta$ is zero. Use the resulting fixed $z$ in
\eqref{target}, including the calculation of $D_*$. This detail matters because the
angle estimate can get worse when the radius bound improves.

Accept a box only if the lower endpoints for $m,H,1-xH$ and the left side of
\eqref{target} are positive. Otherwise bisect the longer of the two scaled intervals
$4x,y$, giving $x$ priority at a tie. The verification finishes with 4,501 accepted
boxes, maximum bisection depth 16 after the initial split. The boxes prove the
inequalities over a continuum, including the limits $x=0$ and $y=1$.

The least lower endpoint of the final test is
$4714885588/10^{16}>4.7\cdot10^{-7}$. In particular \eqref{Q} yields
\[
       J\ge 4.7\cdot10^{-7}P^2\int c\,d\mu .
\]
This factor of $P^2$ comes from the normalization $x=P^2$ in \eqref{Q}.

\subsection{Integer verification}\label{app:code}
The following program requires Python 3.9 or later. It uses integer
endpoints in units of $10^{-16}$. A call
\texttt{I(n)} uses grid units, while arithmetic with an integer literal
promotes it to the corresponding real number. Division multiplies by a
rounded reciprocal. The capped root returns a point upper bound at every
step. Reproduce the calculation by saving the listing as
\texttt{verify\_rectangles.py} and running it with Python.
\smallskip
\begin{Verbatim}[fontsize=\footnotesize,baselinestretch=.91]
"""Exact interval verification for the square comparison, Python 3.9+.
All endpoints are multiples of 10**(-16). No numerical libraries required.
The subdivision certifies the entire closed parameter box, including limits.
"""
from functools import lru_cache
from math import comb, isqrt

S = 10**16


def require(condition):
    if not condition:
        raise ArithmeticError("failed sign or domain test")


class I:
    __slots__ = ("l", "h")

    def __init__(self, lo, hi=None):
        self.l = lo
        self.h = lo if hi is None else hi
        require(isinstance(self.l, int) and isinstance(self.h, int) and self.l <= self.h)

    def __neg__(self):
        return I(-self.h, -self.l)

    def __add__(self, other):
        b = interval(other)
        return I(self.l+b.l, self.h+b.h)

    __radd__ = __add__

    def __sub__(self, other):
        return self + (-other)

    def __rsub__(self, other):
        return other + (-self)

    def __mul__(self, other):
        if isinstance(other, int) and other >= 0:
            return I(self.l*other, self.h*other)
        b = interval(other)
        p = (self.l*b.l, self.l*b.h, self.h*b.l, self.h*b.h)
        return I(min(p)//S, -(-max(p)//S))

    __rmul__ = __mul__

    def __truediv__(self, other):
        b = interval(other)
        require(b.l > 0)
        return self*I(S*S//b.h, -(-S*S//b.l))

    def __rtruediv__(self, other):
        return interval(other)/self

    def halves(self):
        m = (self.l+self.h)//2
        require(self.l < m < self.h)
        return I(self.l, m), I(m, self.h)


def interval(a):
    return a if isinstance(a, I) else I(a*S)


def rat(n, d):
    return I((n*S)//d, -((-n*S)//d))


def sqrt(a):
    a = interval(a)
    require(a.l >= 0)
    return I(isqrt(a.l*S), isqrt(a.h*S)+1)


def capped_cuberoot(a, cap):
    # Return a point upper bound on min(cuberoot(a),cap).
    require(a.l >= 0)
    target = a.h*S*S
    lo, hi = 0, cap.h
    if hi**3 <= target:
        return I(hi)
    while hi-lo > 1:
        m = (hi+lo)//2
        if m**3 >= target:
            hi = m
        else:
            lo = m
    return I(hi)


def arcsin(a):
    # After k=39, tail <= (0.6)**81/(1-0.6**2) < 10**(-16).
    require(0 <= a.l <= a.h <= 6*S//10)
    r = I(0)
    for k in reversed(range(40)):
        r = (a*a)*r + rat(comb(2*k, k), 4**k*(2*k+1))
    return a*r + I(0, 1)


def budget_endpoint():
    # Normalized volume at P=1/2 by the integrated sector formula.
    pi = 6*arcsin(rat(1, 2))
    theta = arcsin(1/sqrt(3))
    b = pi*sqrt(3)*theta/6 + 2*pi/3 + 1/(6*sqrt(2)) - 9*theta/2
    require((256*b).h < rat(1961, 10000).l)
    require(rat(4, 45).h < rat(89, 1000).l)


@lru_cache(None)
def data(left, right):
    x = I(left, right)
    R = sqrt(1-x)
    d = sqrt(1-2*x)
    L = T = I(0)
    for j in reversed(range(20)):
        L = x*L + rat(comb(2*j, j), 4**j*(2*j+3))
        T = x*T + rat(1, 2*j+3)
    # Both remainders <= (1/4)**20/(1-1/4) < 2*10**(-12).
    tail = I(0, 20000)
    L, T = L+tail, T+tail
    kc = (1+R)*L/R - 1/(2*(1+R))
    ke = L/(1-x)
    M = 2-4*R/(1+R)+2*(1-x)*T
    return R, d, kc, ke, M


def verify_box(x, y):
    R, d, kc, ke, M = data(x.l, x.h)
    r = rat(4, 5)
    y2 = y*y
    A, A0 = sqrt(1-x*y2), sqrt(1-x*r*r)
    delta = (1-y2)/(A+R)
    delta0 = (1-r*r)/(A0+R)
    k = kc+(ke-kc)*y2
    k0 = kc+(ke-kc)*r*r
    if y.h <= r.l:
        ratio = (A+R)/(1-y2)
    else:
        require(y.l >= r.h)
        ratio = (A+R)*A0*(A0+r*R)/((1-r*r)*A*(A+y*R))
    Q = k+delta0*(k0*ratio-1/(A*R))
    m = 4*R*(1-x*y2)*k/(A+R)-delta*M
    if m.l <= 0:
        return False
    a = sqrt(1-x*(1+y2))
    z = I(((1/(A+a)+1/(R+d))/(a+d)).h)
    budget = rat(89, 1000)+rat(429, 1000)*x
    if (m*delta).l > 0:
        for _ in range(2):
            z = capped_cuberoot(9*budget*budget*(1+x*z)/(32*m*m*delta*delta), z)
    H = z*(1+x*delta*(1+x*z/2)/R)/(1+x*z)
    if H.l <= 0 or (1-x*H).l <= 0:
        return False
    D = I(max(0, (rat(108, 100)*(1-x*H-d*sqrt(H*(2-x*H)))/R).h))
    u = A+rat(104, 10000)-rat(1, 6)
    require((u-rat(2, 3)).l > 0)
    gap = Q-u*z-(1+x*z)*D*D/(18*(u-rat(2, 3)))
    return gap.l if gap.l > 0 else False


def verify():
    budget_endpoint()
    count = depth = 0
    low = S
    for ya, yb in ((0, 4*S//5), (4*S//5, S)):
        stack = [(I(0, S//4), I(ya, yb), 0)]
        while stack:
            x, y, level = stack.pop()
            margin = verify_box(x, y)
            if margin:
                low = min(low,margin)
                count += 1
                depth = max(depth, level)
            else:
                if level >= 32:
                    raise ArithmeticError((x.l, x.h, y.l, y.h))
                if 4*(x.h-x.l) >= y.h-y.l:
                    stack.extend((xx, y, level+1) for xx in x.halves())
                else:
                    stack.extend((x, yy, level+1) for yy in y.halves())
    require(low > 47*10**8)
    print("Least lower endpoint =", low, "/", S)
    print("All signs proved. Terminal boxes =", count, "max depth =", depth)


if __name__ == "__main__":
    verify()
\end{Verbatim}

\clearpage
\phantomsection
\end{document}